\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,top=27.5mm,bottom=27.5mm,left=28.5mm,right=28.5mm,
            headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{fancyhdr,booktabs}
\usepackage[hidelinks,unicode,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Critical polynomials and factorization patterns},
 pdfauthor={Sihan Chen},bookmarksdepth=2,
 pdfsubject={Uniform estimates for pairs of monic polynomials of consecutive degrees},
 pdfkeywords={polynomial rings, factorization patterns, Mobius sums, Cartier operator}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}

\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Gd}{\mathfrak S}
\newcommand{\M}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\Car}{\operatorname{Car}}
\newcommand{\residue}{\operatorname{res}}
\newcommand{\denom}{\operatorname{den}}
\newcommand{\weightfun}{\mathcal W}
\newcommand{\patternmeasure}{\mathcal M_F}
\newcommand{\discrepancy}{\mathcal D_F}
\newcommand{\markedtest}{\mathcal Z}
\newcommand{\onepart}{\mathbf p}

\newcommand{\Prob}{\mathbb P}
\newcommand{\mass}{\mathfrak m}
\newcommand{\fdiff}{\nabla}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\chapterline}[1]{%
  \clearpage\phantomsection\addcontentsline{toc}{part}{#1}%
  \noindent{\large\scshape #1}\par\smallskip}
\newcommand{\authoremail}{\href{mailto:3565586261@qq.com}{\texttt{3565586261@qq.com}}}
\makeatletter
\renewcommand*\l@section{\addvspace{3.1pt}\@dottedtocline{1}{0pt}{2em}}
\renewcommand*\l@part[2]{\addvspace{1.2em}\noindent
  {\bfseries #1\hfill #2\par}\nobreak\smallskip}
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}\vspace{.7em}
    {\large\@author\par}\vspace{.1em}
    {\small\authoremail\par}
  \end{center}}
\makeatother
\title{Critical polynomials and factorization patterns}
\author{Sihan Chen}
\date{}
\begin{document}
\maketitle
\vspace{-.65em}
\begin{abstract}
Fix a finite field \(\F_q\). For all sufficiently large \(n\) and every
monic \(F\in\F_q[t]\) of degree \(n\), there is a monic \(A\) of degree
\(n-1\) such that \(A\) and \(F-A\) are irreducible, subject only to
\(F(0)=F(1)=0\) when \(q=2\). We normalize the number of such \(A\)
by \(\Gd_q(F)q^{n-1}/(n(n-1))\), where \(\Gd_q(F)\) is the singular
series. In characteristic two the ratio tends to one uniformly in
admissible \(F\). In odd characteristic the lower limit of its infimum
over \(F\) is at least \(1/6\). Translations preserving rational
derivatives yield reciprocal sums in the first case and counts of
smooth polynomials in prescribed classes in the second.
\end{abstract}
\begingroup
\small
\leftskip=2em \rightskip=2em
\noindent\textit{Note to readers.}
As time did not permit a comprehensive review of the literature,
readers who find extensive or substantive overlap with their own work
are invited to contact the author at \authoremail.\par
\endgroup

\section{Main results}\label{sec:intro}
Let \(k=\F_q\) have characteristic \(p\) and put \(\mathcal A=k[t]\). A prime is a monic irreducible polynomial.
All divisor sums use monic representatives. We use \((D,E)\) and
\([D,E]\) for the monic gcd and lcm. Denote by
\(\M_j,\cP_j\) the monic polynomials and the primes of degree \(j\),
respectively. Let \(V_j=k[t]_{<j}\) for \(j\ge0\), so \(V_0=\{0\}\).
Write \(|D|=q^{\deg D}\) for \(D\ne0\). Set \(N=n-1\).
For \(F\in\M_n\) define
\[
 \begin{aligned}
  G_q(F)&=\#\{(P,Q)\in\cP_N\times\cP_n:P+Q=F\},\\
  \Gd_q(F)&=\prod_{\pi\mid F}\frac1{1-|\pi|^{-1}}
    \prod_{\pi\nmid F}\frac{1-2|\pi|^{-1}}{(1-|\pi|^{-1})^2}.
 \end{aligned}
\]
The product is over primes. We call \(F\) admissible if \(q>2\),
or if \(q=2\) and \(t(t+1)\mid F\).

\begin{theorem}\label{thm:main}
For each fixed \(q=2^f\), \(f\ge1\),
\begin{equation}\label{eq:main}
  \lim_{n\to\infty}\,
  \sup_{\substack{F\in\M_n\\F\ {\rm admissible}}}
    \left|\frac{n(n-1)G_q(F)}{q^{n-1}\Gd_q(F)}-1\right|=0 .
\end{equation}
\end{theorem}

\begin{theorem}\label{th:odd}
For each fixed odd prime power \(q\),
\[
   \liminf_{n\to\infty}\ \inf_{F\in\M_n}
          \frac{n(n-1)G_q(F)}{q^{n-1}\Gd_q(F)}
                                  \ \ge\ \frac1{6}.
\]
\end{theorem}

\begin{corollary}\label{cor:odd-all}
For each fixed \(q\) there is an \(n_0(q)\) such that for all
\(n\ge n_0(q)\) and \(F\in\M_n\) there exist monic irreducibles
\(P,Q\) of degrees \(n-1,n\) with \(F=P+Q\) if and only if \(F\)
is admissible.
\end{corollary}

\begin{proof}
For \(q=2\) and \(n\ge3\), both summands take the value one
at \(0,1\), proving necessity. At \(\pi\) the forbidden residues
\(0,F\) coincide precisely when \(\pi\mid F\). For \(\pi\nmid F\)
and \(Q=|\pi|>2\) the local factor is \(1-1/(Q-1)^2\).
Since \(\sum_\pi|\pi|^{-2}<\infty\), on admissible targets we have
\begin{equation}\label{eq:local}
 \Gd_q(F)\asymp_q v(F)^{-1}\gg_q1,\qquad
 v(D)=\frac{\varphi(D)}{|D|}=\prod_{\pi\mid D}(1-|\pi|^{-1}),
\end{equation}
where \(\varphi(D)=|(\mathcal A/D)^\times|\).
Theorems~\ref{thm:main} and~\ref{th:odd} give sufficiency.
\end{proof}

\clearpage
\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\medskip
\noindent\textit{Scope.}
All limits are taken with \(q\) fixed. Neither the threshold \(n_0(q)\)
nor a rate uniform in \(q\) is asserted. The target may have factors
of arbitrary multiplicities. The two proofs can be read independently
after this section. In particular, the argument for odd fields does
not use the asymptotic in characteristic two.
\clearpage
\subsection{Background and organization}

The choice of degrees and the product in \eqref{eq:main} agree with
the prediction in Bender and Pollack~\cite[eq.~(1)]{BP}. Their
asymptotic treats odd \(q\) large in relation to \(n\). Carmon~\cite{Car}
studies M\"obius correlations in characteristic two in the large-field
limit. The use of polynomial families to estimate correlations at fixed
field size has a precedent in the work of Sawin and
Shusterman~\cite{SS}. Here the field stays fixed and \(F\) may vary
arbitrarily with \(n\) subject to admissibility.

For fixed odd fields, Gou, Wang and Xu~\cite[Theorem~1.5]{vGWX}
give an asymptotic with a power saving for \(q>10^{200}\).
Tong~\cite[Theorem~1.1 and Corollary~1.2]{vTong} gives a power saving
for odd \(q\ge50\,000\). Lichtman~\cite[Theorem~1 and the discussion
following it]{vLichtman} treats prime pairs for odd \(q>(600ep)^2\)
and discusses the analogous sum problem. Our lower bound in odd
characteristic uses none of these asymptotics.

\paragraph{Related work in characteristic two.}
Wang, Du and Song~\cite[Theorems~1.1 and~3.1]{WDS} study
M\"obius correlations on the fibres of the derivative. Their
simple-prime phase is precisely the local factor of
Lemma~\ref{lem:witt-check} after the change of variables given
below its proof. They list the counting problem for multiples of
\(t(t+1)\) over \(\F_2\) among the questions left open by their
method~\cite[\S9.1(4)]{WDS}. Du~\cite[Theorem~1.1 and \S4]{Du}
obtains exponential bounds for Chowla correlations with varying
shifts. The use of prime multipliers, marks on the derivatives
and a second moment of the centred weights in
Section~\ref{sec:directions} is closely related to his argument.
For a prescribed sum, the two derivatives satisfy
\eqref{eq:HK}. The proof of Lemma~\ref{lem:long-dir} estimates the
resulting conditional means, and Sections~\ref{sec:conic}
and~\ref{sec:extra} count coincidences of the reciprocal poles
and amplitudes.

\paragraph{Characteristic two.}
The proof separates the arithmetic identity for detecting a single
prime from the estimate which supplies cancellation.
For a squarefree polynomial \(C\) the function
\[
       K(C)=\sum_{D\mid C}\mu(D)(\deg C/2-\deg D)_+
\]
satisfies \((1-\mu(C))K(C)=(\deg C)\one_{C\ {\rm prime}}\).
In particular \(K\) vanishes on a product of three distinct primes.
The M\"obius signs alone cannot make that distinction.
Section~\ref{sec:switch} formulates the signed estimate we need.
Sections~\ref{sec:unsigned} and \ref{sec:edge} prove the main terms
and the absolute bound at the cutoff, then deduce
Theorem~\ref{thm:main} from this estimate.

For the signed estimate the target is fixed throughout.
Sections~\ref{sec:directions} and \ref{sec:local} construct a
nonnegative weight on square fibres and compute the local signs.
On one side the resulting function has the form
\(\one_{z+p\ {\rm unit}}\psi(h/(z+p))\) in a finite product of fields.
The other side supplies functions with varying periods.
Section~\ref{sec:adaptive} combines a high moment with Kuca's
concatenation inequality to handle such periods. We need bounds on
three kinds of pairs of samples with the same pole. We count all
pairs in Section~\ref{sec:conic}, pairs with the same amplitude and
pairs with a common period in Section~\ref{sec:extra}.
Section~\ref{sec:finish} combines the bounds. This order allows the
signed part to be read independently of the estimates at the cutoff.

\paragraph{Odd characteristic.}
Write \(F=EA+JC\) with \(E,J\) marked divisors. We first estimate
the sign of \(C\) while allowing a bounded weight on \(A\) and \(J\).
Section~\ref{sec:row-critical-residues} counts smooth values of a
Wronskian with a free residue. A multiplier introduced in
Section~\ref{sec:row-multiple} moves that residue.
Sections~\ref{sec:odd-band} and~\ref{sec:odd-var} treat the range where
the multiplier is too short to reach every class by this argument
alone. The mean square in Proposition~\ref{prop:odd-variance} is taken
over residues, and the proof of Theorem~\ref{th:odd-band} transfers
it to each individual \(F\).

Sections~\ref{sec:row-third} and~\ref{sec:large-marks} handle the two
empty marks and the large degrees, respectively. To count pairs of
irreducibles, we compare the factorization patterns with the cycle
lengths of permutations in Section~\ref{sec:row-positive}.
Section~\ref{sec:row-tworows} uses two copies of an exterior factor to
remove patterns containing a small part. In Section~\ref{sec:odd-pos}
we apply the removal twice, inserting a nonnegative square between
the two applications. Appendix~\ref{app:strip} gives the estimates
at the boundary of this comparison. Appendix~\ref{sub:odd-transfer}
proves the residue estimate used in the two-copy argument.

\subsection{Conventions and standard estimates}\label{sec:inputs}
The M\"obius function on \(\mathcal A\) is zero on nonsquarefree
polynomials, and is \((-1)^{\omega(D)}\) on squarefree polynomials with
\(\omega(D)\) distinct prime factors. As usual \(\mu(1)=1\).
The notation \(q^{o(N)}\) denotes a uniform subexponential loss for
fixed \(q\) and fixed auxiliary constants. For any \(D\ne0\) of
degree \(O(N)\) one has
\[
   \omega(D)=o(N),\qquad \#\{L:L\mid D\}=q^{o(N)} .
\]
Indeed there are \(O_q(\sqrt N)\) possible primes of degrees up to
\(\frac12\log_q N\), each allowing \(O(N)\) exponents. Larger prime
factors with multiplicity number \(O(N/\log N)\).
We use \(\#\cP_j=q^j/j+O_q(q^{j/2}/j)\) and
\(j\#\cP_j\le q^j\), which follow by factoring \(t^{q^j}-t\).
The notation \(\E\) on a finite set denotes a uniform mean unless
a law is specified.

For a monic modulus \(M\) and an integer \(\ell\ge0\), a Hayes class
of a monic polynomial \(P\) prime to \(M\) records its residue modulo
\(M\) and its first \(\ell\) coefficients below the leading one
(padded with zeros). The latter are the coefficients in
\(t^{-\deg P}P(t)\) through \(t^{-\ell}\). With multiplication
of these two residues the group has order \(q^\ell\varphi(M)\).
We extend its characters by zero off the units. For a nonprincipal
character \(\chi\), the function-field Riemann hypothesis gives
\begin{equation}\label{eq:hayes}
 \left|\sum_{\pi\in\cP_j}\chi(\pi)\right|
        \le(\deg M+\ell+1)q^{j/2}/j
\end{equation}
by \cite[Lemma~3.1]{Goro}. This applies to nonreduced moduli.
When further excluding the prime divisors of one polynomial of
degree \(O(N)\) we may add \(O(N)\) to the bound.

In characteristic two we use the following complete sum bound. For a finite extension \(K/k\)
write \(\psi_K(x)=(-1)^{\Tr_{K/\F_2}x}\).
If \((a,b)\ne(0,0)\) in \(K^2\), then
\begin{equation}\label{eq:kloo}
 \left|\sum_{x\in K^\times}\psi_K(a x+b/x)\right|
           \le 2|K|^{1/2}.
\end{equation}
When just one coefficient is nonzero the sum is \(-1\). If \(ab\ne0\),
the cubic \(XY^2+XYZ=aX^2Z+bZ^3\) is nonsingular. On \(Z=1\)
we have \(X\ne0\), so the partial derivative in \(Y\) is nonzero.
At \([1:0:0]\) and \([0:1:0]\) the partial derivatives in \(Z\)
and \(X\), respectively, are nonzero. For each \(x\ne0\) the
equation \(y^2+y=ax+b/x\) has \(1+\psi_K(ax+b/x)\) solutions.
Including the two points at infinity gives \(|K|+1\) plus the
displayed sum.
The Hasse bound proves \eqref{eq:kloo}.

For a finite additive group use Fourier coefficients normalized
by the group order, with Fourier norm the sum of their absolute
values. For a probability measure \(\lambda\), we use
\(\widehat\lambda(\chi)=\sum_x\lambda(x)\overline{\chi(x)}\),
the transform of its density relative to uniform measure.
The indicator of a nonempty affine subgroup coset has
Fourier norm one, by orthogonality. The same bound holds for its
pullback under any affine homomorphism. Below, value and derivative
at a prime \(\pi\) are independent coordinates on \(\mathcal A/\pi^2\).
Indeed replacing \(Y\) by \(Y+\pi Z\) changes \(Y'\bmod\pi\) by
\(\pi' Z\bmod\pi\), and \(\pi'\) is a unit there.
The ring \(\mathcal A/1\) represents no congruence condition.

We write \(X_F=q^N\Gd_q(F)\).
In characteristic two a square root in a finite field, in a product
of finite fields, or of a polynomial known to be a square is unique.

\subsection{Fibres of the derivative}
Put \(W(B,U)=BU'-B'U\), so that \(W(B,U)/B^2=(U/B)'\).
For fixed nonzero \(E,D,R\) the following change of \(C\) adds a
\(p\)-th power to the rational function being differentiated.
\[
 \frac{(C-EDR^{p-1} Z^p)R}{ED}
                   =\frac{CR}{ED}-(RZ)^p .
\]
This preserves the differentiated rational function
while moving the local values used to test the sign.

In fact the displayed operation gives the entire fibre.
Over any finite field let \(B=ED\) and \(R\) be
coprime squarefree monics. For a polynomial \(C_0\)
one has
\[
 \{C\in k[t]: W(B,CR)=W(B,C_0R)\}
             =C_0+B R^{p-1}k[t]^p .
\]
To recover the parameter, equality of Wronskians gives
\((C-C_0)R/B=L^p\) for some \(L\in k(t)\) by
the kernel of the derivative. A finite pole of \(L^p\)
would have order at least \(p\), whereas the left side
has poles of order at most one. Thus \(L\) is a polynomial.
At each prime of \(R\) we have \(L=0\) in the residue
field, so \(R\mid L\). Writing \(L=RZ\) proves the formula.
In particular the power \(p-1\) in the direction is
forced when one fixes the Wronskian and keeps the
numerator divisible by
\(R\). The free directions in a degree box are obtained
just by intersecting this fibre with the box.

For any squarefree monic \(G\) in either characteristic we have
\[
      \mu(G)=(-1)^{\deg G}\operatorname{sgn}
          (\operatorname{Frob}_q\mid\{x\in\bar k:G(x)=0\}) .
\]
Indeed the cycles of Frobenius are the prime factors of
\(G\). This identity alone gives no cancellation.
Fixing the Wronskian additionally confines all possible
multiple roots of \(C\) to its zeros when the Wronskian
is nonzero, since \(C=C'=0\) implies \(W(B,CR)=0\).
It is this restriction that permits fixed local moduli
as the parameter \(Z\) varies.
At \(p=2\) the exact polynomial numerator is a square
after clearing the squared denominator. The local
orientation test uses additive characters and reciprocal
poles. At odd \(p\) the Cartier equation gives a
condition on products, and the local orientation is
a quadratic character, with zeros retained. In each
case a marked prime supplies oscillation and the
other factors are controlled by periods. The density
and coincidence estimates for those periods are
different in the two proofs. Only the argument in
characteristic two here gives the full asymptotic.

\chapterline{I. Characteristic two}
Throughout Sections~\ref{sec:switch}--\ref{sec:finish} assume \(q=2^f\)
with \(f\ge1\). In particular subtraction agrees with addition.

\section{Complementary divisors and a signed estimate}\label{sec:switch}

\subsection{Two linear forms on the free interval}

Fix integers \(0\le u\le v\) and set \(m=N-u-v\).
For \(J\in\M_u,\ E\in\M_v\) assume
\begin{equation}\label{eq:slopes}
            (J,E)=1,\qquad (JE,F)=1 .
\end{equation}
Given \(\iota\in\{0,1\}\) consider the solutions of
\begin{equation}\label{eq:det}
         EA+JC=F,\quad
         A\in\M_{m+u+\iota},\qquad C\in\M_{m+v+1-\iota}.
\end{equation}
For \(m\ge1\) these form one interval
\begin{equation}\label{eq:free}
        A=A_*+Jx,\qquad C=C_*+Ex,\qquad x\in V_m.
\end{equation}
Indeed \(A\equiv F/E\bmod J\). When \(\iota=0\), monicity
of \(C\) follows from the degrees. When \(\iota=1\), the coefficient
of \(t^{m+u}\) in \(A\) is fixed by requiring the coefficient of
\(t^N\) in \(F+EA\) to be one. In both cases there are \(m\) free
coefficients after division by \(J\), and the differences have
the form in \eqref{eq:free}. In particular \((A,J)=(C,E)=1\).

\begin{theorem}[The two signs]\label{thm:signs}
Fix \(0<\delta<1/10\). Suppose
\begin{equation}\label{eq:range}
                0\le u\le v\le(1/2-\delta)N .
\end{equation}
There is a \(c_\delta>0\), depending only on \(q,\delta\), such
that for either \(\iota\), uniformly in \(F\in\M_n\),
\begin{equation}\label{eq:signs}
 \sum_{\substack{J\in\M_u,\ E\in\M_v\\(J,E)=(JE,F)=1}}
 \ \max_{\xi\in\widehat{V_m}}
 \left|\sum_{x\in V_m}\mu(A_*+Jx)\mu(C_*+Ex)\xi(x)\right|
                       \ll_{q,\delta} q^{N-c_\delta N}.
\end{equation}
Here the maximum is over additive characters. The origins in
\eqref{eq:free} can be chosen separately for every pair.
\end{theorem}
We prove this theorem in Sections~\ref{sec:directions}--\ref{sec:finish}.
No local admissibility of \(F\) is needed in \eqref{eq:signs}.
The estimate permits small exceptional sets of pairs \((J,E)\).
The subsequent divisor expansion sums over exactly these pairs,
so it will suffice to control the sum of the absolute values.

\subsection{The half-degree identity}

For the prime count, let \(\sum^*\) run over monic pairs
\(A+B=F\) of degrees \(N,n\), both squarefree, with
\((AB,F)=1\). This last condition is equivalent to \((A,B)=1\).
In this and the next two sections \(A,B\) denote the original
summands. The forms in \eqref{eq:det} will occur as their cofactors.
For nonconstant \(C\) define
\[
 K_h(C)=\sum_{D\mid C}\mu(D)(h-\deg D)_+,\qquad
 K(C)=K_{\deg C/2}(C),\qquad
 \Lambda_0(C)=(\deg C)\one_{C\ {\rm prime}},
\]
where \(x_+=\max(x,0)\). For squarefree \(C\),
\begin{equation}\label{eq:exact-half}
                  (1-\mu(C))K(C)=\Lambda_0(C).
\end{equation}
In fact \(\sum_{D\mid C}\mu(D)(\deg C/2-\deg D)\) equals the
von Mangoldt function by M\"obius inversion. Split this sum at the
half degree and send larger divisors \(D\) to \(C/D\).
The second part is \(-\mu(C)K(C)\), since
\(\mu(D)=\mu(C)\mu(C/D)\) and the central term has weight zero.
This proves \eqref{eq:exact-half}.

For fixed \(0<\varepsilon<1/1000\) set \(L=\lfloor\varepsilon n\rfloor\)
and \(K^-(C)=K_{\deg C/2-L}(C)\). We will first use both cutoffs
strictly inside the half degrees, then remove \(L\) in a limiting
argument. On the starred sample
\[
 \mu(C)K^-(C)=\sum_{D\mid C}\mu(C/D)(\deg C/2-L-\deg D)_+ .
\]

\begin{corollary}\label{cor:inner}
Assuming Theorem~\ref{thm:signs}, for every fixed \(\varepsilon\)
as above there is a \(c>0\), depending on \(q,\varepsilon\), such that
\[
   \left|\sum^*\mu(A)\mu(B)K^-(A)K^-(B)\right|
                      \ll_{q,\varepsilon} q^{N-cN}.
\]
\end{corollary}
\begin{proof}
Expand the two sums over divisors. Order their degrees as \(u\le v\),
breaking ties by a fixed ordering of the two summands. Denote the
smaller divisor by \(J\) and the larger by \(E\). They are squarefree
and satisfy \eqref{eq:slopes}. Write the summand with divisor \(E\)
as \(EA'\), and that with divisor \(J\) as \(JC'\). Then
\((A',C')\) satisfies \eqref{eq:det} in the corresponding orientation.
The factors \(\mu(A')\mu(C')\) enforce squarefreeness of the cofactors.
The remaining conditions are
\[
               (A',E)=(C',J)=(A'C',F)=1 .
\]
For the last condition it suffices to impose \((A',F)=1\)
by \eqref{eq:det} and \eqref{eq:slopes}. Expand by inclusion--exclusion
over divisors of \(E,J,F\). Each term restricts the variable \(x\)
in \eqref{eq:free} to an affine coset or the empty set. The product
of all the masks therefore has Fourier norm \(q^{o(N)}\). This
justifies the use of the maximum \emph{inside} \eqref{eq:signs}.
For large \(n\) one has \(v\le(1/2-\varepsilon/2)N\).
Apply the theorem with \(\delta=\varepsilon/2\). The polynomial
number of degree choices and the linear weights cost only \(q^{o(N)}\).
\end{proof}

\section{The three unsigned sums}\label{sec:unsigned}
The weights \(K^-\) involve M\"obius signs on short divisors,
but no signs on the complementary factors. In this sense the
following three sums are unsigned. We assume \(F\) admissible
throughout this section and Section~\ref{sec:edge}.

\begin{lemma}\label{lem:inside}
For every fixed \(\varepsilon\) as above each of
\[
  \sum^* K^-(A)K^-(B),\qquad
  \sum^*\Lambda_0(A)K^-(B),\qquad
  \sum^*K^-(A)\Lambda_0(B)
\]
is \(X_F+O_{q,\varepsilon}(q^{N-cN})\) for some \(c>0\).
\end{lemma}
\begin{proof}
\emph{Two divisor weights.} Expand the two divisor weights with variables
\(D,E\). The degree sum is at most \(N-2\varepsilon n+O(1)\).
Expand the squarefree indicators with variables
\(S^2\mid A,T^2\mid B\) carrying \(\mu(S),\mu(T)\),
and coprimality by \(R\mid(A,F)\) with \(\mu(R)\).
Truncate each of \(\deg S,\deg T,\deg R\) at
\(H=\lfloor\varepsilon n/8\rfloor\).
The actual tail costs \(q^{N-H+o(n)}\). For example
an endpoint divisible by a square of root degree \(>H\)
occurs at most \(O_q(q^{n-H})\) times in its full
monic box, and a divisor of \(F\) of degree \(>H\)
costs \(q^{-H}\) by counting multiples in the same
box and using the divisor bound. All weights and divisor
multiplicities here are \(q^{o(n)}\).
For the retained terms the full modulus has degree
\(\le\deg D+\deg E+5H<N\). Thus uniform \(A\) gives
exactly the independent local densities for consistent
congruences and zero otherwise.

The main densities can be extended back to all
\(S,T,R\). Here are details for the absolute error.
At any prime of norm \(Q\) record inclusion in the
five squarefree variables. A nonempty choice imposing
exponents \(i,j\) on \(A,B\) has probability at most
\(Q^{-\max(i,j)}\). In particular an occurrence in
\(S,T\) costs \(Q^{-2}\), even if also in \(D,E\).
To bound a tail insert the norm of its variable to the
power \(1/2\) and extract \(q^{-H/2}\). Outside \(F\)
the resulting absolute Euler factors for degrees at
most \(n\) are \(1+O(1/Q)+O(Q^{-3/2})\).
Above \(n\) the two cutoff divisors are absent.
At primes of \(F\) the factors are \(1+O(Q^{-1/2})\).
The total is \(q^{o(n)}\), since the primes of \(F\)
are \(o(n)\) in number and the reciprocal sum through
degree \(n\) is \(O_q(\log n)\). Polynomial weights
are absorbed. This proves exponential accuracy of the
extension.

Record the two divisor degrees by \(z,w\).
At a prime \(\pi\) of degree \(k\) and norm \(Q\)
the local factor of the series of densities is
\[
 L_\pi(z,w)=
 \begin{cases}
   1-Q^{-1}, &\pi\mid F,\\
   1-2Q^{-2}-(Q^{-1}-Q^{-2})(z^k+w^k),&\pi\nmid F .
 \end{cases}
\]
Indeed when \(\pi\nmid F\) the two possible zeros are
disjoint, and valuation exactly one at a specified
endpoint has probability \(1/Q-1/Q^2\). Write
\[
 \prod_\pi L_\pi(z,w)=(1-z)(1-w)J_F(z,w),\qquad
 J_F=\prod_\pi\frac{L_\pi(z,w)}
                 {(1-z^k/Q)(1-w^k/Q)} .
\]
The first identity is a power series identity at zero
by the zeta function of \(k[t]\). The sum of the
absolute coefficients of \(J_F\), with weight \(q^{(i+j)/4}\)
on \(z^i w^j\), is \(q^{o(n)}\).
Indeed away from \(F\) each normalized factor differs
from one in this norm by \(O_q(Q^{-3/2})\), and the
finitely many remaining factors are uniformly bounded
individually. Each \(1-z\) or \(1-w\) replaces the
corresponding linear cutoff by its first difference,
equal to one up to one unit before the cutoff, and
zero from the cutoff onwards, with values between zero
and one in the intervening unit interval. Thus the weighted
density is \(J_F(1,1)\) with exponentially small error.
At each prime evaluation gives exactly the factor of
\(\Gd_q(F)\).

\emph{One prime input.} For a prime input of degree \(d\) at one endpoint the
other degree is \(d'\). If \(d=n\), prescribe the first
coefficient below the leading one, namely
\([t^{n-1}]F+1\), to make the partner monic of
degree \(N\). For \(d=N\) no such prescription
is needed. There is at most one prime input dividing \(F\),
because \(2N>n\). Remove it, which gives the full
coprimality condition as \((A,F)=(B,F)\), and use divisors
\(D\) in the other weight and \(S^2\) in the other
squarefree condition, with \(\deg S\le H\). The omitted
square tail is as before. We may impose \((DS,F)=1\),
and the prime must lie in the unit class
\(F\bmod [D,S^2]\). By \eqref{eq:hayes} and character orthogonality, the count weighted
by \(d\) is
\[
       \frac{q^N}{\varphi([D,S^2])}+O_q(n^2 q^{d/2}).
\]
Indeed in the case \(d=n\) the group at infinity has
size \(q\), giving \(q^n/q=q^N\). The error allows
the excluded prime and proper prime powers. There are
at most \(q^{d'/2-\varepsilon n+H+O(1)}\) divisor
pairs, so the total weighted error saves exponentially.
Extension of the \(S\) sum uses the same absolute tail
bound with local costs \(1/(Q-1)\) and \(1/(Q(Q-1))\)
for exponents one and two.

Here the local factor for the partner divisor series is
\[
 L_\pi^{(1)}(z)=
 \begin{cases}
  1,&\pi\mid F,\\
  1-1/(Q(Q-1))-z^k/Q,&\pi\nmid F .
 \end{cases}
\]
At a unit target the conditional probability of valuation
exactly one is \(1/(Q-1)-1/(Q(Q-1))=1/Q\).
Dividing by \(1-z^k/Q\) at each prime leaves the same
weighted absolute convergence as above. Evaluation at
one after differencing again gives \(\Gd_q(F)\).
Indeed at \(\pi\nmid F\) we have
\[
 \frac{1-1/(Q(Q-1))-1/Q}{1-1/Q}
       =1-\frac1{(Q-1)^2},
\]
and at \(\pi\mid F\) we get \((1-1/Q)^{-1}\).
This treats both orientations.
\end{proof}

\section{Continuity at the half degrees}\label{sec:edge}
Here we justify an interchange of two limits. A pointwise
bound by the divisor function loses too much when the cutoffs
move. We first bound the absolute mass where a small prime
occurs on either side. Write \(p_*(C)=\min_{\pi\mid C}\deg\pi\)
and \(p_*(1)=+\infty\).

\subsection{A sieve on the fixed equation}
\begin{lemma}\label{lem:sieve}
Fix squarefree monic \(M_1,M_2\) of degrees at most
\(n/500\), coprime to each other and to \(F\). At each
endpoint write its polynomial as
\(M_i\prod_{j=1}^{r_i}X_{ij}\), where \(r_i=1\) or \(2\)
and the factors are monic of prescribed degrees, within
\(n/200\) of \(n/2\) if \(r_i=2\). The number of such
tuples on the starred sample with \(p_*(X_{ij})>z_i\),
\(1\le z_i\le n/10^6\), is
\begin{equation}\label{eq:rough-sieve}
 \ll_q \frac{X_F}{|M_1M_2|v(M_1M_2)^4}
              \prod_{i=1}^2(1+z_i)^{-r_i}.
\end{equation}

\end{lemma}
\begin{proof}
For the upper sieve through these cutoffs use Selberg
weights supported in degrees \(\le h=\lfloor n/400\rfloor\).
For independent forbidden events of probabilities
\(g_\pi\le 3/|\pi|\), omitting primes of norm at most
three, the square majorant has mean
\[
 \left(\sum_{\deg D\le h}\mu^2(D)
         \prod_{\pi\mid D}\frac{g_\pi}{1-g_\pi}\right)^{-1}
                 \ll\prod_\pi(1-g_\pi)
\]
over the tested primes. To recall the minimization,
write \(g(D)=\prod_{\pi\mid D}g_\pi\) on squarefree
products, ignoring zero probabilities. In the quadratic
form with entries \(g([D,E])\), set
\(Y_R=\sum_{R\mid D}g(D)\lambda_D\).
Its diagonal expression is
\(\sum_R Y_R^2\prod_{\pi\mid R}(1-g_\pi)/g_\pi\),
and \(\lambda_1=1\) reads \(\sum_R\mu(R)Y_R=1\).
Equality in Cauchy--Schwarz gives the formula and,
by inversion, \(|\lambda_D|\le\prod_{\pi\mid D}(1-g_\pi)^{-1}\).
The unrestricted sum in the denominator loses only
a bounded factor on truncation by Markov's inequality,
since the expected degree with independent inclusion
probabilities \(g_\pi\) is at most \(3\max z_i\).
One may omit the bounded number of small primes in
all upper bounds. This avoids any zero denominators
at \(q=2\). Mertens' estimate here follows by summing
\(q^{-k}\#\mathcal P_k=1/k+O_q(q^{-k/2})\).

Index the summand of degree \(N\) by \(1\), and the one of degree
\(n\) by \(2\). For \(r_1=r_2=2\) fix \(W=X_{21}\), retaining its
roughness, squarefreeness and coprimality to \(FM_1M_2\).
With \(U=X_{11},V=X_{12}\) one needs
\(UV=F/M_1\bmod g_0\) for \(g_0=M_2W\).
In fact \(X_{22}=(F+M_1UV)/g_0\) is then a monic
polynomial of the required degree, since \(\deg(M_1UV)=n-1\). Outside \(FM_1M_2W\) test the two units
\(U,V\) through \(z_1\) and the exclusion \(UV\ne F/M_1\)
through \(z_2\). At primes of \(F\) test the first two
units through \(z_1\), and at least the first unit from
\(z_1\) to \(z_2\) if \(z_2>z_1\). Drop tests at primes
of \(M_1M_2W\).

For completeness, the local probabilities are those
of independent uniform \(U,V\), with base count
\(q^{\deg U+\deg V}\varphi(g_0)/|g_0|^2\).
Indeed expand a tested intersection through degree
\(2h\) into the zero conditions on \(U,V\), their
intersection and the disjoint nonzero product condition.
Remove the required divisors from \(U,V\) and adjoin
the nonzero product primes to \(g_0\). For the resulting
squarefree \(g\), the two monic box degrees \(u',v'\)
and \(t'=\deg g\) are all in \([15n/32,17n/32]\).
The unit product class count is
\[
 q^{u'+v'}\varphi(g)/|g|^2+O_q(q^{27n/64+o(n)}).
\]
To see this, complete both boxes modulo \(g\) with the
residue pairing at infinity. The two zero frequencies
give the main term. The first box has Fourier norm
\(q^{(u'-t')_+}\) with normalized coefficients, and all
its nonzero frequencies have representatives of degree
\(<t'-u'\), by testing the free monomials. The same
holds for the second. The complete inverse sum for
frequencies \(a,b\), at least one nonzero, is bounded
by \(2^{\omega(g)}|g|^{1/2}|(a,b,g)|^{1/2}\) by
\eqref{eq:kloo} over the residue fields. In detail, use the
pairing given by the absolute trace of the coefficient
of \(t^{-1}\) in \(ax/g\). This is nondegenerate by testing
monomials with arbitrary scalar coefficients. It gives a
nontrivial local character at every prime of \(g\).
For a unit product \(x y=c\bmod g\) the complete sum is
over \(x\) and \(y=c/x\), so a local factor with both frequencies
zero costs at most the norm of that prime. These factors account
for the common divisor above. The three exponent
costs are at most \(n/8,17n/64,n/32\), respectively.
This proves the estimate. Relative to the base count
the main terms give \(Q^{-1}\) per zero condition and
\((Q-1)/Q^2\) per prescribed unit product at norm \(Q\).
All expansion and sieve coefficients are \(q^{o(n)}\).
For each lcm of degree \(\le 2h\), the number of pairs of
sieve divisors and the number of terms in the local expansions
are both \(q^{o(n)}\), by the divisor bound.
Summing the errors costs \(q^{27n/64+2h+o(n)}\), absorbed
by the base count, which is at least \(q^{.48n}\) for
large \(n\), even with polynomial losses.

Where all three tests apply, the survival probability
is \((Q-1)(Q-2)/Q^2\). The two unit tests alone give
\((1-1/Q)^2\) and the product test alone gives
\(1-(Q-1)/Q^2\). At primes of \(F\) the loss is at
most one factor \((1-1/Q)^{-1}\). Since
\(v(F)^{-1}\asymp_q\Gd_q(F)\) for admissible \(F\),
the bound for this \(W\) is
\[
 \ll_q\frac{X_F}{|M_1M_2W|v(M_1M_2W)^3}
                         (1+z_1)^{-2}(1+z_2)^{-1}.
\]
In this estimate dropping the tests on primes of \(M_1M_2W\)
costs at most \(v(M_1M_2W)^{-3}\). At the product-only
tests the ratio to \(1-1/Q\) is \(1+O(Q^{-2})\),
and when all three tests apply the ratio to
\((1-1/Q)^3\) is at most one. This explains why the
product in \eqref{eq:local} occurs just once.
For \(w\) near \(n/2\) as above and fixed \(j\ge0\)
the sum of \(v(W)^{-j}\) on degree \(w\) monic
\(z\)-rough polynomials is \(O_{q,j}(q^w/(1+z))\).
Expand over squarefree divisors with local coefficient
\((1-Q^{-1})^{-j}-1=O_{q,j}(1/Q)\), apply the
same one-variable sieve with \(g_\pi=1/|\pi|\) to the
remaining factor (which is also rough) for divisor degrees \(\le w/2\), and use absolute
convergence with an extra norm to the power \(1/2\)
for the complementary reciprocal tail. This gives
\eqref{eq:rough-sieve} on summing over \(W\).
If just one endpoint has two variables, first fix one
of them as \(W\). The remaining two linear variables
are parametrized by \(N-\deg(M_1M_2W)\) free coefficients
using the congruences on \(A\). Outside the fixed
multipliers the two zeros are distinct except at primes
of \(F\), and intersections through \(2h\) are exact.
This gives the same bound with one fewer sieve factor.
With one variable on each side the same argument omits
\(W\) entirely.

\end{proof}

\subsection{A bound for the coefficients of short divisors}
\begin{lemma}\label{lem:trap}
For squarefree \(S\) with at least two
factors put \(b_x(S)=K_x(S)\), supported on
\([0,\deg S]\) by the constant and linear divisor
identities. Take the discrete norm on either
\(\mathbb Z\) or \(\mathbb Z+1/2\).
For \(1\le y\le z\), fixed \(L\ge0\), and
\(\delta_0=1/32\), we claim
\begin{equation}\label{eq:trap}
 \sum_{\substack{S\ {\rm squarefree},\ \omega(S)\ge2\\
         p_*(S)\le y,\ \deg\pi\le z\ (\pi\mid S)}}
   \frac{v(S)^{-4}e^{L\deg S/z}}{|S|}
                \|b_{\cdot}(S)\|_1
       \ll_{q,L} z^2(y/z)^{\delta_0}.
\end{equation}
\end{lemma}
\begin{proof}
Order the primes by degree with fixed tie breaking,
and let \(a\le b\) be the two least degrees. The
first two differences of \(x_+\) form a nonnegative
trapezoid
\[
 T_{\varnothing}(x)=x_+-(x-a)_+-(x-b)_++(x-a-b)_+
\]
of mass \(ab\) and height at most \(a\) on either grid.
The mass follows by telescoping the difference by \(b\)
of a first difference which increases from zero to \(a\).
Hence \(\|T_{\varnothing}\|_2^2\le a^2 b\). The remaining product \(R\) acts by
differences on this trapezoid, giving a function \(T_R\).
Allow all squarefree \(R\) with degrees of the prime
factors in \([b,z]\). Put \(T=z/b\) and
\(w(R)=v(R)^{-4}e^{L\deg R/z}/|R|\).
For fixed \(h'>0\), Euler products give
\[
  \sum_R w(R)(h')^{\omega(R)}
                 (1+(\deg R+a+b+2)/z)\ll_{q,L,h'} T^{h'}.
\]
Indeed the tilt changes the logarithm by \(O_{q,L,h'}(1)\)
using \(e^{Lk/z}-1\ll_L k/z\), and marking one prime
costs \(O_{q,L,h'}(z)\) in the degree sum. Moreover
\(\sum_R w(R)\|T_R\|_2^2\ll_{q,L}a^2 b T^2\)
by Parseval, since the Euler product with the additional
factor \(|1-e^{ikx}|^2\) at degree \(k\) is \(O_{q,L}(T^2)\)
uniformly in \(x\). Indeed, using the prime polynomial theorem
and the bound for the tilt, its logarithm is at most
\[
   2\sum_{b\le k\le z}\frac1k-
   2\sum_{b\le k\le z}\frac{\cos(kx)}{k}+O_{q,L}(1).
\]
Here
\(\sum_{b\le k\le z}\cos(kx)/k\ge-O(1)\) by splitting
at the reciprocal distance to \(2\pi\mathbb Z\) and
using the geometric sum on the rest.

For \(\omega(R)\le (3/2)\log T\), use
\(\|T_R\|_1\le 2^{\omega(R)}ab\) and \(h'=3/2\).
The sum with \(w(R)\) is
\(O_{q,L}(ab\,T^{3/2+(3/2)\log(4/3)})\).
For the complementary range use Cauchy--Schwarz
with the squared norm and the support length.
The weighted sum of lengths is \(O_{q,L}(z T^\nu)\),
where \(\nu=3/2-(3/2)\log(3/2)\). Thus the
complementary contribution is \(O_{q,L}(ab\,T^{(3+\nu)/2})\).
Both exponents are less than \(2-\delta_0\). The
reciprocal weights for the first two primes sum to
\(O_{q,L}(1/(ab))\) for fixed \(a,b\). Hence the
remaining sum is bounded by a constant times
\(\sum_{b\le z}\min(y,b)(z/b)^{2-\delta_0}\),
which proves \eqref{eq:trap}.

\end{proof}

\subsection{The absolute tail and the limiting argument}
\begin{lemma}\label{lem:uniform-tail}
Put \(h_C=\deg C/2-L_C\) for integers
\(0\le L_C\le n/1000\) fixed for each of the two
degrees. Uniformly in the shifts and in \(1\le y\le n\),
\[
 \sum_{p_*(AB)\le y}^{*}|K_{h_A}(A)K_{h_B}(B)|
                  \ll_q X_F(y/n)^{1/32}.
\]
\end{lemma}

\begin{proof}
Restrict the least degree on one endpoint to
be at most \(y\). Separately on each endpoint choose
the first \(z=(n/10^6)2^{-j}\), \(j=0,1,\ldots\),
for which the small part \(S\), the product of the
primes of degrees \(\le z\), has degree \(s\le c_0 n\)
where \(c_0=1/1000\). The last cutoff in \([1,2)\)
works for large \(n\) by squarefreeness. Write \(C=SD\).
For \(\omega(S)\ge2\),
\[
       |K_{h_C}(C)|\le\sum_{UV=D}|b_{h_C-\deg U}(S)|.
\]
For every nonzero term
\(h_C-s\le\deg U\le h_C\) and
\(\deg C-h_C-s\le\deg V\le\deg C-h_C\).
These intervals are within \(n/200\) of \(n/2\)
even after removing a further product of degree
\(\le c_0 n/2\) from the variables. The sum over
the choices of \(\deg U\) costs at most the same
discrete norm in \eqref{eq:trap}, since \(L_C\)
is integral. Apply \eqref{eq:rough-sieve} with two
free factors at this endpoint. For \(S\) a single
prime of degree \(a\), use \(a2^{n/z}\) by the first
difference bound and one rough factor. For \(S=1\)
use \(n2^{n/z}\) and one rough factor.

Thus after the common factor \(X_F\), the cost per
endpoint at a given scale is
\[
    \ll_{q,L} (1+n/z)2^{n/z}\min(1,(y/z)^{\delta_0}),
\]
even with a tilt \(e^{Ls/z}\) on the small part. Omit
the minimum on the unrestricted endpoint. For two
free factors use \eqref{eq:trap} and \((1+z)^{-2}\).
For one small prime its weighted degree sum is
\(O_{q,L}(\min(y,z))\), and \(S=1\) requires \(y>z\)
on the restricted endpoint. For all scales after
the first, the preceding scale failed. If
\(s\ge c_0n/2\) use the tilt to gain \(e^{-Lc_0 n/(2z)}\).
Otherwise the primes in \((z,2z]\) contain a product
\(T'\) of degree in \([c_0 n/4,c_0 n/2]\), by adding
one prime at a time. Sum over all such products and
their at most \(2^{\omega(T')}\) assignments to the
remaining factors. Divide them out before applying
\eqref{eq:rough-sieve} with fixed part \(ST'\),
of degree at most \(3c_0 n/2\). The original degree
of \(U\) still indexes the coefficient norm. The
additional reciprocal sum is at most
\[
 e^{-Lc_0 n/(4z)}
 \prod_{z<\deg\pi\le2z}
 \left(1+2v(\pi)^{-4}e^{L\deg\pi/z}/|\pi|\right)
                 \ll_{q,L} e^{-Lc_0 n/(4z)} .
\]
All contributing multipliers are coprime as required
before dropping restrictions in these nonnegative sums.
Taking \(Lc_0/4>\log 2+2\) makes the dyadic estimates
summable on both endpoints, including the factor
\((n/z)^{\delta_0}\) after extracting
\((y/n)^{\delta_0}\). The first cutoff has fixed
\(n/z\). Summing the two choices of restricted
endpoint proves the lemma.
\end{proof}

Return to \(L_A=L_B=\lfloor\varepsilon n\rfloor\) as in
Section~\ref{sec:switch}. By Lemma~\ref{lem:uniform-tail},
\begin{equation}\label{eq:cut-cont}
 \lim_{\varepsilon\downarrow0}\limsup_{n\to\infty}
 \sup_F\,X_F^{-1}
  \sum^*|K(A)K(B)-K^-(A)K^-(B)|=0 .
\end{equation}
The same holds if only one cutoff is moved.
Indeed discard \(p_*(AB)\le\kappa n\) for fixed
\(0<\kappa<10^{-6}\) at cost \(O_q(\kappa^{1/32}X_F)\)
in either product. On the remaining pairs each endpoint
has at most \(1/\kappa\) prime factors. The weights have
size at most \(n2^{1/\kappa}\), and changing the cutoff
costs at most \(\varepsilon n2^{1/\kappa}\) per weight.
There are \(O_{q,\kappa}(X_F/n^2)\) such pairs by
\eqref{eq:rough-sieve} with no fixed factors and
one variable on each side. In particular the supremum of the
normalized error is at most
\[
           O_q(\kappa^{1/32}) + O_{q,\kappa}(\varepsilon).
\]
First send \(\varepsilon\)
to zero for fixed \(\kappa\), and then send \(\kappa\)
to zero. On restricting an endpoint \(C\) to primes
one can replace its unchanged weight \(K(C)\) by
\(\Lambda_0(C)=2K(C)\), with just a factor two in
the corresponding estimate.

\begin{proof}[Deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:signs}]
Use Corollary~\ref{cor:inner} for the double sign and
Lemma~\ref{lem:inside} for the three remaining terms.
By \eqref{eq:cut-cont} the double sign sum
with the exact half weights is \(o_q(X_F)\), and
Lemma~\ref{lem:inside} holds at the half degrees
with error \(o_q(X_F)\). Indeed the upper limits of
the normalized errors for every fixed displacement are
bounded by the corresponding continuity errors, which
tend to zero. The saving exponent is never required
to be uniform as \(\varepsilon\) decreases.
Finally \eqref{eq:exact-half} gives
\begin{align*}
 o_q(X_F)
    &=\sum^* \mu(A)\mu(B)K(A)K(B)\\
    &=\sum^* K(A)K(B)-\sum^*\Lambda_0(A)K(B)
                -\sum^*K(A)\Lambda_0(B)+NnG_q(F)\\
    &=-X_F+NnG_q(F)+o_q(X_F).
\end{align*}
Every prime pair is on the starred sample since its
degrees are distinct. This proves the formula. In
\(\F_2[t]\) an irreducible of degree at least two takes
the value one at each rational point, so the condition
on \(F\) is also necessary for these degrees.
\end{proof}

\section{Two critical polynomials and varying directions}\label{sec:directions}
We turn to Theorem~\ref{thm:signs}, with \(A,C\) as in
\eqref{eq:det}--\eqref{eq:free}. A margin in a degree inequality
means a fixed positive multiple of \(N\). In bounds of the form
\(q^{B+O(\eta N)+o(N)}\), the constant in the \(O\)-term stays
bounded as \(\eta\) decreases after the other parameters are fixed.

\subsection{Balancing the lengths}
The obstacle in a single interval is that the degree of a critical
polynomial can exceed the length available for averaging its residues.
We give the interval several decompositions into square fibres.
Variation of the decomposition supplies extra residue classes, and
the two decompositions needed for a variance estimate will give
independent averages on each coset of the sum of their kernels.

Both forms will be multiplied by squarefree polynomials containing
a direction prime \(D\) of even degree \(s\). Increasing \(s\)
shortens the interval in each square fibre. It also provides
more choices of \(D\) for the average of residue classes.

Put \(d=m/2,\ \Delta=v-u\) and \(\epsilon=\delta/40\).
We have \(2d-\Delta=N-2v\ge2\delta N\). Take \(s\) the
nearest even integer to
\[
       \max\{\epsilon N,2(\Delta-d+2\epsilon N)\}.
\]
When the first entry gives this maximum set \(s_0=s\), and
otherwise set \(s_0=0\). Define
\[
 d_1=(m-s)/2,\qquad c=\lceil d_1\rceil,\qquad
 j=u+s,\qquad r_*=j+d_1,\qquad L_x=\lfloor(m+s)/2\rfloor .
\]
Then
\begin{equation}\label{eq:room}
 d_1\ge\delta N/2-O(1),\qquad s\ge\epsilon N-O(1),\qquad
 u+s+d_1-v-s_0\ge\epsilon N-O(1).
\end{equation}
Indeed in the first case \(\Delta\le d-3\epsilon N/2\) and
\(d\ge\delta N\). In the second case
\(d_1=2d-\Delta-2\epsilon N+O(1)\) and
\(s+d_1-\Delta=2\epsilon N+O(1)\). In this second case also
\begin{equation}\label{eq:cross-room}
       \Delta-s\ge(2\delta-4\epsilon)N-O(1).
\end{equation}
For the smaller scales take
\begin{equation}\label{eq:scales}
 \beta=\epsilon/1000,\quad \tau=\beta/1000,\quad
 \rho=\tau/20,\quad b=\lfloor\beta N\rfloor,\quad
 l=\lfloor\rho N\rfloor .
\end{equation}
The interval \(V_b\) is used in a second square translation.
The longer critical polynomial will carry prime factors in
\([\tau N,2\tau N]\), and the shorter one will have a prime
of degree \(l\). Here longer and shorter refer to the ordering
of the slope degrees \(v,u\), including ties. Take \(\eta>0\)
sufficiently small compared with \(\rho\). It will be decreased
once the constants in the counting estimates are known. Set
\begin{equation}\label{eq:a}
           a=\lfloor d_1-2b-200\eta N\rfloor,\qquad
           T_*=N+s+a .
\end{equation}
In particular \(a\gg N,\ a+2l<d_1,\ 2l<s,\ 4\tau N<b\)
with linear margins. Two useful identities are
\begin{equation}\label{eq:dimension}
    2r_*=N+s-\Delta,\qquad T_*-2r_*=\Delta+a .
\end{equation}

\subsection{The derivative identities}
Factor \(J=J_0 Z^2\) and \(E=e W^2\) with \(J_0,e\) squarefree.
The two factorizations are unique. A prime of \(J_0\) may divide
\(Z\), and a prime of \(e\) may divide \(W\). Write
\(z_0=\deg Z,\ w_0=\deg W,\ u_0=u-2z_0,\ v_0=v-2w_0\).
Discard \(z_0>\eta N/100\) or \(w_0>\eta N/100\).
This costs \(O_q(q^{N-\eta N/100})\) in \eqref{eq:signs}
by counting multiples of squares and using \(q^m\) per pair.

From here on \(K_D\) denotes a critical polynomial. The scalar
divisor weights of Sections~\ref{sec:switch}--\ref{sec:edge}
will play no further role in the signed estimate.
For any prime \(D\) of degree \(s\) prime to \(EZF\), define
\[
 H_D=\sqrt{(D J_0 A)'},\qquad K_D=\sqrt{(D e C)'} .
\]
All formal derivatives are squares. Multiplying \eqref{eq:det}
by \(D J_0 e\) and differentiating gives the first identity below.
Differentiating the individual products and reducing at their
respective slopes gives the second line.
\begin{align}
 J_0 Z K_D+ eW H_D
       &=\sqrt{(D e J_0 F)'},\label{eq:HK}\\
 H_D^2&\equiv D J_0' F/E\pmod {J_0},\qquad
 K_D^2\equiv D e' F/J\pmod e .\label{eq:res}
\end{align}
Both lines still hold when \(J_0\) is any monic polynomial
of degree \(u_0\) prime to \(E\).
The two derivatives after taking square roots are affine in
\(W_*=\sqrt{(Dx)'}\), with respective slopes \(J_0 Z,eW\).
The map \(V_m\to V_{L_x}\) sending \(x\) to \(W_*\) is
additive and onto. Its kernel is \(D V_c^2\), where
\(V_c^2=\{y^2:y\in V_c\}\), since \(Dx\) is a square exactly
when \(x=D y^2\), and \(m-c=L_x\). Every fibre thus has the form
\begin{equation}\label{eq:fibre}
       x=x_0+D y^2,\qquad y\in V_c .
\end{equation}

\subsection{A weight on the fibres}
Fix \(E=eW^2,Z\) and average
over \(J_0\) in the enlarged monic interval of degree
\(u_0=u-2z_0\) prime to \(E\), and over \(x\in V_m\).
If the interval is empty omit this choice of fixed data.
Otherwise its size is \(q^{u_0+o(N)}\), by the trivial
lower bound one for \(u_0\le\sqrt N\) and by using
degree \(u_0\) primes not dividing \(E\) for larger \(u_0\).
Keep \((E,ZF)=1\) and \(e\) squarefree. Write
\(\mathcal D\) for the primes of degree \(s\) prime
to \(EZF\). We assign a
weight to each direction using the two polynomials in
\eqref{eq:HK}. Our goal is to mark one prime on \(H_D\)
and make all but a small part of \(K_D\) a product of primes
in a short degree range.

Take the upper degree and the list sum
to be
\[
   L_K=v-w_0+\lfloor(m+1-\iota+s-1)/2\rfloor,\qquad
                          L_K-\lfloor\eta N\rfloor .
\]
The degree window is
\([L_K-\lfloor\eta N/4\rfloor,L_K]\).
Indeed \(\deg(DeC)=2(v-w_0)+m+1-\iota+s\), so
\(L_K\) bounds the degree of \(K_D\).
Use distinct degrees in \([\tau N,2\tau N]\), and
exclude only the primes of \(EF\) in forming the list.
For example take the number of degrees to be the
nearest integer to the required sum divided by
\(3\tau N/2\). The average then lies strictly inside
the interval with a linear margin since \(L_K\gg N\)
and \(\tau\) is sufficiently small. Consecutive
integers centered there, followed by shifting a final
segment up by one, realize the required sum.
The weight \(\mathcal W\) is zero outside the window
or at zero. Inside, it counts factorizations into the
leading scalar, one allowed prime at each degree, and
an arbitrary monic residual polynomial.
Here \(\beta_0\) is the product of the allowed prime
counts divided by the respective norms. In particular
the list and normalization do not depend on \(D\).
A mark on \(H_D\) is introduced by setting
\[
 T_D=\frac{\mathcal W(K_D)}{\beta_0}
    \frac{q^l\one_{H_D\ne0}}{|\mathcal P_l|}
       \sum_{\substack{\pi\in\mathcal P_l\\(\pi,DE F ZJ_0)=1}}
                          \one_{\pi\mid H_D}.
\]
These weights are \(N^{O(1)}\). The list has bounded
length and \(\beta_0^{-1}=N^{O(1)}\) by the prime polynomial
theorem. The residual degree is \(<\tau N\), so the specified
factorization, when it exists, is unique. A nonzero \(H_D\)
has \(O(N/l)\) possible marks, and \(q^l/\#\cP_l=O_q(l)\).
The weights are constant on \eqref{eq:fibre} and are chosen
without knowing any second direction.

\newpage
\subsection{Variance over the two directions}

In Du's multiplier average~\cite[Lemmas~4.1 and~4.2]{Du}, a
translation by a second multiplier times a square fixes one
weight and averages the other to its exact mean. This gives
pairwise orthogonality after centring. Here \(T_D\) combines
one marked divisor of \(H_D\) with a prescribed list of degrees
in \(K_D\). We use the same type of translation but estimate
the deviation of each conditional mean from one on average,
as in \eqref{eq:marg} below.

\begin{lemma}\label{lem:long-dir}
For some \(c_1>0\), uniformly in the fixed data,
\[
 \E_{J_0,x}\left|
       \frac{1}{|\mathcal D|}\sum_{D\in\mathcal D}T_D-1
                       \right|^2\ll q^{-c_1N}.
\]
\end{lemma}
\begin{proof}
Take two distinct directions of degree \(s\), put
\(S=\sqrt{(D_1D_2)'}\), and fix a coset of
\(D_1 V_c^2+D_2 V_c^2\) in \(V_m\), where
\(c=\lceil(m-s)/2\rceil\). These two subspaces intersect only at zero, by the
parity of the valuation at \(D_1\). Thus on the coset write
\[
         x=x_*+D_2 y_1^2+D_1 y_2^2,\qquad y_1,y_2\in V_c.
\]
The variables are independent and uniform. For
\(H_i=H_{D_i},K_i=K_{D_i}\) this gives
\[
       K_i=K_i^\circ+e W S y_i,\qquad
       H_i=H_i^\circ+J_0 Z S y_i,\qquad y_i\in V_c.
\]
For \(i=1,2\) put \(G_i=\E_{y_i}T_{D_i}\). We prove
\begin{equation}\label{eq:marg}
   \E_{D_1\ne D_2,J_0,\,{\rm coset}}|G_i-1|
                          \ll q^{-c_2N}
\end{equation}
for some \(c_2>0\). Here the directions are uniform on
ordered distinct pairs. Conditional independence gives
\(\E_{y_1,y_2}T_{D_1}T_{D_2}=G_1 G_2\).
The inequality \(|G_1G_2-1|\le |G_1-1||G_2|+|G_2-1|\)
and the polynomial bounds then give the mixed second
moment \(1+O(q^{-c_3N})\) and the same first moment
after averaging. The diagonal costs \(q^{-s+o(N)}\).
This proves the lemma once \eqref{eq:marg} is known.

\emph{Distribution of the finite classes.}

For fixed \(D_1\), the map from monic \(D_2\) of degree
\(s\) to \(S\in V_s\) is bijective. If two give the
same value, \(D_1\) times their difference is a square,
forcing \(D_1\) to divide a polynomial of degree less
than \(s\). The counts and the same argument in the
other direction permit us to fix \(S\) and sum over
\(D_i\), the partner being determined. In this step
we upper bound nonnegative errors using \(q^s\) as
the denominator for \(D_i\) and also \(q^s\) for \(S\).
The loss is polynomial since \(|\mathcal D|\gg q^s/s\).
We may delete \(\deg S<s-\eta N/100\) and
\((D_i,J_0)\ne1\) at exponential cost in the original
average. In the latter case use the monic count in
\(J_0\), or impossibility if \(s>u_0\).

For fixed \(S,D_i,J_0\), the cosets give a uniform
distribution for \(K_i\bmod eWS\) among the
\(q^{\deg S}\) lifts of its fixed class modulo \(eW\).
Indeed \(x\mapsto\sqrt{(D_i x)'}\) maps \(V_m\) onto
\(V_{\lfloor(m+s)/2\rfloor}\) by the kernel count, and
the class is constant on each coset. In fact the
variable part of \(K_i\) is \(eW\sqrt{(D_ix)'}\)
and \(L_x\ge s>\deg S\). This even holds
if the factors of \(eWS\) overlap. Moreover
\begin{equation}\label{eq:long-ratio}
           K_i^2\equiv e' F D_i/(J_0 Z^2)\pmod e .
\end{equation}
Thus each residue modulo \(e\) permits at most
\(q^{s_0+O(\eta N)+o(N)}\) pairs \((D_i,J_0)\).
For \(s_0=s\) simply choose \(D_i\) and lift
\(J_0\bmod e\). In the other case the cross product
of two equal ratios has difference of degree less than
\(\deg e\) by \eqref{eq:cross-room}, hence the
ratios agree in \(k(t)\). The two entries are monic
and coprime, so are recovered uniquely.
Consequently at fixed \(S\) the sum of squares of the
masses of the classes modulo \(eWS\), with the above
normalizations, is at most
\begin{equation}\label{eq:adjust-mass}
       q^{-u-s-\deg S+s_0+O(\eta N)+o(N)}
                     \le q^{-u-2s+s_0+O(\eta N)+o(N)} .
\end{equation}
More explicitly, for fixed \(S\) we give each allowed
\(D_i\) mass \(q^{-s}\) and take the normalized uniform
laws on \(J_0\) and the cosets. For each fixed residue
the pair count just proved contributes at most
\(q^{s_0+O(\eta N)+o(N)}q^{-s-u_0}\), and the lift costs
\(q^{-\deg S}\). This bounds the maximum mass. Total mass
is at most one. Splitting or restricting these classes can
only decrease the squared sum. We use this
\emph{unnormalized} bound even if few direction pairs
are available at this particular \(S\).

\emph{The mark on the shorter derivative.}
View the factor \(q^l/\#\cP_l\) in \(T_{D_i}\)
as the uniform prime average with the indicator multiplied
by \(q^l\). We bound the absolute deviation in \eqref{eq:marg}
by averaging the deviations for these individual primes. Primes \(\pi\mid D_i E F Z\)
cost \(q^{-l+o(N)}\) as omitted indices, and the same
bound holds for \(\pi\mid J_0\) on averaging.
For the few primes of \(S\) in the list of candidate
indices the contribution with the normalized indicator
is negligible as well. For fixed \(D_1,D_2,J_0\)
with \((\pi,J_0 Z)=1\), use uniform \(x\) and the
surjectivity just proved to bound the probability of
\(\pi\mid H_i\) by \(q^{-l}\). There are \(O(N/l)\)
such primes of \(S\), and the smooth weight is polynomially
bounded. For all remaining \(\pi\), the probability in
\(y_i\) is exactly \(q^{-l}\). The deletion \(H_i=0\)
costs \(q^{l-c+o(N)}\). By \eqref{eq:HK} the congruence gives a prescribed
residue of \(K_i\) modulo \(\pi\), namely
\[
                  \sqrt{(D_i e J_0 F)'}/(J_0 Z)\pmod\pi .
\]
The proportion with this residue zero is at most
\(q^{-l+o(N)}\) on averaging \(D_i\), even with \(S\) fixed
in the upper bound with denominator \(q^s\). Indeed
the value and derivative of \(D_i\) are independent
modulo \(\pi\) in the unrestricted monic box as
\(2l<s\), and \(e J_0 F\) is a unit. All
conditional means after normalizing the indicator are
polynomially bounded when \(\pi\nmid S\).

The gcd of the resulting \(K_i\)-class with \(eWS\pi\)
divides \(WS\), by \eqref{eq:long-ratio} and the
preceding unit conditions. We may assume its degree
is at most \(\eta N/8\). For any divisor \(G\mid WS\)
the proportion of the lifts modulo \(eWS\) divisible
by \(G\) is at most \(q^{-\deg G+\deg W}\) if
\((G,e)=1\), and is zero otherwise. This follows
from the uniform lift count, since \((G,eW)\mid W\)
in the first case. Sum over the \(q^{o(N)}\) divisors.

\emph{The prime list on the longer derivative.}
Fix \(S,\pi\) after the exclusions. In the conditional
mean the factor \(q^l\) cancels the congruence probability.
The variable \(y_i\) now lies in a translate of \(\pi V_{c-l}\).
Thus \(K_i\) runs through a translate of \(M V_{c-l}\),
where \(M\) is the monic associate of \(eWS\pi\). Its top free degree is
\(\deg(eWS)+c-1=L_K+O(\eta N/100+1)\), with discrepancy
at most \(\eta N/100+2\). Thus the fraction lost below
the degree window is exponentially small. Split by
degree \(a'\), scalar and gcd, retaining any prescribed
leading coefficients.
After division by the gcd the residual degree is at
least \(\eta N/2\). The prime list is fixed for the
whole count, and omitting primes of \(S\pi\) changes
its normalization by an exponentially small relative
amount. Write \(G\) for the gcd,
\(t_0=\max(0,a'-\deg M-(c-l))\) for the leading
precision, and \(y\) for the residual degree before
division by \(G\). A nonempty stratum has size
\(q^{a'-\deg M-t_0}\) for a fixed leading scalar.
Indeed the coefficients of degrees at least
\(\deg M+c-l\) are fixed in the interval, while the
degrees from \(\deg M\) to \(\deg M+c-l-1\) are free.
After division by the leading scalar and \(G\), this
stratum is the full set of degree \(a'-\deg G\) monics
in one unit class modulo \(M/G\) with \(t_0\) leading
coefficients, since the leading coefficients of \(G\)
are fixed. The Hayes group has size
\(q^{t_0}\varphi(M/G)\). The count of allowed prime
tuples is
\(\beta_0 q^{a'-y}(1+O(q^{-c_2N}))\), after omitting
the primes of \(M\). For the residual factor the number
of monic units is
\[
 q^{y-\deg G}\varphi(M/G)/|M/G|+O(q^{o(N)})
\]
by inclusion--exclusion. Their product divided by
the group order gives the principal count
\[
             \beta_0 q^{a'-\deg M-t_0}(1+O(q^{-c_4N}))
\]
for some \(c_4>0\), since \(y-\deg G\ge\eta N/2\)
and the unit density is \(q^{-o(N)}\). The prescribed
primes are coprime to \(G\), so all of \(G\) is removed
from the residual factor.
For a nonprincipal character each prime sum at degree
\(k\) is \(O_q(Nq^{k/2})\) by
\eqref{eq:hayes}, allowing the fixed omissions.
The residual character sum is bounded trivially by
\(q^{y-\deg G}\). Thus for fixed \(S,\pi,G,a'\) and
leading scalar the squared sum of the nonprincipal
count errors over the full group is at most
\[
      q^{a'+y-2\deg G+o(N)}
             \le q^{v+d+s/2+O(\eta N)+o(N)} .
\]
Indeed Parseval divides the sum of squared transformed
counts by the group order. The functions being counted
are the same for every direction at this stage. The
full class with scalar and gcd recovers the original
residue modulo \(eWS\), so \eqref{eq:adjust-mass}
bounds the sum of squared masses with which the errors
are sampled. Write \(\lambda(\mathfrak a)\) for the mass of intervals giving
a specified class \(\mathfrak a\) at this degree, gcd and scalar.
An interval with this nonempty stratum contains the entire class
at that degree. Writing \(\mathcal E(\mathfrak a)\) for the error
in its count, its contribution to the averaged absolute error is
therefore at most
\[
 \frac{\sum_{\mathfrak a}\lambda(\mathfrak a)
                                  |\mathcal E(\mathfrak a)|}
      {\beta_0 q^{c-l}}
 \le \frac{\|\lambda\|_2\|\mathcal E\|_2}{\beta_0 q^{c-l}} .
\]
Both norms here use counting measure. The denominator uses the
size of the whole conditional interval even if the stratum is
small. By \eqref{eq:adjust-mass} and Parseval, twice the base-\(q\)
logarithm of this upper bound is at most
\[
 \begin{aligned}
 &v+d+s/2-u-2s+s_0-2(c-l)+O(\eta N)+o(N)\\
 &\hspace{22mm}=v-u-s-d_1+s_0+2l+O(\eta N)+o(N).
 \end{aligned}
\]
It is strictly negative with a linear margin by
\eqref{eq:room}. Summing over degrees,
scalars and the \(q^{o(N)}\) possible gcds, restoring the
polynomial normalization \(\beta_0^{-1}\), and averaging
in \(\pi,S\) preserves
an exponential saving. This proves the required mean
deviations and the lemma.
\end{proof}

\section{The sign on a square fibre}\label{sec:local}
\subsection{Local contributions to the discriminant}
The next lemma will be applied to \(D J_0 A\) and \(D e C\).
For a fixed derivative, the factorization sign is read from a
discriminant modulo eight. We isolate the factors at the multiple
critical places and at infinity, so only the simple critical places
vary. In this
subsection the degree \(n_0\) refers to a single polynomial.
For a root \(\alpha\) of a prime \(P\), use \(C^{[i]}(\alpha)\)
for the coefficient of \(x^i\) in \(C(\alpha+x)\), and
write \(\psi_P\) for the absolute trace character at \(P\).

\begin{lemma}\label{lem:witt-check}
Let \(C\) be monic of degree \(n_0>2(e_0-1)\),
\(C'=H^2\ne0\). Vary \(Y\in V_{e_0}\). Designate any
collection of simple primes of \(H\) as good. At the
remaining primes \(P\mid H\) fix \(Y\bmod P^{6v_P(H)+1}\).
Also fix the top \(3h\) coefficients of \(Y\) in its box,
or the whole box if it is shorter, where
\(h=n_0-1-2\deg H\). Then \(\mu(C+Y^2)\) is a constant
of modulus at most one on these fixed data times the
product at the good primes of
\[
  \one_{Y(\alpha)+\sqrt{C(\alpha)}\ne0}
  \,\psi_P\left(
  \frac{(Y'(\alpha)+\sqrt{C^{[2]}(\alpha)})^3}
       {C^{[3]}(\alpha)(Y(\alpha)+\sqrt{C(\alpha)})}\right).
\]
Use zero when the denominator vanishes.
\end{lemma}
\begin{proof}
A repeated root can occur only over \(P\mid H\), and
is detected by the vanishing in this display or a
fixed exceptional condition. Assume the reduction
is squarefree. Lift to the Witt ring \(W(k)\), with
\(L=\widetilde C+\widetilde Y^2\) monic of degree \(n_0\).
The sign of the Frobenius permutation on the roots of
\(L\bmod 2\) is \((-1)^{n_0}\mu(C+Y^2)\), by counting
cycles. Its value is the sign of unramified Frobenius on
the Vandermonde square root of the discriminant, since
the simple roots lift uniquely in unramified extensions.
The change in this sign from a factor \(1+4w\) in the
discriminant, up to unit squares modulo \(8\), is
\((-1)^{\Tr_{k/\F_2}(\bar w)}\). Indeed a square root
has the form \(1+2x\) with \(x^2+x=w\). The residue
equation splits over \(k\) exactly for trace zero, and
its roots lift uniquely. In particular units congruent
to one modulo eight are squares.

Compute the discriminant by the homogeneous resultant
of \(L,L'\), up to fixed sign, with all calculations
now modulo eight. Hensel factorization of the
homogenization of the derivative, of degree \(n_0-1\),
separates a unit scalar, finite monic blocks reducing
to \(P^{2v_P(H)}\), and a monic block in the reciprocal
variable \(z=1/t\) reducing to \(z^h\). These homogeneous
blocks have pairwise coprime reductions, with the scalar
fixed by the monic normalizations. Equivalently one may
lift them successively modulo \(2^j\). At each step the
linear map from corrections of the normalized factors and scalar
to the homogeneous error has trivial kernel. Reducing at each
factor kills every other term and the normalized correction has
smaller degree in its chart. The scalar correction is then zero.
The source and target both have dimension \(n_0\), proving
existence and uniqueness of the lift.
By multiplicativity, their contributions are the scalar
to power \(n_0\), the finite norms of \(L\), and the
norm of \(L^*(z)=z^{n_0}L(1/z)\) in the block at infinity.

Fix a base lift of \(Y\) in the class and lift differences
as multiples of the product of the indicated lifted prime
powers within the reduced degree bound for differences.
This can be done by lifting the polynomial quotient.
In the original exceptional finite block of multiplicity
\(2v\), the element \(\widetilde P^{2v}\) is divisible
by two. Hence \(\widetilde P^{6v}=0\) modulo eight
there, and both changes in \(L,L'\) vanish in this
block. Its factor and norm stay fixed.
At infinity the changes of \(L^*\) and \(n_0 L^*-z(L^*)'\)
are divisible by \(z^{3h+1}\) because the top \(3h\)
coefficients are fixed. In fact the degree
of the change of the square is at most \(2(e_0-1)-3h\)
by factoring a difference of squares. In the old block \(z^{3h}=0\)
when \(h>0\), so again the block and norm are fixed.
Moreover the quotient of the change in the reciprocal
derivative by this monic block has zero constant term,
since the block divides \(z^{3h}\). The complementary
constant term equals the unit scalar, the finite monic
factors having reciprocal constant one. When \(h=0\)
the scalar is the fixed leading coefficient \(n_0\)
of \(L'\).

It remains to compute one finite norm at a good prime.
Over the unramified ring with residue field \(k_P\)
use \(x=t-[\alpha]\), with \([\alpha]\) a lift of the
root, and write \(L=\sum f_j x^j\). The corresponding
quadratic block has relation \(x^2=2(\beta+\gamma x)\).
As \(C'=H^2\), the reduction of \(f_3\) is
\(H'(\alpha)^2\ne0\). Modulo four the derivative equation
gives
\[
             f_1+6\beta f_3=0,\qquad 2f_2+6\gamma f_3=0.
\]
Write \(L=U+2Vx\) in the block. Substitution modulo
four gives \(\bar V=\bar\gamma\bar f_2\) and
\(\bar U=\bar f_0\). In detail, the coefficient of \(x\)
in \(L\) modulo four is \(f_1+2\gamma f_2+2\beta f_3\),
and \(f_1+2\beta f_3\equiv0\bmod4\).
The norm of \(U+2Vx\) is
\(U^2+4\gamma VU\bmod 8\) by the quadratic relation.
After removal of the unit square, the coefficient of
four therefore reduces to
\[
           \frac{\bar f_2^3}{\bar f_3^2\bar f_0}.
\]
Here \(\bar f_0=C(\alpha)+Y(\alpha)^2\) and
\(\bar f_2=C^{[2]}(\alpha)+Y'(\alpha)^2\).
Taking the norm through the unramified field extension
applies the residue trace to the coefficient of four.
Taking a square root inside the absolute trace gives
the claimed formula. This compares any two nonvanishing
values in the class and completes the proof.
\end{proof}

\par\penalty-150\relax
\begin{samepage}
\paragraph{Comparison with the local phase of Wang, Du and Song.}
For a simple \(P\mid H\) write
\[
 C+Y^2=U^2+tH^2,\qquad U=A_1^2+tB_1^2,\qquad H=C_1^2+tD_1^2 .
\]
Work at a root \(\alpha\) of \(P\) and put \(\sigma=\alpha^{1/4}\).
Suppress evaluation at \(\alpha\). Since \(H=0\) there, the
coefficients of orders zero, two and three give
\[
 \begin{aligned}
 Y+\sqrt C&=U=(A_1+\sigma^2 B_1)^2,\\
 Y'+\sqrt{C^{[2]}}&=U'+\sqrt\alpha\,H'=(B_1+\sigma D_1)^2,\\
 C^{[3]}&=(H')^2=D_1^4 .
 \end{aligned}
\]
Thus the argument of \(\psi_P\) in Lemma~\ref{lem:witt-check}
is the square of
\[
              \frac{(B_1+\sigma D_1)^3}
                   {D_1^2(A_1+\sigma^2 B_1)} .
\]
The absolute trace is invariant under squaring. This gives exactly
the phase in Wang, Du and Song~\cite[Theorem~3.1, eq.~(3.4)]{WDS},
with the same vanishing convention at a pole. The proof above
also specifies how many coefficients must be fixed to hold the
other local factors and the contribution at infinity constant.
\end{samepage}

In applying the lemma on \(x=x_0+D y^2\), the changes
of the two multiplied polynomials are \((D J_0 Z y)^2\)
and \((DeW y)^2\). A loss of \(O(\eta N+1)\) in total
bad degree with multiplicities and leading defects thus
costs only \(O(\eta N+1)\) coefficients of \(y\).
One can impose the stronger conditions of fixing
the same top coefficients of \(y\) and fixing it modulo
the least common multiple of the exceptional powers.
This leaves a progression with multiplier prime to
all retained good places.

\subsection{Uniform control of the exceptional places}

Return to the original squarefree \(J_0,e\) under \eqref{eq:slopes}.
In this subsection fix \(D\in\cD\) with \(D\nmid J_0\), and put
\(H=H_D,\ K=K_D,\ h_0=\lceil\eta N\rceil\).
The events \(D\mid A\) or \(D\mid C\) are constant on \eqref{eq:fibre}
and have proportion at most \(2q^{-s}\) in \(x\), since \(s<m\)
and the slopes are units at \(D\). Outside them
\begin{equation}\label{eq:sign-multiply}
    \mu(A)\mu(C)=
    \mu(DJ_0)\mu(De)\,\mu(DJ_0A)\mu(DeC).
\end{equation}
This uses \((A,J)=(C,E)=1\) and is valid even for nonsquarefree
cofactors. In addition, \(H\) is a unit at every prime of
\(\widetilde J=DJ_0\). Indeed at such a prime \(H^2\) is
\(\widetilde J'A\), which is a unit.

\begin{lemma}\label{lem:reg}
Except for a proportion \(O(q^{-c_5N})\) of the parameters
\(W_*\in V_{L_x}\), with \(c_5>0\) depending on \(q,\delta,\eta\),
both \(H,K\) are nonzero. For \(H_i=H,K\) and
\(n_i=\deg(DJ_0A),\deg(DeC)\), respectively,
\[
 0\le n_i-1-2\deg H_i\le 2h_0+4 .
\]
From each of \(H,K\) one can remove prime powers of total
degree at most \(5h_0\), counting multiplicities, leaving simple
primes prime to \(D J E F\) and with no prime shared between
the two remaining products. Every retained prime of one is
coprime to the entire other polynomial.
\end{lemma}
\begin{proof}
The fixed polynomial
\[
       B_{\rm bad}=D J E F\sqrt{(D e J_0 F)'}
\]
is nonzero and has degree \(O(N)\). The valuation at \(D\) in
\(D e J_0 F\) is one, so this remains true even for \(F'=0\).
By \eqref{eq:HK} every shared prime is on this support.
Each form \(H_i\) has the shape \(p_i W_*+b_i\) with
\(p_1=J_0 Z,\ p_2=eW\). By \eqref{eq:res}, \((p_i,b_i)\)
divides \(Z\) or \(W\), respectively. Denote it by \(G_i\)
and write \(T=H_i/G_i=A_0 W_*+C_0\) with \((A_0,C_0)=1\).
The zero polynomial occurs at most once. Each prime of \(T\)
is prime to \(A_0\). For any squarefree divisor \(L\mid B_{\rm bad}\)
of degree \(>h_0\) the probability of \(L\mid T\) is at most
\(q^{-\min(\deg L,L_x)}\). There are \(q^{o(N)}\) such divisors.
Hence the total distinct degree of \(T\) on this support is at
most \(h_0\), apart from exponentially few parameters.

Write \(W_*=W_0^2+tW_1^2\), with independent uniform polynomial
boxes of dimensions \(\lceil L_x/2\rceil,\lfloor L_x/2\rfloor\).
A repeated prime of \(T\) divides
\[
     \sqrt{A_0 T'+A_0'T}=A_0 W_1+\sqrt{(A_0C_0)'}.
\]
The right side vanishes for at most one value of \(W_1\).
Otherwise it has \(O(N)\) prime divisors. For each candidate of
degree at least \(h_0/2\), the requirement that it divide \(T\)
prescribes \(W_0\) modulo that prime and costs at least \(h_0/2\)
coefficients. If all repeated primes are smaller and the largest
square divisor has root of degree \(>h_0\), then \(L^2\mid T\)
for some monic \(L\) with \(h_0/2\le\deg L\le h_0\), by collecting
prime factors with multiplicity. In the full \(W_*\)-box this
event costs at most \(\sum_L |L|^{-2}\ll_q q^{-h_0/2}\), since
\(2h_0<L_x\). Thus the degree with multiplicities on repeated
primes of \(T\) is at most \(3h_0\), using
\(j'\le3\lfloor j'/2\rfloor\) for \(j'\ge2\).
Remove these primes, the rest of the fixed support and \(G_i\).
Their total degree is at most \(3h_0+h_0+\deg G_i\le5h_0\).
All primes of \(G_i\) are on the fixed support.

Finally \(n_i=2\deg p_i+m+s+\iota_i\) for
\(\iota_1=\iota,\ \iota_2=1-\iota\).
The top free degree of \(p_i W_*+b_i\) is
\(\deg p_i+L_x-1\), within one of \(\lfloor(n_i-1)/2\rfloor\).
A larger defect than stated forces at least \(h_0\) consecutive
top coefficients of \(W_*\). The union of the exceptions just
bounded has exponentially small measure.
\end{proof}

\subsection{The translation and its two outputs}\label{sec:translate}

Call a fibre regular if it meets all conclusions of
Lemma~\ref{lem:reg} and \(D\nmid AC\). Work on a regular fibre
with \(T_D>0\). Write
\[
       D J_0 A=L^2+tH^2,\qquad R=\prod_{\pi\ {\rm retained\ in}\ H}\pi,
       \qquad H_0=H/R .
\]
The even and odd parts give the unique \(L,H\).
Let \(\mathcal L\) be the list of primes of \(K\) from its
specified factorization in Section~\ref{sec:directions}.
Because \(5h_0<\min(l,\tau N)\), the mark of degree \(l\) on
\(H\) belongs to \(R\), and all primes of \(\mathcal L\) are simple
and retained. In particular the degree of \(H_0\) is at most
\(5h_0\) and
\begin{equation}\label{eq:heights}
   \deg R=r_*+O(\eta N+1),\quad
   \deg H=r_*+O(\eta N+1),\quad
   \deg L\le r_*+O(\eta N+1).
\end{equation}
These follow from \(n_1=2(u-z_0)+m+s+\iota\).
For \(K\) keep only \(\mathcal L\) and freeze the rest of the
local data. Its residual degree is at most \(\lfloor\eta N\rfloor\).

Here is the exact shape of the resulting partition in \(y\).
For the two applications of Lemma~\ref{lem:witt-check} use
\(e_0=c+s+\deg p_i\). The required inequality reduces to
\(m+s+\iota_i>2(c+s-1)\), which follows from
\(c=\lceil(m-s)/2\rceil\). Fix the top \(6h_0+12\)
coefficients of \(y\), and its residue modulo the monic lcm
\(M\) of the exceptional prime powers specified in that lemma
on the two sides. Then \(\deg M\le 7(5h_0+5h_0+h_0)\)
and \(M\) is a unit at all retained primes.
Every nonempty part is of the form
\[
       y=y_*+M Y,\qquad Y\in V_{d_0},\qquad
       d_0=c-(6h_0+12)-\deg M\ge c-100h_0
\]
for large \(N\). The local constants of the lemma are fixed on it.
The partition can be chosen deterministically from the fibre data.

For a prime \(U\) of degree \(a\) and \(z\in V_b\) translate
\begin{equation}\label{eq:translate}
 y\longmapsto y+M U z^2,\qquad x\longmapsto x+D M^2 U^2 z^4 .
\end{equation}
Since \(a+2(b-1)<d_0\), every such translation is a permutation
of the part. We restrict \(U\) to those prime to \(R\widetilde J\).
Only \(O(N/a)\) primes are omitted, and the number available is
\(\gg_q q^a/a\), uniformly on the fibre. Any additive twist in
\(x\) becomes, up to a constant, a character in \(z\).

Let \(G=\mathcal A/R\), and let \(\psi_R\) be the product of
the absolute trace characters on its field factors. For \(p,h\in G\)
put
\[
 f_{p,h}(z)=\one_{p+z\in G^\times}\psi_R(h/(p+z)),
                 \qquad z\in V_b ,
\]
using zero off the unit locus. The translation adds \(Bz^2\)
to \(L\), where \(B=\widetilde J Z M U\). Define
\begin{equation}\label{eq:ph}
  p^2=L/B,\qquad h^2=\frac{(L'+\sqrt t\,H'+p^2 B')^3}
                                {B(H')^2}\pmod R .
\end{equation}
These formulas are well defined since \((B,R)=(H',R)=1\).
In particular \(L',B',H'\) are computed on the polynomials
before reduction.

\begin{lemma}\label{lem:local-output}
At any base point in the part, the translated product
\(\mu(A)\mu(C)\xi(x)\) is, as a function of \(z\), of the form
\begin{equation}\label{eq:translated}
     c_0 f_{p,h}(z)\chi(z)
         \prod_{\pi\in\mathcal L}g_\pi(z\bmod\pi),
\end{equation}
where \(|c_0|\le1\), \(\chi\) is a real additive character,
and the \(g_\pi\) are real and bounded by one.
All zeros of the pole mask are included, even if \(h\) is not a unit.
\end{lemma}
\begin{proof}
Use \eqref{eq:sign-multiply} and Lemma~\ref{lem:witt-check}
with the base point as origin. At a root of \(H\) the value
of \(L^2+tH^2\) is \(L^2\), its second Taylor coefficient is
\((L'+\sqrt t\,H')^2\), and its third is \((H')^2\).
With square increment \((B z^2)^2\), the local argument is
\[
        \frac{(L'+\sqrt t\,H'+B'z^2)^3}{(H')^2(L+Bz^2)} .
\]
Take a square root inside the trace. This gives a cubic in \(z\)
divided by \(H'\sqrt B(z+p)\). Polynomial division gives a
quotient of degree at most two and a term \(h/(z+p)\) with
\(h\) exactly as in \eqref{eq:ph}. In characteristic two the
character of the quotient is a constant times an additive
character. The denominator vanishes exactly where the local
sign is zero. On the \(K\)-side the square increment has square
root \(D eW M U z^2\). Its value and derivative at \(\pi\)
depend only on \(z\bmod\pi\), since \((z^2)'=0\). All other
factors are fixed, proving \eqref{eq:translated}.
\end{proof}

\section{Reciprocal phases with varying auxiliary moduli}
\label{sec:adaptive}

In \eqref{eq:translated} the list of primes in the last product
depends on the point being averaged. The next two lemmas let us
test many such points together after fixing \(R,p\).
The first takes a moment over both the pole and amplitude. The
second adds amplitudes at a fixed pole before taking box norms.

\subsection{A moment allowing all prime degrees}
For a finite abelian group \(V\) and subgroups \(H_1,\ldots,H_d\),
write
\[
 \|f\|_{H_1,\ldots,H_d}^{2^d}
 =\E_{z\in V,\ x_1\in H_1,\ldots,x_d\in H_d}
  \prod_{\omega\in\{0,1\}^d}
       \mathcal C^{|\omega|}f(z+\omega_1x_1+\cdots+\omega_dx_d)
\]
where \(\mathcal C\) is conjugation. The Gowers norm \(U^d\) has
all \(H_i=V\), including \(\|f\|_{U^1}=|\E f|\).
Take \(V=V_b\), \(b\asymp N\). Use \(f_{p,h}\) from
Section~\ref{sec:translate} for any monic squarefree \(R\)
of degree \(r\asymp N\), with \(p,h\) in \(G=\mathcal A/R\).

\begin{lemma}\label{lem:gowers-tail}
Fix \(d\ge1\) and \(\xi>0\). For some \(c>0\), uniformly
in \(R\) with the displayed degree bounds,
\[
 \#\{(p,h)\in G^2:\|f_{p,h}\|_{U^d}\ge q^{-cN}\}
                              \le q^{r+\xi N}
\]
for all sufficiently large \(N\).
\end{lemma}
\begin{proof}
We use \(d-1\) initial shifts in \(V_b\) and denote the
list of subset sums by \(\Delta\). In this proof let \(\rho\) denote a local constant in
\((0,\min(\xi/4,b/(4N)))\), independent of \(N\). For all but an
exponentially small proportion of shift tuples the product
of the primes of \(R\) at which some labels of \(\Delta\)
coincide has degree at most \(\rho N\). Indeed, otherwise
one of a bounded number of nonempty sums of shifts is
divisible by a divisor of \(R\) of degree at least a fixed
positive multiple of \(N\). The sum is uniform on \(V_b\)
and divisibility by a specified divisor \(T\)
has probability \(q^{-\min(b,\deg T)}\).
There are \(q^{o(N)}\) divisors. For \(d=1\) there is
no exception.

Fix such a good tuple and put
\[
 B(p,h)=\E_{z\in V_b}\prod_{\delta\in\Delta}
                                    f_{p,h}(z+\delta).
\]
For every sufficiently large fixed \(L\) we claim that
\begin{equation}\label{eq:full-moment}
                    \sum_{p,h}|B(p,h)|^{2L}
                            \le q^{r+\rho N+o(N)} .
\end{equation}
Expand using independent \(z_1,\ldots,z_{2L}\) and sum over
\(h\). For each tuple \((z_i)\), let \(Z\) count the allowed \(p\)
at which the following rational function vanishes.
\[
              \sum_{i=1}^{2L}\sum_{\delta\in\Delta}
                              \frac{1}{X+z_i+\delta}.
\]
By orthogonality the moment equals \(q^r\E_{(z_i)} Z\).
At each prime where the rational function is nonzero there
are \(O_{L,d}(1)\) choices of the coordinate of \(p\).
Their product costs \(q^{o(N)}\), since \(\omega(R)=o(N)\).
The initial collision primes cost at most \(q^{\rho N}\).

For any squarefree \(T\mid R\) away from those primes,
bound the probability that the rational function vanishes
identically at every prime of \(T\). At each such prime
each index \(i\) must share at least one pole with another
index. In the graph on the \(2L\) indices join indices
sharing a pole. In each component every vertex except its
least index has a prescribed difference with the least
index along some path, a sum of differences of labels
from \(\Delta\). Thus at least \(L\) of the \(z_i\)'s have
a prescribed residue relative to an earlier variable in the
same fixed ordering of indices. There are \(O_{L,d}(1)\)
choices of the entire prescription per prime. For a given
choice across the primes let \(T_i\) be the product of the
primes prescribing \(z_i\). Exposing the variables in order
bounds the probability by
\[
     q^{-\sum_i\min(b,\deg T_i)}
           \le q^{-L\min(b,\deg T)} .
\]
Here \(\sum_i\deg T_i\ge L\deg T\) and \(T_i\mid T\).
When \(T\ne1\), the second inequality follows by summing
\[
    \min(b,\deg T_i)\ge
         \frac{\deg T_i}{\deg T}\min(b,\deg T).
\]
This estimate works even when the paths and components
depend on the prime. Summing over \(T\) with weight
\(q^{\deg T}\), and taking \(Lb\ge r\), costs \(q^{o(N)}\).
This proves \eqref{eq:full-moment}.

The \(2^d\)-th power of the Gowers norm is the mean of
\(|B|^2\) over the initial shifts. The bad shifts have
exponentially small measure uniformly in the pair \((p,h)\).
Choose \(c\) small enough to absorb this measure. For a pair above the threshold, Jensen's
inequality applied to \(\one_{\rm good}|B|^2\) bounds
the mean of \(\one_{\rm good}|B|^{2L}\) below by
\(2^{-L}q^{-c2^d L N}\). Now sum over the pairs and
use \eqref{eq:full-moment}, choosing \(c\) also so that
\(\rho+c2^d L<\xi\).
\end{proof}

\subsection{Concatenating after addition of the amplitudes}

Here is the required consequence of Kuca's quantitative
concatenation theorem. The group on which we add amplitudes
is different from the group on which we form cubes.
In this subsection \(\delta\) denotes a correlation size and
\(s_0\) a bound for the number of factors, local to the next lemma.
Let \(G\) be a finite elementary abelian \(2\)-group with
\(|G|\le q^{C N}\). Let \(V\) be a finite abelian group.
For \(h\in G\) suppose \(f_h\) is a real function of
absolute value at most one on \(V\), with
\(f_h f_{h'}=f_{h+h'}\). This allows a common zero mask.
Let \(i\) be a random index in a finite probability space,
with amplitude \(h_i\in G\). Suppose
\begin{equation}\label{eq:packet-bias}
                 \E_{z\in V} f_{h_i}(z)g_i(z)=\delta
\end{equation}
for every index, where \(0<\delta\le1\) and \(g_i\) is a
product of at most \(s_0\) real \(1\)-bounded functions
invariant respectively by subgroups \(H_{j,i}\), possibly
times a character of order dividing two and a real constant
of absolute value at most one. Pad the lists
using the whole group. Suppose two independent indices
satisfy
\begin{equation}\label{eq:cross-period}
 \Pr\{H_{j,i}+H_{j',i'}\ne V\text{ for some }j,j'\}
                          \le q^{-\alpha N}
\end{equation}
for a fixed \(\alpha>0\). Write \(\mu\) for the law of \(h_i\).

\begin{lemma}\label{lem:amplitude-packet}
For any fixed \(0<\theta<\alpha/2\), there are a bounded
integer \(D_*\) and constants \(C_*,\epsilon_*>0\) depending
only on \(C,s_0,\alpha,\theta\) such that if
\(\delta\ge q^{-\epsilon_* N}\), there is a probability
measure \(\nu\) on \(G\) satisfying
\[
   \|\nu\|_\infty\le q^{\theta N}\|\mu\|_\infty,\qquad
   \E_{h\sim\nu}\|f_h\|_{U^{D_*}}\gg\delta^{C_*}.
\]
All assertions hold for sufficiently large \(N\).
\end{lemma}
\begin{proof}
Let \(\mu_j=\mu^{*j}\) for probability convolution and set
\(E_j=\sum_h\mu_j(h)^2\). Thus \(q^{-C N}\le E_j\le1\)
and the sequence decreases. Some even \(k\), with
\(2\le k\le 2\lceil C/\theta+2\rceil\), satisfies
\(E_{k-1}/E_k\le q^{\theta N}\), by multiplication of
the successive ratios. Take
\[
                         \nu(h)=\mu_k(h)^2/E_k .
\]
Since \(\mu_k(h)^2\le E_1 E_{k-1}\) by Cauchy--Schwarz
and \(E_1\le\|\mu\|_\infty\), this proves the first bound.

Write \(I=(i_1,\ldots,i_k)\) for \(k\) independent draws,
\(h_I=\sum h_{i_j}\) and \(g_I=\prod g_{i_j}\).
Conditionally on \(h_I=h\) use the original conditional
law of \(I\). We have
\begin{equation}\label{eq:energy-biased}
 \E_{h\sim\nu}\E_{I\mid h}\E_z f_h(z)g_I(z)
                                      \ge\delta^k .
\end{equation}
Indeed, multiply by \(E_k\) and introduce an independent
second tuple with the same sum, using the equality indicator.
Character orthogonality on \(G\) gives
\[
  \frac1{|G|}\sum_{\chi\in\widehat G}
  \widehat\mu(\chi)^k
    \E_z\left(\E_i\chi(h_i)f_{h_i}(z)g_i(z)\right)^k .
\]
By evenness and Jensen this is at least
\(\delta^k |G|^{-1}\sum_\chi\widehat\mu(\chi)^{2k}
=\delta^k E_k\). We use here the equality in
\eqref{eq:packet-bias}, which can also be arranged by
rescaling any larger signed correlations separately.

For two conditionally independent tuples over \(h\sim\nu\),
the chance of any failure of \eqref{eq:cross-period}
between their entries is at most
\[
                 k^2 q^{-\alpha N} E_{k-1}/E_k .
\]
In fact, after the offending two entries are fixed, the
probability that the two remaining sums have a prescribed
difference is at most \(E_{k-1}\). This is the reason for
the squared weighting of the law of the sums.

For each \(I\) the absolute correlation is bounded by
the box norm of \(f_h\) with all \(k s_0\) listed directions
and two additional copies of \(V\). To see this, write
\(z=x+\sum_j v_j\) with \(x\) uniform on \(V\) and independent
\(v_j\) uniform on their respective subgroups, including the
two extra ones. Each invariant factor is independent of the
corresponding \(v_j\). Split the character into two factors,
one omitting the first extra variable and the other omitting
the second. For fixed \(x\), successively apply Cauchy--Schwarz
in all variables other than \(v_j\), eliminating the factor
independent of \(v_j\) and doubling that variable. After all
steps and averaging in \(x\) by Jensen, the cube base is
uniform on \(V\) and the differences between the two copies
of each variable are independent uniform subgroup increments.
This gives the claimed box norm bound.

For precision, put \(t=k s_0+2\), and denote the
subgroups including the two extra directions by
\(H_{j,I}\). For each fixed \(h\), apply
\cite[Proposition 2.3 and Corollary 2.4]{Kuca}
on \(V\) to the conditional law of \(I\). The latter
corollary gives
\[
 \left(\E_{I\mid h}\|f_h\|_{H_{1,I},\ldots,H_{t,I}}^{2^t}
       \right)^{O_t(1)}
 \le
 \E_{I_1,\ldots,I_{2^t}\mid h}
 \|f_h\|_{\{H_{j,I_u}+H_{j,I_v}:\,
                     j\le t,\ 1\le u<v\le 2^t\}} .
\]
The indices on the right are independent conditional
draws. Finite probability weights follow by repetition
and approximation. The result applies to finite abelian
groups of arbitrary characteristic.
Every resulting direction is \(V\) except on tuples of
total probability \(O_{C,s_0,\theta}(q^{-(\alpha-\theta)N})\)
after averaging over \(\nu\), by the preceding estimate
and a union bound over pairs of draws. Taking \(D_*\)
to be the largest resulting number of directions and
using monotonicity of the Gowers norms, the right hand
side after averaging is bounded above by
\(\E_{h\sim\nu}\|f_h\|_{U^{D_*}}+O(q^{-(\alpha-\theta)N})\).
By Jensen and \eqref{eq:energy-biased} the averaged
left hand side is at least \(\delta^{C_*}\), with a
fixed power \(C_*\) enlarged over the finitely many
possible \(k\). The same maximum convention applies to \(D_*\).
Choose
\(\epsilon_*\) small compared to the finitely many powers
used to absorb the exceptional probability.
\end{proof}

For polynomial intervals, the relevant subgroups are
\[
             H_\pi=\{z\in V_b:\pi\mid z\}.
\]
When \(\pi,\pi'\) are distinct primes of degrees \(<b/2\),
\(H_\pi+H_{\pi'}=V_b\) by the Chinese remainder theorem.
Thus \eqref{eq:cross-period} follows from a bound on
the probability of a shared prime between independent
samples in the same class. It is essential that this
bound hold after the pole has been fixed.

\section{Counting pairs with equal poles}\label{sec:conic}

\subsection{Samples and the three counts}

Keep \(F,u,v,\iota\) fixed. A sample is a tuple \((J,E,x,D,U)\)
as in Sections~\ref{sec:directions} and \ref{sec:translate}, after
the square-part cuts, with a regular fibre, \(T_D>0\), \(D\nmid J_0\)
and \((U,R\widetilde J)=1\). The auxiliary data are chosen as there.
In particular
\begin{equation}\label{eq:sample}
 \begin{gathered}
 J=J_0 Z^2,\quad E=e W^2,\quad \widetilde J=D J_0,\quad
 \widetilde J A=L^2+tH^2,\quad H=H_0 R,\\
 B=\widetilde J Z M U,\qquad \deg\widetilde J=j-2z_0,\qquad
 \deg M+\deg H_0=O(\eta N+1).
 \end{gathered}
\end{equation}
Here \(M\) is the multiplier of the frozen progression in \(y\),
and \(U\) the translation prime. These choices are independent
of the shift \(z\). The residue data \(p,h\) are given by
\eqref{eq:ph} at the base point. The class of a sample is
\(\mathfrak c=(H,R,p)\). In particular \(D\) is allowed to vary
\emph{within} a class. The marks of a sample in the following
counts are the primes of \(\mathcal L\) on \(K\). We separately use
the fact that \(R\) contains a prime of degree \(l\).

For any subcollection of the samples let \(n_{\mathfrak c}\)
be the class size, \(m_{\mathfrak c,h}\) the size at a given
amplitude, and \(b_{\mathfrak c}\) the number of ordered pairs
in the class sharing at least one mark of \(\mathcal L\).

\begin{proposition}\label{prop:energy}
For some \(\gamma,\gamma'>0\), independent of small enough
\(\eta\), one has
\begin{align}
 \sum_{\mathfrak c} n_{\mathfrak c}^{\,2}
      &\le q^{2T_*-2r_*+O(\eta N)+o(N)}, \label{eq:pairs}\\
 \sum_{\mathfrak c,h} m_{\mathfrak c,h}^{\,2}
      &\le q^{2T_*-2r_*-\gamma' N+O(\eta N)+o(N)},\label{eq:sameh}\\
 \sum_{\mathfrak c} b_{\mathfrak c}
      &\le q^{2T_*-2r_*-\gamma N+O(\eta N)+o(N)}.\label{eq:shared}
\end{align}
\end{proposition}

To interpret the exponents, there are at most \(q^{T_*}\) samples,
and the possible \(H,R,p\) have count at most
\(q^{2r_*+O(\eta N)+o(N)}\) by \eqref{eq:heights} and \(R\mid H\).
Thus the first bound has the scale of the sum of squared sizes for
a uniform distribution of all the samples. In the next two bounds
we need an additional saving after the pole has already been fixed.

We prove \eqref{eq:pairs} in this section and the other two
bounds in Section~\ref{sec:extra}. All counts are upper bounds
over the entire sample space. In particular they do not assume
that samples giving large correlations form a random subset.

Subscripts \(1,2\) now label the two samples. We may fix
\(Z_i,W_i,M_i,H_0\) at cost \(q^{O(\eta N)+o(N)}\), and
fix auxiliary degrees at polynomial cost. Given \(\widetilde J_i\)
there are only \(q^{o(N)}\) choices of \(D_i\), by the divisor
bound. For fixed \(H\) we have the original congruence
\begin{equation}\label{eq:recover-e}
     e_i\equiv \frac{D_i J_{0i}' F}{W_i^2 H^2}\pmod{J_{0i}}
\end{equation}
by \eqref{eq:res}. It leaves at most \(q^{\Delta+O(\eta N)+O(1)}\)
choices per sample. The modulus here is \(J_{0i}\), even when
the direction is large. Given \(H,L_i,\widetilde J_i\), the
cofactor \(A_i\) is determined. Then \(E_i,J_i\) determine \(C_i\)
and \(x_i\) by \eqref{eq:det} and \eqref{eq:free}. This explains
why the next counts suffice. We never multiply by the number
of unrestricted lists of marks. They are read off from the
recovered sample.

Let \(I=(\widetilde J_1,\widetilde J_2)\), \(g=\deg I\), \(w=j-g\),
and put
\[
 \widetilde J_i=I X_i,\qquad B_{0i}=Z_i M_i U_i,\qquad
 V_i=X_i B_{0i},\qquad B_i=I V_i,\qquad V=V_1+V_2 .
\]
Then \(I,X_1,X_2\) are pairwise coprime and squarefree,
\(\deg X_i=w+O(\eta N+1)\). Equality of the two poles gives
\begin{equation}\label{eq:poleeq}
 L_1 V_2+L_2 V_1=R T,\qquad \deg T\le w+a+O(\eta N+1).
\end{equation}
For a squarefree polynomial \(Q\) write \(\vartheta_Q\) for
the square root of \(t\bmod Q\). We have
\(L_i\equiv \vartheta_{\widetilde J_i} H\bmod\widetilde J_i\)
by \eqref{eq:sample}. Thus
\begin{equation}\label{eq:polecrt}
 T\equiv\vartheta_Q H_0 V\bmod Q,\qquad Q=I X_1 X_2 .
\end{equation}
Indeed modulo \(X_i\) the term containing \(V_i\) vanishes,
and modulo \(I\) both \(L_i\) have the same residue. We can
cancel \(R\) since \((H,\widetilde J_i)=1\).
The new condition is independent of \(R\). If \(V\ne0\),
\(T^2+tH_0^2 V^2\ne0\) since \(t\) is not a rational square.
Consequently \(I\) has at most \(q^{o(N)}\) choices as a divisor
of this polynomial after \(X_1,X_2,U_1,U_2,T\) are given.

\subsection{A conic over \texorpdfstring{\(k(t)\)}{k(t)}}
We use a single geometric bound for distinct and coincident
translation primes. All implicit degree tolerances in the lemma
are fixed multiples of \(\eta N+1\).

\begin{lemma}\label{lem:conic}
Let \(w,A_0\ge0\) be \(O(N)\). Fix nonzero polynomials \(b_1,b_2\)
of degrees \(\le A_0+O(\eta N+1)\), with
\(\deg(b_1,b_2)=O(\eta N+1)\). Count coprime monic \(X,Y\) of
degrees \(w+O(\eta N+1)\), together with a polynomial \(T\)
of degree \(\le w+A_0+O(\eta N+1)\), satisfying
\[
       b_1 X+b_2 Y\ne0,\qquad
       XY\mid T^2+t(b_1 X+b_2 Y)^2.
\]
If \(w<A_0\), assume also that \(XY\) is squarefree.
In both ranges the number of triples is bounded above by
\[
                      q^{w+A_0+O(\eta N)+o(N)} .
\]
\end{lemma}
\begin{proof}
For \(w<A_0\) the congruence determines \(T\bmod XY\)
by perfectness of the residue fields. The \(q^{2w+O(\eta N+1)}\)
choices of \(X,Y\) and at most
\(q^{A_0-w+O(\eta N+1)}\) lifts suffice.

Let \(w\ge A_0\). For some polynomial \(C_0\ne0\) of degree
\(\le2A_0+O(\eta N+1)\), the triples lie on
\begin{equation}\label{eq:cone}
       T^2+t(b_1 X+b_2 Y)^2=C_0 X Y .
\end{equation}
For fixed \(C_0\) this is a smooth conic over \(k(t)\).
Indeed the first two partial derivatives force \(X=Y=0\)
at a singular point, which is impossible. Each projective
point represents at most one of the triples because \((X,Y)=1\)
and \(X\) is monic.

Put \(e_0=\deg\rad C_0\). Differentiate \eqref{eq:cone}
in \(t\) and reduce modulo a prime of \(C_0\) which does
not divide both \(b_i\). We obtain
\[
             b_1^2 X^2+C_0' X Y+b_2^2Y^2=0 .
\]
This is a nonzero homogeneous binary quadratic. Since \(X,Y\)
cannot vanish together, it allows at most two projective
ratios, and \(T\) is then determined projectively by
\eqref{eq:cone}. The total degree omitted from \(\rad C_0\)
is \(O(\eta N+1)\). Partition into these projective residue
classes for all the retained primes at once, with at most
\(2^{\omega(C_0)}=q^{o(N)}\) classes. Within a class the
determinant of any three rows \((X,Y,T)\) is divisible by
the square of each retained prime, by proportionality modulo
the prime.

Choose a further prime \(P\nmid C_0\) of degree
\[
        w+A_0/3-2e_0/3+O(\eta N+\log N)
\]
large enough that \(3\deg P+2e_0-O(\eta N+1)\) strictly
exceeds the degree bound \(3w+A_0+O(\eta N+1)\) on this
determinant. Such a choice is possible since
\(w+A_0/3-2e_0/3\ge-O(\eta N+1)\), and one may take
\(\deg P\ge3\log_q N\). The prime polynomial theorem
then supplies a prime outside \(C_0\).

There are at most \(|P|+1\) projective reductions at \(P\),
one for each ratio. Three rows with the same reduction
have determinant divisible by \(P^3\). For instance, in the
chart \(X=1\) over the local ring at \(P\), write two points
as \((1,y,z),(1,\widetilde y,\widetilde z)\).
Their difference in the equation gives
\[
       C_0(y-\widetilde y)=(z-\widetilde z)^2+
                         t b_2^2 (y-\widetilde y)^2 .
\]
Thus their \(y\)-coordinates agree modulo \(P^2\).
Subtracting one normalized row from the other two now
gives \(P^3\) in the determinant. The chart \(Y=1\)
works identically. All determinants vanish by degree.
A line contains at most two distinct points on a smooth
conic, so each joint class contains at most two triples.

For each \(e_0\) there are at most \(q^{e_0+o(N)}\)
choices of \(C_0\). Choose the monic radical, the scalar,
then the multiplicity vector of total sum \(O(N)\)
on \(o(N)\) primes. The latter costs \(q^{o(N)}\)
by the binomial bound. Summing the estimates gives exponent
at most
\[
 \max_{e_0\le 2A_0+O(\eta N+1)}
      (w+A_0/3+e_0/3)+O(\eta N)+o(N)
                \le w+A_0+O(\eta N)+o(N).
\]
\end{proof}

\subsection{Lifting from the conic}
\begin{proof}[Proof of \eqref{eq:pairs}]
First suppose \(V\ne0,\ U_1\ne U_2\). Fix both \(U_i\).
Use Lemma~\ref{lem:conic} on \(X_1,X_2,T\) with \(A_0=a\)
and \(b_i=H_0 Z_i M_i U_i\). Its gcd hypothesis follows
from the distinctness of \(U_i\) and the small degrees of
the other factors. The condition on \(T\) holds by \eqref{eq:polecrt}.
Restoring the two \(U_i\) gives at most
\begin{equation}\label{eq:beforeH}
             q^{w+3a+O(\eta N)+o(N)}
\end{equation}
choices, including recovery of \(I\) as above, all before
choosing \(H\).

For a given \(H\) (so \(R=H/H_0\)), compare two lifts
in \eqref{eq:poleeq}. By the prescribed congruences
on \(L_i\) the differences have the form
\(\Delta L_i=I X_i Y_i\) with \(\deg Y_i\le d_1+O(\eta N+1)\).
Consequently
\[
                   Y_1 B_{02}=Y_2 B_{01}.
\]
Since \(\deg(B_{01},B_{02})=O(\eta N+1)\),
\(B_{01}/(B_{01},B_{02})\) divides \(Y_1\), and \(Y_2\)
is determined. Thus the number of lifts for each \(H\)
is at most \(q^{d_1-a+O(\eta N+1)}\). The \(H\)-box costs
\(q^{r_*+O(\eta N+1)}\) and the two \(e_i\) cost at most
\(q^{2\Delta+O(\eta N+1)}\). The combined exponent before
allowances is
\begin{equation}\label{eq:account}
     w+3a+d_1-a+r_*+2\Delta=2T_*-2r_*-g .
\end{equation}

Suppose \(V\ne0,\ U_1=U_2=U\). As \(U\nmid R\),
\(U\mid T\). Cancel \(U\) in \eqref{eq:poleeq} and
repeat the reduction giving \eqref{eq:polecrt} for \(T/U\)
with the \(U_i\) removed. This time apply Lemma~\ref{lem:conic}
with \(A_0=0\), \(b_i=H_0 Z_i M_i\).
There are at most \(q^{w+a+O(\eta N)+o(N)}\) choices
before \(H\), including \(U\) and recovery of \(I\).
The lift count is at most \(q^{d_1+O(\eta N+1)}\),
using \(Y_1\) alone. Thus the exponent saves another \(a\)
over \eqref{eq:account}.

If \(V=0\), then \(B_1=B_2\). At fixed \(H\) choose the
first \(\widetilde J_1,U_1\), and recover the second from
divisors of \(B_1\) at subexponential cost. The residue
of \(L_1\bmod\widetilde J_1\) is prescribed, leaving
at most \(q^{d_1+O(\eta N+1)}\) choices. The pole condition
gives \(L_2=L_1\bmod R\), with \(q^{O(\eta N+1)}\) lifts
by \eqref{eq:heights}. This contributes exponent at most
\(j+a+d_1+r_*+2\Delta=2T_*-2r_*-a\) before allowances.
Summing over \(g\) and all the fixed small data proves
\eqref{eq:pairs}. In each subsequent count we can therefore
take \(V\ne0,\ U_1\ne U_2\). We can also discard any
\(g>\tau N\) at the cost of an exponentially small contribution
on the scale of \eqref{eq:pairs}.
\end{proof}

\section{Two exceptional kinds of pairs}\label{sec:extra}
\subsection{Equality of amplitudes at one prime}
\begin{proof}[Proof of \eqref{eq:sameh}]
Use \eqref{eq:beforeH} with \(V\ne0,\ U_1\ne U_2\).
We will use a single prime of \(R\), keeping the full
\(R\) in the definition of the class.
Fix the remaining collision
data including \(T,H_0\), before choosing \(R,L_1,L_2\).
The bound used for these last three polynomials is
\[
                    q^{r_*+d_1-a+O(\eta N)+o(N)} .
\]
We improve it when \(h_1=h_2\). Let \(\pi\mid R\) have
the specified degree \(l\). If \(\pi\mid V\) there are
\(O(N/l)\) such candidates, and imposing \(\pi\mid R\)
saves \(q^l\) up to the degree allowances. Take
\(\pi\nmid V\) in what follows.

At this prime put
\[
       W_i^*=L_i'+p^2 B_i'+\sqrt t\,H' \pmod\pi .
\]
Then
\begin{align}
 V_2 W_1^*+V_1 W_2^*
             &= R'(T+\sqrt t\,H_0 V)\pmod\pi ,
                 \label{eq:h-linear}\\
               V_2(W_1^*)^3&=V_1(W_2^*)^3\pmod\pi .
                 \label{eq:h-cubic}
\end{align}
For the first equation differentiate the polynomial identity
\(L_1 V_2+L_2 V_1=R T\), then reduce modulo
\(\pi\) and use \(L_i=p^2 I V_i\bmod\pi\). In
\(V_2 B_1'+V_1 B_2'\) the terms in \(I'\)
occur twice and cancel. This computation does not
differentiate a residue congruence.
The second follows from equality of the squares of the amplitudes
in \eqref{eq:ph}, since \(H'\) is a unit at \(\pi\). At fixed \(R\bmod\pi^2\)
these equations allow at most three values of \(W_1^*\).
Indeed, with \(c_\pi=R'(T+\sqrt t\,H_0V)\) in the residue field,
eliminating \(W_2^*\) gives
\[
       V_2 V_1^2 (W_1^*)^3+(c_\pi+V_2W_1^*)^3=0.
\]
Its leading coefficient is \(V_2(V_1+V_2)^2\ne0\).
Both \(V_i\) are units. No division by an amplitude occurs.

For a fixed \(R\bmod\pi^2\) divisible by \(\pi\),
and a fixed \(R\bmod U_1\), the residue of \(L_1\bmod U_1\)
is prescribed. Indeed use the collision equation modulo
\(U_1\) if \(U_1\nmid V_2\). Otherwise \(U_1\mid X_2\)
with multiplicity one, because the two translation primes
are distinct and the other factors of \(B_{02}\) are
small. In this case \(U_1\mid T\) by the collision equation
and \((U_1,R)=1\). Divide that equation by \(U_1\).
The coefficient \(V_2/U_1\) of \(L_1\) is now a unit
modulo \(U_1\). The residue \(L_2\bmod U_1\) is already
\(\vartheta_{U_1}H_0 R\bmod U_1\), which determines
\(L_1\bmod U_1\) as asserted.

Now count \(L_1\) first. In the class just specified
the \(l\) further linear conditions for any one value
\[
        L_1'+(B_1'/B_1)L_1
                    = W_1^*+\sqrt t\,H_0 R'\pmod\pi
\]
are independent. Here \(p^2\) has been replaced by \(L_1/B_1\).
No separate choice of \(p\) enters the count. The independence follows
by prescribing the value and derivative modulo
\(\pi\) through a lift modulo \(\pi^2\), since \(a+2l< r_*\) with a linear
margin. The count is at most
\(3q^{r_*-a-l+O(\eta N+1)}\).
Once \(L_1\) is given, \(R\bmod\widetilde J_1\) is
prescribed at every prime except possibly \(t\), by
\(L_1\equiv\vartheta_{\widetilde J_1} H_0 R\), since
\(H\) is a unit there. The one possible exception costs
at most a constant. The three moduli
\(\widetilde J_1,U_1,\pi^2\) are pairwise coprime and
their total degree is less than \(r_*\) with a linear
margin, because \(a+2l<d_1\). Hence there are at most
\(q^{r_*-j-a-2l+O(\eta N+1)}\) choices of \(R\).
The polynomial \(L_2\) is then determined by the collision
equation.

Restore the \(q^{l+a}\) choices of the two initial
residues of \(R\). For this \(\pi\) the exponent is at
most
\[
 \begin{aligned}
 &(l+a)+(r_*-a-l)+(r_*-j-a-2l)+O(\eta N)+o(N)\\
 &\qquad=r_*+d_1-a-2l+O(\eta N)+o(N).
 \end{aligned}
\]
There are at most \(q^l\) choices of \(\pi\), which
saves a factor \(q^l\) up to allowances. Restoring
the \(e_i\) as in \eqref{eq:account} proves \eqref{eq:sameh},
for example with \(\gamma'=\rho/2\). This argument counts all
collisions, including those at amplitude zero.
\end{proof}

\subsection{A common mark on the longer derivatives}

\begin{proof}[Proof of \eqref{eq:shared}]
Take \(V\ne0,\ U_1\ne U_2,\ g\le\tau N\). In the count
\eqref{eq:beforeH} fix all data through \(I,T\) and the
factors \(D_i\mid\widetilde J_i\). If \(\pi\) is a candidate
common mark, write \(k_\pi=\deg\pi\in[\tau N,2\tau N]\).
It is prime to \(D_1D_2 J_1 J_2 E_1 E_2 F\). The two
conditions \(K_i\equiv0\bmod\pi\) imply, by \eqref{eq:HK},
\begin{equation}\label{eq:markeq}
             e_i^2 W_i^2 H^2=(D_i e_i J_{0i} F)'
                                          \pmod\pi,\qquad i=1,2.
\end{equation}
For a given \(H\) and \(e_i\bmod\pi\), this prescribes
\(e_i'\bmod\pi\) since \(D_i J_{0i}F\) is a unit. We may
count \(H\) in a full box \(V_{d_H}\) with
\(d_H=r_*+O(\eta N+1)\), keeping only the conditions actually
used. For every \(H\) that can arise the lift bound on the
\(L_i\) in \eqref{eq:account} is uniform. If \(H\) fails to
give a lift we simply use that same upper bound. Thus, after
\eqref{eq:beforeH}, we can even ignore the condition \(H_0\mid H\)
in this part of the argument.

Write
\[
 e_i=e_{i,0}(H)+J_{0i} L_i^*,\qquad
 e_{i,0}(H)=\frac{D_i J_{0i}' F}{W_i^2 H^2}\bmod J_{0i},
                    \qquad \deg e_{i,0}<\deg J_{0i}.
\]
For \(J_{0i}=1\) take \(e_{i,0}=0\). Here \(L_i^*\)
is a quotient polynomial, unrelated to \(L_i\).
The quotient has at most \(q^{\Delta+O(\eta N)+O(1)}\)
choices. If \(\deg e_i<\deg J_{0i}\) we can simply set
\(L_i^*=0\) and allow all interpolated residues, dropping
the degree condition for an upper bound.

\emph{Case 1. A long quotient.}
If \(\Delta\ge\epsilon N/100\), then at fixed \(H\) both
monic quotient boxes have at least \(2k_\pi\) free coefficients
when \(\eta\) is small. The residues \(e_i\bmod\pi^2\) in the
two enlarged boxes are independent and uniform, since the
multipliers \(J_{0i}\) are units. For fixed \(\pi\) the cost
of \eqref{eq:markeq} is \(q^{-2k_\pi}\). At most
\(q^{k_\pi}\) choices of \(\pi\) occur at each degree. This
saves an exponential factor in \eqref{eq:account}.

\emph{Case 2. A lower bound on \(u\).}
Suppose \(u\ge\epsilon N/100\). We need this case only if
the first did not apply. Fix the two quotients and retain
the unit mask \((H,J_{01}J_{02})=1\). We show that the three coordinates
\begin{equation}\label{eq:common-three}
           H\bmod\pi,\qquad e_1\bmod\pi^2,\qquad
                                          e_2\bmod\pi^2
\end{equation}
with that mask have joint point masses bounded by
\[
            q^{-5k_\pi}+O(q^{-c_0N})
\]
for \(c_0=\epsilon/3000\). We normalize by the size of the full box.
For a character involving only the first coordinate, use
inclusion--exclusion on the unit mask. Multiples of a
divisor of the mask with degree at most the dimension of
the box minus \(k_\pi\) give exact uniformity modulo \(\pi\).
Larger divisors have total density at most
\(q^{-d_H+k_\pi+o(N)}\).
Thus the zero pair of frequencies on \(e_1,e_2\) contributes
at most the main bound and an exponentially small error.

For another frequency use the partial fractions of
\(e_{i,0}/J_{0i}\) at the roots \(x\) of \(J_{0i}\).
The contribution at \(x\) to \(e_{i,0}\bmod\pi^2\) is
\[
       \frac{D_i(x)F(x)}{W_i(x)^2 H(x)^2}\,
                       \frac{J_{0i}(t)}{t-x}\pmod{\pi^2}.
\]
For a nonzero additive frequency on this ring, represent
it by a nonzero \(k\)-linear functional followed by the
absolute trace. Applied to \(J_{0i}(t)/(t-x)\) as a
function of \(x\), it has numerator of degree at most
\(2k_\pi-1\) over denominator \(\pi(x)^2\), and is nonzero.
For the degree bound let \(x\) be an indeterminate.
In the ring modulo \(\pi(t)^2\) write
\[
 \frac{1}{t-x}=
 \frac{\pi(x)^2-\pi(t)^2}{(t-x)\pi(x)^2} .
\]
The difference quotient is polynomial of degree at most
\(2k_\pi-1\) in \(x\). For nonvanishing, \(J_{0i}\)
is a unit modulo \(\pi^2\), and expansion
of \(1/(t-x)\) at infinity in \(x\) gives, up to signs,
the basis \(1,t,\ldots,t^{2k_\pi-1}\) in its first \(2k_\pi\)
coefficients. The factors \(D_i,F,W_i\) are units at the
indicated roots. Thus after combining the two frequencies,
taking square roots inside the trace and grouping conjugate
roots, the result is a product of one-pole reciprocal
characters in \(H\). More explicitly, on a conjugacy class
of roots the sum becomes a field trace, and
\(\Tr(\alpha/H(x)^2)=\Tr(\sqrt{\alpha}/H(x))\) for the
absolute trace. The fixed quotients contribute only a
constant phase. At the exclusive roots of an index
with nonzero frequency, all but at most \(2k_\pi-1\)
geometric coordinates have nonzero coefficient. At the
common roots the coefficients may cancel. In particular
the active squarefree modulus \(Q_{\rm act}\) has degree \(s'\) satisfying
\[
             u-g-2k_\pi-O(\eta N+1)\le s'\le 2u .
\]

We give the uniform estimate for this character sum.
The full \(H\)-box may be taken to be \(V_{d_H}\) with
\(d_H=r_*+O(\eta N+1)\). The frequency in \(H\bmod\pi\)
is an additive twist. The remaining unit mask at inactive
primes is removed by inclusion--exclusion. Terms imposing
a multiple of a divisor of degree \(>\beta N\) have total
density at most \(q^{-\beta N+o(N)}\). In the other terms
the resulting variable has dimension
\(d'\ge d_H-\beta N\), with unit scalings at the active
primes. If \(s'\ge d'\), evaluation is injective.
Extend the additive twist to the full residue ring and
complete the affine subspace by additive characters.
Its indicator has Fourier norm one. Each complete sum
is at most \(2^{\omega(Q_{\rm act})}q^{s'/2}\) by \eqref{eq:kloo} at the active primes, including arbitrary
linear twists. The normalized bound is at most
\[
          q^{s'/2-d'+o(N)}
                  \le q^{-d_1+\beta N+O(\eta N)+o(N)} .
\]
If \(s'<d'\), evaluation on the active modulus is
surjective. A twist nontrivial on the kernel gives zero.
Otherwise the same complete sums have normalized product
at most \(2^{\omega(Q_{\rm act})}q^{-s'/2}\).
Here \(s'\ge\epsilon N/200\) for large \(N\)
by \(g\le\tau N\), and \(d_1\ge\delta N/2-O(1)\).
Thus the estimates give the required \(c_0\) by Fourier
inversion on \eqref{eq:common-three}. The factor
\(q^{-5k_\pi}\) in inversion cancels the number of
frequencies in the uniform error estimate.

Of the \(q^{5k_\pi}\) possible triples, at most
\(q^{3k_\pi}\) satisfy \eqref{eq:markeq} by the two
independent derivative prescriptions. The resulting upper
bound for the fraction at a given degree, summed over \(\pi\),
is
\[
           q^{-k_\pi}+O(q^{4k_\pi-c_0N}).
\]
Since \(8\tau<c_0\), summing over degrees still saves an
exponential factor.

\emph{Case 3. Both \(u\) and \(\Delta\) are small.}
The remaining possibility is \(u,\Delta<\epsilon N/100\).
Then \(s=\epsilon N+O(1),\ u\le s/50,\ j<a\) with
linear margins, by \eqref{eq:room} and \eqref{eq:a}.
Let \(Q_0=[J_{01},J_{02}]\). Fix the residue of \(H\)
modulo \(Q_0\), and hence the residues of \(e_i\)
modulo \(J_{0i}\), then their two quotients. The
critical conditions for a shared prime imply divisibility
by that prime of the polynomial
\[
 \mathcal B=(D_1 e_1 J_{01}F)'(e_2 W_2)^2+
                  (D_2 e_2 J_{02}F)'(e_1 W_1)^2 .
\]
If \(\mathcal B\ne0\), the number of candidates is
\(O(1/\tau)\), and each prescribes \(H\bmod\pi\)
by the first critical condition. Its coefficient \(e_1W_1\)
is a unit there, since the lists exclude the primes of
the corresponding slope \(E_1\). This saves \(q^{\deg\pi}\)
as a factor in the unrestricted \(H\)-box, since
\(\deg Q_0+\deg\pi\le2u+2\tau N<r_*\).
We used only necessary conditions on \(H\) after fixing
the collision data independent of \(H\), so the uniform
lift bound still applies.

For \(\mathcal B=0\) restart the count before
\eqref{eq:beforeH}. Choose
\(J_{01},J_{02},e_1,e_2,D_1\) outright, and ignore
the conditions on \(H\) determining the two residues
of the \(e_i\). In this restart we count only actual
monic \(e_i\), so both are nonzero. At fixed small factors, differences \(Y\)
between choices of \(D_2\) have degree \(<s\) and
\((Y e_2 J_{02}F)'=0\). Thus \(Y\) is the squarefree
part of \(e_2 J_{02}F\) times a square, with at most
\(q^{\lceil s/2\rceil}\) choices including zero. Both
\(\widetilde J_i\) are now given, and so is \(I\).
Choose \(U_1,U_2\) freely and use the trivial
\(q^{a-j+g+O(\eta N+1)}\) lifts of \(T\) in
\eqref{eq:polecrt} modulo \(X_1X_2\),
valid since \(j<a\). The exponent up to this point,
including the two \(e_i\), is bounded by
\[
 \begin{aligned}
 &2u+2v+3s/2+2a+(a-j+g)+O(\eta N)+o(N)\\
 &\qquad= j+3a+2(v-u)-(s/2-2u-g)+O(\eta N)+o(N).
 \end{aligned}
\]
The free \(H\)-box and the \(L_i\)-lift count are
unchanged. Since \(u\le s/50\) and \(g\le\tau N\),
this gives a linear saving, completing the common-mark
proof also in this case.

All cases allow \(\gamma=\tau/2\) in \eqref{eq:shared}
with the displayed \(O(\eta N)+o(N)\) allowances. Together
with the preceding two counts this proves
Proposition~\ref{prop:energy}.
\end{proof}

\section{Completion of the signed estimate}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:signs}]
For each slope pair choose a maximizing additive character
in \eqref{eq:signs} and an exterior scalar of modulus one
making the sum nonnegative. These choices are fixed throughout
the direction averages. We explain the normalization, the
selection by correlation, and the order of the small parameters.

\paragraph{Insertion of the weights.}
After the square-part cuts, fix \(E,Z\) and extend the bounded
summand by zero from the original \(J_0,x\) to the enlarged
interval of Section~\ref{sec:directions}. By
Lemma~\ref{lem:long-dir} and Cauchy--Schwarz one can insert
\[
              \frac{1}{|\cD|}\sum_{D\in\cD} T_D
\]
at exponentially small cost in the normalized mean, even though
the twist and the exterior scalar depend on the slopes. On summing,
the enlarged size is at most
\[
   q^{v+m}\sum_{z_0\le\eta N/100}q^{z_0+u-2z_0}
                       \ll_q q^N .
\]
For each allowed \(D\), the event \(D\mid J_0\) costs
\(q^{-s+o(N)}\) in the enlarged slope sum or is impossible.
On the original slopes with \(D\nmid J_0\), drop \(D\mid AC\)
and the exceptions of Lemma~\ref{lem:reg}.
The weights are polynomially bounded, so all these deletions
save exponentially. These preliminary savings can depend on the
final value of \(\eta\).

On each remaining fibre of positive weight, split into the parts
of Section~\ref{sec:translate}. Within a part average the
permutations \eqref{eq:translate} over admissible \(U\) and over
\(z\in V_b\). This preserves the sum exactly since the choices
of \(U\), the part and the weight are unchanged by the translation.
We can now take the absolute value of the inner \(z\)-average
separately at each sample. By Lemma~\ref{lem:local-output} it is at
most
\begin{equation}\label{eq:bias}
   \max_\chi\left|\E_{z\in V_b} f_{p,h}(z)\chi(z)
                    \prod_{\pi\in\mathcal L}g_\pi(z\bmod\pi)\right|.
\end{equation}
Here \(\chi\) runs over additive characters of \(V_b\).
All scalar factors in the summand before insertion have modulus
at most one. After division of the original sum by \(q^N\),
the coefficient of each individual mean is bounded by
\[
             q^{-N-s-a+o(N)}=q^{-T_*+o(N)}
\]
by the sizes of the direction and translation prime sets and
the polynomial weight bound. The number of actual samples
is at most \(q^{T_*}\), by counting \(J,E,x,D,U\) directly.
The \(q^{O(\eta N)}\) allowances in the upper bounds of
Proposition~\ref{prop:energy} are used only for exceptional
classes. No such loss multiplies a small ordinary mean.

\paragraph{Selection within the pole classes.}
Choose \(\sigma>0\) so that \(100\sigma<\min(\gamma,\gamma')\)
in Proposition~\ref{prop:energy}, and take \(\eta\) small enough
that each \(O(\eta N)\) allowance in that proposition and in
the following class counts is at most \(\sigma N/10\).
This is consistent with \eqref{eq:scales}--\eqref{eq:a}.
Let \(0<\lambda\) be fixed later and select only samples with
\eqref{eq:bias} at least \(\zeta=q^{-\lambda N}\).
All counts \(n_{\mathfrak c},m_{\mathfrak c,h},b_{\mathfrak c}\)
in the rest of the proof refer to this subcollection.

The total number of classes is at most
\(q^{2r_*+O(\eta N)+o(N)}\). Indeed \(H\) is in the box of
\eqref{eq:heights}, \(R\mid H\), and \(p\) has \(q^{\deg R}\)
possible values. Discard classes satisfying at least one of
\[
   b_{\mathfrak c}>q^{-4\sigma N} n_{\mathfrak c}^{\,2},
   \qquad
   \sum_h m_{\mathfrak c,h}^{\,2}>
                    q^{-50\sigma N} n_{\mathfrak c}^{\,2}.
\]
For example the second set has sum of squared sizes at most
\[
  q^{2T_*-2r_*-(\gamma'-50\sigma)N+O(\eta N)+o(N)}
\]
by \eqref{eq:sameh}. The first set has the analogous estimate
with \(\gamma-4\sigma\) by \eqref{eq:shared}. Cauchy--Schwarz
with the total class count bounds their combined population by
\(O(q^{T_*-\sigma N})\).

Take the uniform law on any remaining nonempty class.
Two independent draws share a mark with probability at most
\(q^{-4\sigma N}\). The subgroups \(H_\pi\subset V_b\)
from Section~\ref{sec:adaptive} for different primes sum to
\(V_b\), since their degrees sum to at most \(4\tau N<b\).
Thus \eqref{eq:cross-period} holds with \(\alpha=4\sigma\).
The law \(\mu_{\mathfrak c}\) of the amplitude has
\[
    \|\mu_{\mathfrak c}\|_\infty
      \le\left(\sum_h m_{\mathfrak c,h}^2/
                  n_{\mathfrak c}^2\right)^{1/2}
      \le q^{-25\sigma N}.
\]
Choose a maximizing character separately for each sample in
\eqref{eq:bias}. By changing the sign and multiplying by a
constant of modulus at most one, make the signed correlation
exactly \(\zeta\) in every sample. The number of factors is
bounded in terms of \(\tau\). For this fixed \(p,R\) one has
\(f_{p,h}f_{p,h'}=f_{p,h+h'}\), also at the common zeros of the
mask. Thus Lemma~\ref{lem:amplitude-packet} with
\(\theta=\sigma\) gives a law \(\nu\) on \(\mathcal A/R\) with
\[
       \|\nu\|_\infty\le q^{-24\sigma N},\qquad
       \E_{\widetilde h\sim\nu}
         \|f_{p,\widetilde h}\|_{U^{D_*}}
                       \gg q^{-C_*\lambda N}.
\]
The constants and \(D_*\) can be taken the same in all these
classes. The new amplitudes \(\widetilde h\) are sums and need
not come from actual samples.

\paragraph{Counting the remaining poles.}
Apply Lemma~\ref{lem:gowers-tail} at order \(D_*\) with
\(\xi=\sigma\), and call its exponent \(c_*>0\).
Take \(\lambda\le\epsilon_*\) from Lemma~\ref{lem:amplitude-packet}
so small that \(C_*\lambda<\min(c_*,\sigma)/2\).
Norms are at most one. The preceding mean and the maximum atom
bound therefore force at least \(q^{17\sigma N}\) distinct
\(\widetilde h\) with
\(\|f_{p,\widetilde h}\|_{U^{D_*}}\ge q^{-c_*N}\)
at each remaining pole for large \(N\). In fact their total mass
is at least a constant times \(q^{-C_*\lambda N}\).
For each \(H,R\), the moment lemma bounds the number of pairs
\((p,\widetilde h)\) above threshold by \(q^{\deg R+\sigma N}\).
Dividing leaves at most \(q^{\deg R-16\sigma N}\) such \(p\)'s.
Summing over \(H,R\) gives at most
\(q^{2r_*-16\sigma N+O(\eta N)+o(N)}\) classes.
By \eqref{eq:pairs} and Cauchy--Schwarz their population is at
most \(q^{T_*-8\sigma N+O(\eta N)+o(N)}\).

We have thus bounded the number of selected samples by
\(O(q^{T_*-\sigma N})\). With the normalization above, the
selected and unselected contributions to the normalized sum
are \(O(q^{-\sigma N+o(N)})\) and \(O(q^{-\lambda N+o(N)})\).
Together with the preliminary savings this proves \eqref{eq:signs}.
\end{proof}

Combining this result with the deduction at the end of
Section~\ref{sec:edge} proves Theorem~\ref{thm:main}.
The limit in \eqref{eq:cut-cont} need not preserve an exponential error term.

\chapterline{II. Odd characteristic}
We assume \(p\) odd throughout this part. We use the same \(N=n-1\),
the same \(F\in\M_n\) and the normalization of Theorem~\ref{th:odd}.
All averages over factorizations keep \(F\) fixed.
\section{Critical values and smooth polynomials}
\label{sec:row-critical-residues}
\begingroup
\setlength{\emergencystretch}{1.5em}
\allowdisplaybreaks[2]

\subsection{The exterior divisors and the free variable}
Write \(R=k[t]\) for the polynomial ring in this section. The letter
\(R\) will later denote a polynomial multiplier. Write the two summands
as \(X=EA\), \(Y=JC\), and call \(E,J\) the exterior divisors.
Interchange the summands when necessary so that
\begin{equation}\label{eq:row-res-rows}
 EA+JC=F,\quad
 \begin{gathered}
 \deg E=v,\quad\deg J=u,\quad u\le v,\quad \iota\in\{0,1\},\\
 \deg A=N+\iota-v,\qquad \deg C=n-\iota-u,\\
 m=N-u-v,\qquad \Delta=v-u .
 \end{gathered}
\end{equation}
All four factors are monic. The degrees of \(X,Y\) are
\(d_X=N+\iota,\ d_Y=n-\iota\). For the estimates on a single row
we take \(E,J\) squarefree, \((E,J)=(EJ,F)=1\) and \(m\ge0\).
A row consists of all solutions for specified \(E,J\).
The degree \(N\) summand is prescribed modulo \(EJ\) by the two
divisibility conditions. Its leading coefficient is one and the other
summand is automatically monic. The Chinese remainder theorem gives
exactly \(q^m\) solutions
\[
       A=A_0+Jx,\qquad C=C_0-Ex,\qquad x\in V_m.
\]
Write \(p_*(G)\) for the least prime degree of a nonconstant polynomial
\(G\), and \(p_*(1)=\infty\). Set \(y=\lfloor\kappa n\rfloor\).
We call \(G\) rough if \(p_*(G)>y\), and \(L\)-smooth if every prime
factor has degree at most \(L\). In the row estimates \(E,J\) are
rough. The local probability product for roughness of \(AC\) is
\[
 V_y(F)=\prod_{\deg\pi\le y}
       (1-(2-\one_{\pi\mid F})/|\pi|).
\]
An additive character of a row is a character of its
free vector space. All linear margins below are fixed
before taking \(\kappa\) small, and then \(N\) large.
The constants may depend on \(q\) and those margins.
In particular they need not be uniform as \(p\) grows.
All estimates with \(q^{o(N)}\) are uniform in the indicated
polynomials. We use \(q^{-\Omega(T)}\) for a bound
\(O(q^{-cT})\) with some fixed \(c>0\) in the stated
order of parameters.

Write \(W(B,C)=BC'-B'C\). For a monic \(D\) of degree \(s\)
put
\begin{equation}\label{eq:row-res-direction}
 B=ED,\qquad K=W(B,C),\qquad H=W(JD,A),\quad
 c=\lceil(m-s)/p\rceil .
\end{equation}
The translation \(x\mapsto x+Dz^p\), \(z\in V_c\), preserves
both \(K\) and \(H\). For squarefree \(B\) the polynomial \(K\) satisfies
\begin{equation}\label{eq:row-res-twojets}
 \frac{K}{B^2}=\left(\frac CB\right)',\qquad
 K'\equiv \frac{B''}{B'}K\pmod B,\qquad
 K\equiv -E'DF/J\pmod E .
\end{equation}
The first two relations describe possible critical polynomials
for a moving numerator. The last one fixes their values at the
primes of \(E\). Indeed \(C\equiv F/J\bmod E\). Given \(K\bmod E\),
the second relation fixes its lift modulo \(E^2\), because
\(E'\) is a unit modulo \(E\). An estimate averaged over those
values needs a further argument to apply at the target \(F\).

To record the short congruence and leading coefficient conditions,
partition \(V_m\) by the residue of \(x\bmod I_j\) and its highest
\(h_j\) coefficients, where
\begin{equation}\label{eq:row-res-jets}
 I_j=\bigl(\operatorname{lcm}\{L\text{ monic}:\deg L\le j\}\bigr)^p,
 \qquad h_j=p(j+1).
\end{equation}
Here \(j\) is fixed before \(N\) grows. Admissibility means
survival of the roughness tests at primes of \(I_j\).
We refer to these data as the fixed jets of \(x\).

\subsection{A block form of inclusion and exclusion}\label{sec:blocks}
Here and below the events at a prime are unions of a bounded number
of disjoint forbidden classes. We recall the error estimate for
the sieve on a row. In the independent model let the probabilities
of the forbidden events be \(p_\pi\ll_q 1/|\pi|\), with each
\(1-p_\pi\) bounded away from zero. Split the prime degrees through
\(y\) into the blocks \((2^{-i-1}y,2^{-i}y]\), \(i\ge0\).
The prime polynomial formula bounds \(\sum p_\pi\) in each block
by a fixed constant \(C_q\). In particular every block has survival
probability bounded below independently of its position.

Let \(e_{i,j}\) be the elementary symmetric polynomial of order \(j\)
in the forbidden-event indicators of block \(i\). For the even integers
\(r_i=2\lceil\kappa^{-1/2}\rceil+2i\) put
\(U_i=\sum_{j=0}^{r_i}(-1)^j e_{i,j}\). If \(S_i\) is the indicator
of survival in the block, the Bonferroni inequalities give
\begin{equation}\label{eq:block-majorant}
 0\le \prod_i U_i-\prod_i S_i
      \le \sum_i e_{i,r_i+1}\prod_{j\ne i}U_j .
\end{equation}
Indeed \(0\le S_i\le U_i\) and \(U_i-S_i\le e_{i,r_i+1}\).
In the independent model the expected value of \(e_{i,r_i+1}\) is
at most \(C_q^{r_i+1}/(r_i+1)!\). Dividing by the survival probabilities
block by block and summing shows that the mean of the majorant is
\(O_{q,L}(\kappa^L)\prod_\pi(1-p_\pi)\) for every fixed \(L>0\).
Every expanded term uses total degree at most
\(\sum_i(r_i+1)2^{-i}y=O(\sqrt\kappa\,N)\).
Thus the same bounds apply on any polynomial interval with this many
free coefficients, by the Chinese remainder theorem, whenever the local
tests are affine residue conditions with these probabilities.
For other populations we compare each expanded term with its model
mean and sum the errors. A prime at which no value survives is
discarded by deleting the entire row before this approximation.

\subsection{The rank of a finite Hankel matrix}\label{sec:hankel}
For a Laurent series \(\lambda\) in \(t^{-1}\), let \(\residue\lambda\)
denote its coefficient of \(t^{-1}\).
For positive \(l_1,l_2\) write
\[
 H_\lambda^{l_1,l_2}
  =\big(\residue(t^{i+j}\lambda)\big)_{0\le i<l_1,\ 0\le j<l_2}.
\]
We count agreement at infinity through \(l\) places by
including the polynomial part and the coefficients of
\(t^{-1},\ldots,t^{-l}\).

\begin{lemma}\label{lem:odd-rec}
If the matrix has rank \(r_1<\min(l_1,l_2)\), there is
a reduced \(P/Q\) with \(Q\) monic of degree \(e_1\le r_1\)
agreeing with \(\lambda\) through
\(l_1+l_2-1-(r_1-e_1)\) places.
Conversely, if the negative coefficients consist of an
initial rational sequence with reduced denominator of
degree \(e_1\) and a possible discrepancy in the last
\(t_1\) positions, the matrix has rank at most \(e_1+t_1\).
When the discrepancy starts at the first of those last
positions and \(e_1+t_1<\min(l_1,l_2)\), equality holds.
In this case the map on the second box has kernel
consisting of polynomials divisible by \(Q\) with the
last \(t_1\) leading positions zero.
\end{lemma}
\begin{proof}
Use the first dependent column, numbered \(e_1\) from
zero. Its relation gives a monic \(Q\) with
\(\residue(t^i Q\lambda)=0\) for \(0\le i<l_1\).
Taking \(P\) to be the polynomial part gives agreement
through \(l_1+e_1\). A cancellation in \(P/Q\) would
give an earlier dependent column. The first \(e_1\)
columns are already independent on the first \(e_1\)
rows. Indeed for a reduced fraction the residue pairing
on \(k[t]/Q\) with numerator \(P\) is perfect and these
entries agree with that fraction. If the first discrepancy
is at position \(L+1\le l_1+l_2-1\), the remaining
columns after subtraction of their rational parts
have successive pivots starting at the bottom.
They supply at least
\(\min(l_1-e_1,l_1+l_2-1-L)\) additional dimensions
by using the columns whose discrepancies vanish on
the top \(e_1\) rows. For example the columns with indices from \(L+1-l_1\)
through \(\min(l_2-1,L-e_1)\) have these pivots in
reverse row order. Their rational columns are combinations
of the first \(e_1\) columns of the original matrix.
Since the rank is less than \(l_1\), the extra dimension
bound forces \(l_1+l_2-1-L\le r_1-e_1\).
This proves the first claim. For the converse the rational part depends on the
residue modulo \(Q\), and the error part on the top
\(t_1\) digits. The first \(e_1\) rows detect the
residue, and the last \(t_1\) by \(t_1\) error block
is invertible by the first discrepancy. This proves
the remaining claims, also with a zero error part.
\end{proof}

In particular a string of length \(l_1+l_2-1\) of rank \(r_1\) as
in the lemma has at most \(q^{2r_1+O(\log N)}\) possibilities for
\(l_1,l_2=O(N)\). For fixed \(e_1\) the proper rational part takes
at most \(q^{2e_1}\) values and the free tail has length \(r_1-e_1\).

\subsection{Cartier duality for the two factors of a critical polynomial}
\label{sub:row-cartier-dual}

This subsection allows every characteristic. For \(X\in k(t)\)
use its unique expansion and define
\[
       X=\sum_{i=0}^{p-1}t^i x_i^p,\qquad
       \Car(X)=x_{p-1}.
\]
Then \(\Car(X)=0\) if and only if \(X\) is a derivative in
\(k(t)\). Indeed the summands with \(i<p-1\) have primitives
\(t^{i+1}x_i^p/(i+1)\), and differentiation never produces the
last component. The scalar action of \(a\in R\) on the polynomial
being expanded is multiplication by \(a^p\).

\begin{lemma}[Dual bases]\label{lem:row-car-dual}
Let \(B\) be monic squarefree of degree \(b\). For \(c_0\bmod B\)
put
\[
 \mathcal L(c_0)=\{X\in R:X'\equiv c_0 X\bmod B\},\qquad
 c_0^*=B''/B'-c_0\bmod B .
\]
The \(R\)-lattices \(\mathcal L(c_0)\) and
\(\mathcal L(c_0^*)\) have rank \(p\) and are in perfect duality
under \((X,Y)\mapsto\Car(XY/B^2)\).
They have dual monic bases \(U_i,V_i^*\), \(0\le i<p\), with
\[
 l_i=\deg U_i\equiv i\bmod p,\qquad
 \deg V_i^*=2b+p-1-l_i .
\]
For \(X=\sum U_i x_i^p\), \(Y=\sum V_i^* y_i^p\) one has
\begin{equation}\label{eq:row-car-dot}
                 \Car(XY/B^2)=\sum_{i=0}^{p-1} x_i y_i .
\end{equation}
For \(b=O(N)\) and any fixed \(\xi>0\), outside a proportion of at most
\(q^{-\xi N+o(N)}\) of the \(c_0\)'s, all \(l_i\) and all
\(\deg V_i^*\) lie between \(b-\xi N\) and \(b+p-1+\xi N\).
\end{lemma}
\begin{proof}
Reduction modulo \(B^2\) gives independent data \(X,X'\bmod B\),
since variation by \(BZ\) changes \(X'\) by \(B'Z\bmod B\).
The lattice has index \(q^b\). The residue of \(XY/B^2\) at
a root of \(B\) is the value of
\(((XY)'-(B''/B')XY)/(B')^2\) there. It vanishes. The remaining
double poles are derivatives, so the pairing has polynomial values.
In the original basis \(1,t,\ldots,t^{p-1}\) the pairing
\(\Car(XY)\) has anti-diagonal identity matrix. Multiplication
by \(B^{-2}\) has determinant \(B^{-2}\) in the component
coordinates, by the purely inseparable norm. The determinants
of the two lattice bases each have degree \(b\). Hence the
integral pairing matrix has determinant of degree zero and is
invertible over \(R\).

Take a monic polynomial of least degree in each residue class
of the degree modulo \(p\) in \(\mathcal L(c_0)\). Such
polynomials exist since the lattice contains \(B^p R\).
Elimination of the leading term proves these form a basis.
For the dual element \(V_i^*\) choose the unique \(j\) with
\(l_j+\deg V_i^*-2b\equiv p-1\bmod p\). The leading Laurent
term survives Cartier extraction. The pairing is nonzero, so
\(j=i\), and its value one gives the claimed degree and
leading coefficient. This proves \eqref{eq:row-car-dot}.

For the last assertion put \(G=(X,B)\) for a nonzero
\(X\in\mathcal L(c_0)\) of degree below \(b-\xi N\).
Then \(G^2\mid X\) and at most \(|G|\) classes \(c_0\) are
possible. Counting \(X\) first gives at most
\(q^{b-\xi N+O(1)}\sum_{G\mid B}|G|^{-1}\) exceptional classes.
Apply this also to \(c_0^*\) and use the dual degrees.
\end{proof}

For \(p=2\), \(\Car(K/B^2)=0\) says precisely that \(K\)
is a square, and \(W(B,C)=(BC)'\). This is the square root
used in Section~\ref{sec:directions}. For odd \(p\) the same exactness
condition on a product is the orthogonality relation
\eqref{eq:row-car-dot}. When \((XY,B)=1\), take
\(c_0=X'/X\bmod B\). The necessary additional condition
for the target is
\begin{equation}\label{eq:row-car-prescribe}
  \left(\sum_i U_i x_i^p\right)\left(\sum_i V_i^* y_i^p\right)
                \equiv -E'DF/J\pmod E .
\end{equation}
This constraint couples the two coordinate vectors after the
dot product has been imposed. The polar and amplitude estimates
of the characteristic-two argument use further properties of
a square root.

\subsection{Smoothness when the critical value is allowed to vary}
\label{sub:row-car-marginal}

The following result concerns the union over the residues in
\eqref{eq:row-car-prescribe}. It is useful to give the measure of
that union explicitly.

\begin{proposition}\label{prop:row-car-marginal}
Fix odd \(q\) and positive \(\delta,\kappa,\theta,C_1\).
Let \(B\) be squarefree monic with all prime degrees above
\(\kappa N\), \(b=\deg B\le C_1N\). Suppose
\(\delta N\le d\le C_1N\), \(d\not\equiv-1\bmod p\).
Put \(L=2b+d,\ a=\lfloor d/p\rfloor\). Then
\[
 \mathcal T_B=\{K\in\M_L:\Car(K/B^2)=0\},
 \qquad \#\mathcal T_B=q^{L-b-a}.
\]
A positive proportion of \(\mathcal T_B\) consists of
\(\theta N\)-smooth polynomials prime to \(B\), uniformly in
\(B,d,N\) with these parameters fixed. No upper bound on \(b/d\)
other than the bounds just stated is used.
\end{proposition}

\begin{proof}
In division by \(B^2\) the remainder has \(b\) independent
residue conditions at the roots of \(B\). The polynomial
quotient is monic of degree \(d\) with \(a\) coefficients
required to vanish. This proves the count.

To obtain the lower bound, factor the critical polynomial as \(K=XY\) and write
\[
      \deg X=l=b+w,\qquad \deg Y=h=b+z,\qquad w+z=d .
\]
For \(p\ge5\) use \(w,z\) in a sufficiently small neighborhood
of \(d/2\). For \(p=3\) use \(z=a+j\),
\(\alpha N\le j\le2\alpha N\), with \(\alpha>0\) small.
All lengths \(w,z\) are bounded below by a fixed multiple of
\(N\). For each choice take a set \(\mathcal X_l\) of squarefree
products of distinct primes of degrees in
\([\rho_1 N,\theta N]\), avoiding \(B\), of size
\(\gg q^l/N\). Also use a bounded nonnegative weight \(w_h(Y)\)
of mean one given by products of primes in disjoint degree
intervals in that range times an arbitrary monic residual factor
of degree between \(\rho N\) and \(2\rho N<\rho_1N\).
Here \(\rho,\rho_1>0\) are fixed. To construct the first set,
split \(l/N\) into distinct positive lengths below \(\theta\),
vary all but the last in short disjoint intervals, and fill
the last by subtraction. For the second construction vary all
prime lengths and fill the residual length by subtraction.
The prime polynomial formula gives the two bounds, using the
indicator divided by its mean for the second weight. One can
work in finitely many neighborhoods of the normalized degrees
by compactness. The prime intervals avoid the residual length.
Each product \(K\) arises at most \(O(1)\) times over all
\(l,h\), since all factors of \(X\) have degree at least
\(\rho_1N\).

\paragraph{Distribution on the logarithmic derivative classes.}
For \(X\) prime to \(B\) there is a unique \(c_0=X'/X\bmod B\).
Discard the exceptions of Lemma~\ref{lem:row-car-dual}, with
\(\xi\) to be chosen small. In the other classes the monic
\(X\)- and \(Y\)-boxes in the two lattices have cardinalities
\(q^w,q^z\), respectively. This follows by counting the leading
positions in the reduced bases, or from index \(q^b\) once the
degree exceeds all basis degrees. Their component lengths
are \(w/p+O(\xi N+1)\) and \(z/p+O(\xi N+1)\).
Put
\[
                   W_h(Y)=w_h(Y)\one_{(Y,B)=1}-1 .
\]
We need the average of \(W_h\) on short finite and leading
coefficient conditions in the \(y_i\)'s. We record the
normalization carefully. In all but an exponentially small
fraction of the balanced classes \(c_0^*\), its projection to
each such system of conditions has exponentially small normalized
\(L^1\) norm. Here the projection is the conditional expectation
on the corresponding partition of the \(q^z\) points. We may
use common coordinate moduli of degree and leading lengths up
to \(\eta N\), for some fixed sufficiently small \(\eta>0\).

Indeed first consider ordinary \(Y\)-conditions modulo \(I\)
and on \(j_0\) leading coefficients with
\(\deg I+j_0\le\eta_0N\), \(\eta_0<\min(\kappa,\rho)/4\).
In particular \((I,B)=1\). On units at \(B I\), the map to
\[
          (Y'/Y\bmod B,\ Y\bmod I,\ \text{leading coefficients})
\]
is a quotient of the group of residue and leading coefficient
classes modulo \(B^2 I\) and at infinity. Its order is at most
\(q^{b+\eta_0N}\). The first factor is additive and surjective
by the two free coefficients at each prime of \(B\).
For the product of the prime slots, a nonprincipal character
average is at most \(q^{-(h-h_0)/2+o(N)}\) for residual degree
\(h_0\). This follows by the prime polynomial estimate for each
Hayes character in \eqref{eq:hayes}.
Parseval gives a total variation error
\(q^{(b+\eta_0N-h+h_0)/2+o(N)}\), exponentially small for
\(\rho,\eta_0\) sufficiently small. The omitted prime slots
dividing \(B\) have exponentially small mass. Multiplication by
the residual factor makes the residue modulo \(I\) unrestricted
and uniform. Residual factors meeting \(B\) cost
\(q^{-\kappa N+o(N)}\). The uniform logarithmic derivative and
leading coefficients remain uniform under multiplication.

For comparison under the ordinary monic measure split according
to \(G=(Y,I)\), then work on units at \(B(I/G)\) with degree
\(h-\deg G\). The nonprincipal character bound is
\(q^{-(h-\deg G)/2+o(N)}\) after normalization, by the same
Riemann hypothesis and the coefficient bound for the character
polynomial. For the latter bound one can use the Euler product
on \(|s|=q^{-1/2-\varepsilon}\), splitting the logarithm at
degree \(\lfloor\log_q N\rfloor\) and using the trivial and
root bounds on the two parts, respectively. Its logarithm in
absolute value is \(o(N)\) for every fixed \(\varepsilon>0\).
The principal terms give uniform residues modulo \(I\), up to
\(q^{-\kappa N+o(N)}\) from nonunits at \(B\).
Even with all compatible logarithmic classes included, such
nonunits have total normalized mass at most
\(\sum_{1\ne G\mid B} |G|^{-1}\) by the square divisibility
argument in Lemma~\ref{lem:row-car-dual}. Thus the two joint
distributions have exponentially small \(L^1\) difference,
where the sum over classes is normalized by \(q^{-b}\) and
each class sum by \(q^{-z}\).

Take a union bound over the \(q^{\eta_0N+o(N)}\) moduli and
lengths, decreasing \(\eta_0\) first, and apply Markov's
inequality in the class variable. For a coordinate modulus
\(M\) of degree at most \(\eta N<\kappa N\), \(Y\bmod M^p\)
determines all \(y_i\bmod M\). Indeed the change-of-basis
determinant is a unit times \(B\), by the quotient defining
the lattice. Leading digits in the components are recovered
by leading-term elimination at a cost of at most
\(p\eta N+O(\xi N+1)\) ordinary positions. Choose
\(\eta\) and then \(\xi\) sufficiently small. This proves the
projection assertion. The union of discarded \(c_0\)'s and
the duals of discarded \(c_0^*\)'s contains exponentially
few monic \(X\)'s relative to \(q^l\). For this last assertion
apply the preceding uniform-monic character argument just to
\(X'/X\bmod B\), using \(l-b=w\gg N\).

\paragraph{The bilinear test for \(p\ge5\).}
In a retained class, the polynomial \(\sum x_i y_i\) lies
in \(V_a\). This follows at infinity from
\(d\not\equiv-1\bmod p\). Its leading possible index \(a-1\)
is reached in the product for the index \(i_0\) at which
\(X\) is monic. In fact if \(l=l_{i_0}+p m_0\), then
\[
 \left\lfloor\frac{h-\deg V_{i_0}^*}{p}\right\rfloor
                           =a-1-m_0 .
\]
The coordinate \(y_{i_0}\) varies freely through this degree,
since its leading position is strictly below \(h\).

Expand \(\one_{\sum x_i y_i=0}\) in the \(q^a\) additive
functionals on \(V_a\). A functional of bilinear rank \(r\)
on the free boxes has \(p\) Hankel blocks with a common
initial string. For \(r\le .44d\) one block has rank at most
\(r/p\), below its two dimensions. It sees all but
\(O(\xi N+1)\) terminal coefficients. The Hankel recursion
in Lemma~\ref{lem:odd-rec} bounds the number of such
functionals of rank \(r\) by \(q^{2r/p+O(\xi N+\log N)}\).
Above \(.44d\) use \(q^a\). For \(r>\alpha N\),
Cauchy--Schwarz in one box and orthogonality give a bound
\(O(q^{-r/2})\) for the normalized bilinear average with
any bounded individual weights. The sum is exponentially small,
using \(2/p<1/2\), \(a\le d/5\), and \(\xi\ll\alpha\).
For smaller ranks the same recursion expresses the functional
by a residue and terminal coefficients of total length
\(O(\alpha N+\xi N+1)\). For fixed \(X\) its phase on the
\(y_i\)'s is a coordinate test of the kind just proved.
Choose \(\alpha\) small compared to \(\eta\) and the projection
saving. Summing these bounds shows that replacing
\(w_h(Y)\one_{(Y,B)=1}\) by one costs \(q^{-a-\Omega(N)}\)
in normalized pair mass.

For the unweighted main term, failure of surjectivity of
\(y\mapsto\sum x_i y_i\) on the free coordinates gives a
nonzero annihilating functional. The high ranks cost at most
the preceding sum with \(q^{-r}\) in place of \(q^{-r/2}\),
by counting \(x\) in a kernel. At low rank, a reduced finite
fraction in the recursion would force its denominator to divide
every \(x_i\). This follows by varying the low \(y_i\)'s
independently modulo that denominator while keeping all
terminal coefficients fixed. A common nonconstant divisor
would give a \(p\)-th power divisor of \(X\), impossible on
\(\mathcal X_l\). A purely terminal functional is excluded
by triangular variation of \(y_{i_0}\) at the top. Thus for
all but exponentially few \(X\) the unweighted count is \(q^{z-a}\).

\paragraph{The ternary test for \(p=3\).}
Here are details to account for the unequal coordinate boxes.
Write \(m_0=w/3,\ k_0=z/3,\ e_0=\xi N+1\), absorbing integral
rounding in \(O(e_0)\). Then \(2k_0-m_0=j+O(1)\).
A primitive triple of maximum degree \(M\) has a syzygy basis
with independent leading vectors and degrees \(r_1\le r_2\)
summing to \(M\). Indeed reduce a basis of its kernel by
leading terms and take the cross product. On triples of degree
at most \(k\) the kernel dimension is
\((k+1-r_1)_++(k+1-r_2)_+\).
In fact a reduced basis has independent leading vectors, so the degree of a combination is the largest of the shifted degrees. The cross product generates the primitive normal line over the ring, since the quotient by the kernel is free of rank one.
The \(x\)-triples from squarefree \(X\) are primitive.
Except for \(q^{w-j+O(e_0+\log N)}\) triples one has
\(r_2\le k_0-C_2 e_0\) for any fixed sufficiently large
\(C_2\). Indeed a primitive relation of degree
\(r\le m_0-k_0+O(e_0)\) has \(O(q^{3r+3})\) choices and
leaves at most \(q^{2m_0-r+O(e_0)}\) possible triples.
In the other cases use the common inner \(y\)-box to cover
the lower output positions by the dimension formula and the
coordinate \(y_{i_0}\) to fill the last \(O(e_0)\) positions
triangularly. This gives \(q^j\) unweighted solutions.

For the error expand the square of the sum of \(W_h(Y)\)
over solutions, sum over all primitive \(x\) in the monic
box and divide by \(q^{2z}\). The desired bound is
\(q^{-j-\Omega(N)}\) since \(w+2j-2z=-j+O(1)\).
For proportional \(y,y'\) with the first content of degree
\(s_0\), the second content has degree \(s_0+O(e_0)\).
There are at most \(q^{3k_0-s_0+O(e_0)}\) pairs, by first
choosing the primitive direction. Each admits at most
\(q^{2m_0-k_0+s_0+O(e_0)}\) choices of \(x\) by the syzygy
formula. This costs \(q^{-2j+O(e_0+\log N)}\).

For independent \(y,y'\), their cross product \(P_0\) determines
a unique possible primitive \(x\) by division by its monic
content and normalization at \(i_0\). The required content
degree \(s_*\) is
\(\deg(P_0)_{i_0}-\deg x_{i_0}\), between zero and
\(j+O(e_0)\). All the degree and leading tests are determined
by \(O(j+e_0)\) leading positions. Detect exact content degree by
\[
  \sum_{\substack{A_1 A_2\mid (P_0)_i\ \text{for every }i\\
                   \deg A_1=s_*}}\mu(A_2).
\]
Truncate at \(\deg(A_1 A_2)\le2j\). For a primitive normal of
degree \(M\le2k_0-2j+O(e_0)\) both syzygy degrees must be at
most \(k_0+O(e_0)\) to admit two independent points. There
are at most \(q^{3M+3}\) normals and \(q^{2k_0-M+O(e_0)}\)
points for each. Thus the omitted tail, including divisor
multiplicities, costs \(q^{-2j+O(e_0)+o(N)}\). Each retained
test uses only \(O(j+e_0)\) leading positions and coordinate
residues modulo \(A_1 A_2\). The projection estimate saves
exponentially, even after summing \(q^{2j+o(N)}\) tests,
by taking \(\alpha\) small and \(\xi\) smaller still.
This proves the square bound. Cauchy--Schwarz gives the
required first-moment error.

In both cases summing the main term over retained \(X\) gives
\(\gg q^{l+z-a}/N=q^{L-b-a}/N\) weighted products for each
\(h\). There are \(\gg N\) choices of \(h\). Bounded weights
and bounded multiplicity finish the proof.
\end{proof}

The proposition controls the average over the \(q^b\)
residues compatible with the finite derivative conditions.
Fixing the values at \(E\) can retain as little as a fraction
\(q^{-v}\) of this population. The argument so far gives no
lower bound on that fraction of the smooth products.

\endgroup

\section{Multiplying the numerator before taking the critical polynomial}
\label{sec:row-multiple}
\begingroup
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{1.5em}

We give an unconditional estimate across the diagonal of
\eqref{eq:row-res-rows}. The key choice is to put a new multiplier
in the numerator of the rational function \emph{before} taking
its derivative. Its residue moves the prescribed value. A
polynomial in the kernel of differentiation then imposes the
divisibility by the multiplier exactly. This permits the use of
the marginal smoothness theorem even when the original
critical values occupy a small fraction of the possible residues.

\begin{theorem}\label{th:row-multiple}
Let \(q\) be odd of characteristic \(p\), and fix \(\delta>0\).
Use \eqref{eq:row-res-rows}, with \(0\le u\le v\le N/2+1\), and assume
\begin{equation}\label{eq:row-multiple-band}
  \sqrt N\le \Delta=v-u,\qquad
  (p-1)\Delta\le m-\delta N,\qquad m=N-u-v .
\end{equation}
Fix \(\iota\in\{0,1\}\), \(F\in\M_{N+1}\) and
\(y=\lfloor\kappa (N+1)\rfloor\). Let \(\mathcal B\) be any set
of rows \(E,J\) as in \eqref{eq:row-res-rows}, both squarefree
and rough, with \((E,J)=(EJ,F)=1\). Put
\[
 {\cal N}=q^{-u-v}\#\mathcal B,\qquad
 V_y(F)=\prod_{\deg\pi\le y}
       (1-(2-\one_{\pi\mid F})/|\pi|),\qquad
 {\cal R}=\{x:p_*(AC)>y\}.
\]
Here \(p_*\) is the least prime degree and \(x\in V_m\)
parametrizes the indicated row. For every \(B_0>0\), every
sufficiently small fixed \(\kappa>0\), and all sufficiently
large \(N\), we have
\begin{equation}\label{eq:row-multiple-est}
 q^{-u-v}\sum_{(E,J)\in\mathcal B}\max_\xi
 \left|\E_x \one_{\cal R}\,b_1(A,J)\mu(C)\xi(x)\right|
 \ll_{q,\delta,B_0} \kappa^{B_0}{\cal N} V_y(F)
                   +q^{-\Omega(N^{1/10})}.
\end{equation}
The maximum is over all additive characters on the row and
\(b_1\) is any one function of the indicated variables,
bounded by one. The estimate is uniform in the target and in
that function. The threshold and the saving in the last term
may depend on \(\kappa\).
\end{theorem}

For \(b_1(A,J)=\mu(A)\) this is the unselected double sign
estimate. More generally one may impose factorization
conditions on \(A\). At a fixed positive distance from half,
\eqref{eq:row-multiple-band} contains a band of positive relative
width for every fixed characteristic, with the thin diagonal
treated in Section~\ref{sec:row-third}. At the exact
proportions \(u/N=.32,\ v/N=.34\) it holds for \(p<18\).
It contains points with \(u/N,v/N\) arbitrarily close to
\(1/3\) for every \(p\). The estimate uses the full value
\(F/J\bmod E\) and has no average over targets.

\subsection{A marginal estimate with fixed coefficients}

We need the following version of
Proposition~\ref{prop:row-car-marginal}. We include the changes
to its proof because a mere lower bound after summing over
all the short coefficient classes would not suffice.

\begin{lemma}\label{lem:row-multiple-jets}
Let \(B\) be squarefree monic of degree \(b=O(N)\), with all
prime degrees \(>\kappa N\). Fix \(\theta>0\).
Let \(L=2b+d=O(N)\), \(d\gg N\), \(d\not\equiv-1\bmod p\).
On the monics \(K\) of degree \(L\) with
\(\Car(K/B^2)=0\), prescribe a residue modulo \(I=M^p\)
and the first \(h_0\) coefficients below the leading one.
Here \(\deg I=i\) and \(h_0\) are bounded independently of
\(N\). In every nonempty class the proportion of
\(\theta N\)-smooth \(K\) prime to \(B\) is
\(\gg\kappa^2\), with implicit constant independent of
\(i,h_0,\kappa\). The threshold for \(N\) may depend on all
three. Constants here and below can depend on \(q,\theta\)
and the fixed bounds on the normalized degrees.
\end{lemma}

\begin{proof}
Put \(a_*=\lfloor(d-i-h_0)/p\rfloor\). The class has size
\[
                   q^{L-i-h_0-b-a_*}.
\]
Indeed its differences are \(I Z\), \(\deg Z<L-i-h_0\),
with \(\Car(Z/B^2)=0\). There are \(b\) independent
conditions on the remainder at \(B^2\) and \(a_*\) on
the quotient, as in Proposition~\ref{prop:row-car-marginal}.

Use the same products \(XY\), \(\deg X=l=b+w,\ \deg Y=h=b+z\),
with squarefree \(X\) and the same bounded weight \(w_h\)
on \(Y\). For large \(N\) every \(X\) used is a unit at \(I\).
In the paired logarithmic derivative classes of
Lemma~\ref{lem:row-car-dual}, the extra tests on \(XY\)
prescribe \(Y\bmod I\) and the top \(h_0\) places of \(Y\).
Before the dot product test this costs exactly \(q^{-i-h_0}\)
in a balanced class. In fact the differences are \(IY_1\)
with \(Y_1\in\mathcal L(c_0^*)\) of degree \(<h-i-h_0\).
Since \(I'=0\), their dimension is \(z-i-h_0\) by the
reduced basis. This is the codimension needed for
surjectivity onto the prescribed digits.

For fixed \(X\), the image of
\(Y\mapsto\Car(XY/B^2)\) in this affine box lies in
\(M V_{a_*}\). Subtract any \(K\) in the prescribed class
from \(XY\) to see this, using also the finite residue
conditions. The map on differences, after removing \(M\),
is \(\sum x_j(y_1)_j\), with output \(V_{a_*}\).
It is onto except for exponentially few of the \(X\)'s.
For \(p\ge5\) the same Hankel count in the proof of
Proposition~\ref{prop:row-car-marginal} applies with
\(h-i-h_0\) free positions in place of \(h\).
In detail, the ranks of the blocks change by \(O(i+h_0+1)\).
The finite denominator of a low rank annihilator still
divides every \(x_j\) by variation modulo that denominator.
For a purely terminal annihilator let \(j_0\) be the monic
coordinate of \(X\) and \(m_0=\deg x_{j_0}\). The largest
free degree of \((y_1)_{j_0}\) is exactly \(a_*-1-m_0\),
by \(\deg V_{j_0}^*=2b+p-1-\deg U_{j_0}\).
This excludes the terminal annihilator by descending
triangularity. The high rank count is unchanged with
\(O(i+h_0+1)\) extra places. For \(p=3\) the common inner
box for \(y_1\) loses only \(O(i+h_0+1)\) positions.
The two syzygy degrees are still below its length outside
the exceptional set in the ternary calculation of that
proposition. Their sum equals the maximal coordinate degree
of \(x\). The dimension formula gives every position through
the end of the common inner product box, and the same
monic coordinate fills the remaining \(O(\xi N+i+h_0+1)\)
positions. Hence the unweighted number is \(q^{z-i-h_0-a_*}\)
for each retained \(X\).

For the weighted error first split \(X\) by its residue
and top \(h_0\) places. On each piece multiply \(W_h(Y)\)
from Proposition~\ref{prop:row-car-marginal} by the fixed
indicator of the corresponding \(Y\)-conditions.
The estimate for projections continues to hold since
\(Y\bmod I\) and the required leading digits are determined
by the component residues modulo \(M\) and
\(O(\xi N+h_0+1)\) leading places. The high bilinear ranks
use only boundedness. In the ternary square calculation the
restriction on \(X\) can be dropped after the square is
formed. The exact content test on \(y,y'\) and its tail
are unchanged. Thus the total errors remain exponentially
small, even after the \(q^{i+h_0}\) fixed pieces are added.

For clarity, the prime intervals, residual degree ratio
\(\rho\), weight bound and multiplicity bound there may be
chosen independently of small \(\kappa\). In the projection
calculation choose \(\eta_0\) a sufficiently small constant
times \(\kappa\). The projection saving can be taken to be a
fixed positive multiple of \(\kappa N\) in the exponent,
by the displayed Parseval bound there and the
\(q^{-\kappa N+o(N)}\) nonunit error. Take \(\eta\) a
sufficiently small constant times \(\eta_0\), then the
rank cutoff \(\alpha\) (or the ternary interval parameter)
a sufficiently small constant times \(\kappa^2\), and
\(\xi\) a sufficiently small constant times \(\alpha\).
This preserves the strict inequalities in the Hankel and
syzygy estimates. In particular one can retain
\(\gg\kappa^2N\) choices of \(h\), each contributing
\(\gg q^{L-i-h_0-b-a_*}/N\). The uniform bounded
multiplicity gives the assertion.
\end{proof}

\subsection{The free multiple and the prescribed residue}

Choose positive integers \(r,s,c\) such that, writing
\(S=s+(p-1)r\),
\begin{equation}\label{eq:row-multiple-degrees}
 r-\Delta\gg N,\qquad s\gg N,\qquad
 m-S\gg N,\qquad c=\lceil(m-S)/p\rceil .
\end{equation}
For example take \(r=\Delta+\lfloor\delta N/(4p)\rfloor\),
\(s=\lfloor\delta N/4\rfloor\). Split \(r=\sum_{i=1}^k r_i\)
into a bounded number of lengths \(r_i\gg N\) with
\((p-1)r_i\le s\), by taking sufficiently many nearly equal
parts. All lower bounds in this choice can depend on
\(p,\delta\). Draw independent monic primes \(D,R_1,\ldots,R_k\)
of degrees \(s,r_1,\ldots,r_k\) respectively and write
\(R=\prod R_i\). We give weight zero to repetitions or
intersections with \(EJ\). The probability of this exclusion
is \(q^{-\Omega(N)}\), uniformly in each row.

The direction, the two critical polynomials, and the selection are
\begin{align}
 D_*&=D R^{p-1},&
 H&=W(JD,AR),& K&=W(ED,CR), \label{eq:row-multiple-dir}\\
 g_{D,R}(x)&=\one_{\{K\ne0,\ K\ \theta N\text{-smooth}\}},
        &&& g(x)&=\E_{D,R}g_{D,R}(x),\label{eq:row-multiple-g}
\end{align}
subject to the exclusions just stated. Take
\(0<\theta<\inf_N c/(40N)\) for the sufficiently large
degrees under consideration. Both polynomials in
\eqref{eq:row-multiple-dir} are invariant under
\(x\mapsto x+D_*z^p\), \(z\in V_c\). Indeed the changes of
\(AR,CR\) are \(JD(Rz)^p,-ED(Rz)^p\) respectively.
Notice that \(K\equiv-E'DFR/J\bmod E\).
Only the reduced denominator \(ED\) enters its exactness
condition.

\begin{lemma}\label{lem:row-multiple-density}
For each fixed \(j\) and all sufficiently large \(N\), the
mean of \(g\) in every class \eqref{eq:row-res-jets} is
\(\gg\kappa^2\) on all but \(O(q^{u+v-\epsilon_1 N})\)
rows, for some \(\epsilon_1>0\). The lower bound constant
is independent of \(j,\kappa\).
\end{lemma}

\begin{proof}
Write \(I=I_j,\ i=\deg I,\ h=h_j,\ c_0=n-\iota-u\).
The given class of \(x\) prescribes \(C\bmod I\) and the
first \(h'=h+1-\iota\) digits of \(C\) below its leading
coefficient. The extra place for \(\iota=0\) is the fixed
coefficient imposed by the monicity of \(EA\). In addition
\(C\equiv F/J\bmod E\). These are exactly the constraints,
since variations are \(-E I V_{m-i-h}\).

Put \(B=ED\) and use a monic variable \(U\) of degree
\(c_0+r\). For fixed admissible \(R,D\), the variable
\(U=CR\) is uniform with the indicated \(h'\) leading
digits of \(RC\) and the three conditions
\[
 U\equiv RF/J\bmod E,\qquad U\equiv RC\bmod I,\qquad R\mid U .
\]
On deleting \(R\mid U\) the distribution of \(W(B,U)\)
is \emph{unchanged}. Indeed the remaining set is invariant
under additions of \(BI Z^p\), \(Z\in V_r\), since
\(b+i+p(r-1)<c_0+r-h'\), where \(b=v+s\).
These additions preserve \(W(B,U)\) and run bijectively
through all residues modulo \(R\). Here squarefreeness of
\(R\), its coprimality to \(BI\), and \(I'=0\) are essential.
Each orbit therefore contains exactly one multiple of \(R\).

For fixed \(E,D\) and any fixed choice \(\mathfrak a\)
of the \(I\)-residue and top \(h'\) digits of \(U\), define
\(f_{\mathfrak a}(z)\), \(z\in G_E=(k[t]/E)^\times\),
as the proportion of \(U\)'s with these data and
\(U\equiv z\bmod E\) for which \(W(B,U)\) is nonzero,
\(\theta N\)-smooth and prime to \(B\).
We claim that
\begin{equation}\label{eq:row-multiple-mean}
                  \E_{z\in G_E} f_{\mathfrak a}(z)
                        \gg\kappa^2 .
\end{equation}
In this claim \(U\bmod D\) is free. With the \(E\)-residue
also free, the image is uniform on the exact differentials
with the indicated jets. More explicitly, put
\(d_0=c_0+r-b\). The image differences are
\(I W(B,Y)\), \(\deg Y<b+d_0-i-h'\).
For any positive \(d_1\) the image of \(Y\in V_{b+d_1}\)
under \(W(B,\cdot)\) is exactly
\[
 \{Z:\deg Z<2b+d_1-1,\quad\Car(Z/B^2)=0\}.
\]
To verify this, decompose \(Z/B^2\) into partial fractions
and its polynomial part. Zero Cartier component removes
every simple pole and precisely the nonintegrable monomials
at infinity. Integrating the double poles and the remaining
monomials gives a primitive \(Y/B\) of the stated size,
defined over \(k\). The converse follows by differentiation.
Applying this with \(d_1=d_0-i-h'\) proves the description,
since multiplication by \(I\) commutes with exactness.

The coefficients at degrees \(\ge 2b+d_0-1-h'\) are fixed.
If they vanish, fix the first available nonzero leading
coefficient below them by asking that the highest free one be
nonzero. This costs a factor at most \(q/(q-1)\), since the
leading exponent of a derivative skips only the index
\(-1\bmod p\) in the quotient by \(B^2\).
In either case the resulting degree is \(2b+d\) with
\(d=d_0-O_j(1)\not\equiv-1\bmod p\). The image conditional
on that leading coefficient is the full class of the
preceding lemma after scaling. Its unit restriction at \(B\)
already forces \(U\) to be a unit at \(E\), so conditioning on
units at \(E\) can only increase this lower bound. This proves
\eqref{eq:row-multiple-mean}.

We recall the multiplicative mixing estimate used to insert
\(RF/J\). For each possible residue and leading data
\(\mathfrak d\) of \(R\) at \(I\) and through \(h'\), let
\(\nu_{\mathfrak d}\) be its subprobability law modulo \(E\)
on \(G_E\), without the repetitions and coprimality exclusions
except for being a unit at \(E\). For every nonprincipal
character \(\chi\) of \(G_E\),
\begin{equation}\label{eq:row-multiple-mix}
        \left|\sum_{a\in G_E}\nu_{\mathfrak d}(a)\chi(a)\right|
                      \le q^{-r/2+o(N)} .
\end{equation}
Indeed expand the fixed data as characters of the unit and
leading coefficient group. The character on \(E\) stays
nonprincipal by coprimality. On a prime slot of length \(r_i\)
the normalized Hayes character sum is
\(O_q((1+v+i+h')q^{-r_i/2})\) by the function field
Riemann hypothesis in \eqref{eq:hayes}.
The independent slots give \eqref{eq:row-multiple-mix}.
All prime slots are units at \(I\) for sufficiently large \(N\).
The omitted probability from the other exclusions is restored
as an exponentially small error after the calculation.

For any \(0\le f\le1\), multiplicative Parseval now gives
\[
 \E_{z\in G_E}
 \left|\sum_a\nu_{\mathfrak d}(a)
       (f(az)-\E_{G_E}f)\right|^2
                          \le q^{-r+o(N)}.
\]
For each \(E\) prime to \(F\), the map \(J\mapsto F/J\bmod E\)
on the permitted monics is injective. The normalized
\(q^{-u}\)-sum over \(J\) therefore costs at most
\(q^{v-u}\) in this inequality. Use a union bound over all
\(q^{O_j(1)}\) possible data for \(C\) and \(R\), hence for
\(\mathfrak a\), allowing their choices to depend on the row.
Use Jensen's inequality for the additional average over \(D\).
When \(D\mid E\) omit that choice already in defining the
averages, at an exponentially small cost. The resulting
squared error, with normalization \(q^{-u-v}\), is at most
\(q^{\Delta-r+o(N)}\) before the exponentially small
exclusions. Markov's inequality, \eqref{eq:row-multiple-degrees},
and \eqref{eq:row-multiple-mean} give the lemma.
\end{proof}

\subsection{Fourier concentration for the nonlinear directions}

For \(w\in k^m\) let \(L_w(x)=\sum_i w_i x_i\), and put
\[
 T_w=(w_{i+pj})_{0\le i<S,\ 0\le j<c},\qquad t(w)=\rk T_w .
\]
The next argument is needed because the directions
\(D R^{p-1}\) are far from uniform among the monics of
degree \(S\).

\begin{lemma}\label{lem:row-multiple-rank}
There are constants \(C,\eta>0\), depending only on \(q,\delta\)
and the choice of lengths, such that
\[
 \Prob_{D,R}\big(L_w(D R^{p-1} V_c^p)=0\big)
                       \le C q^{-\eta t(w)} .
\]
Consequently any average \(g\) as in \eqref{eq:row-multiple-g},
even with arbitrary 1-bounded functions invariant under the
indicated translations, satisfies
\begin{equation}\label{eq:row-multiple-rank}
 \E_x\one_{\cal R}|g-g^{[j]}|
     \ll V_y(F)(1+j)^2 q^{-\eta' j}.
\end{equation}
Here \(g^{[j]}\) denotes the conditional mean on the classes
\eqref{eq:row-res-jets}, \(j\) is fixed before \(N\) tends to
infinity, and \(\eta'>0\) is fixed.
\end{lemma}

\begin{proof}
We first give a uniform elementary bound for primes in affine
spaces. A monic prime of degree \(s\) chosen uniformly belongs
to any specified affine subspace of codimension \(l\) among
degree \(s\) monics with probability
\begin{equation}\label{eq:row-multiple-affine}
                        \ll_q (1+l)^2 q^{-l}.
\end{equation}
It is enough to consider \(l<s/8\), by counting all monics.
Let \(U\subset V_s^\vee\) be the \(l\)-dimensional space of
conditions and \(H_0=\lfloor s/(l+1)\rfloor\).
One can discard at most \(l\) primes so that reduction to
every squarefree modulus of degree at most \(H_0\) supported
away from the discarded primes is uniform on the affine space.
Otherwise, successively take a nonzero functional in \(U\)
factoring through such a modulus. Discard one prime at which
its local component is nonzero, and continue. The first
\(l+1\) chosen functionals would be independent, since the
combined modulus has degree at most \(s\) and projection to
the discarded primes gives a triangular test in order of
selection. Uniformity follows from the absence of a nonzero
annihilator.

For completeness, sieve by the remaining primes to divisor
degree \(L_0=\lfloor H_0/2\rfloor\). The upper square sieve
gives a survival bound \(1/G\), with
\(G=\sum_{\deg T\le L_0}\mu^2(T)/\varphi(T)\) on that
support. Indeed, minimize the mean of
\((\sum_{T\mid D}\lambda_T)^2\), where \(\lambda_1=1\)
and \(T\) runs over those squarefree divisors.
By uniformity its value is
\(\sum_U\varphi(U)(\sum_{U\mid T}\lambda_T/|T|)^2\),
and inversion identifies the constraint with the
\(\mu(U)\)-weighted sum of the inner variables being one.
This gives the asserted minimum. Before exclusions \(G\gg_q
L_0+1\) by counting squarefree polynomials. Removing \(l\)
primes loses a factor at most
\(\prod_{\pi\ {\rm removed}}(1-|\pi|^{-1})^{-1}\ll_q 1+l\)
by the elementary prime product estimate. Every degree \(s\)
prime survives. Multiplying by the size of the affine space
and dividing by \(\#\cP_s\gg_q q^s/s\) proves
\eqref{eq:row-multiple-affine}.

View \(T_w\) as the map on \(V_S\) sending \(Y\) to
\((L_w(t^{pj}Y))_{j<c}\). Restrict it successively by
multiplication by \(R_i^{p-1}\) and reduction of the domain
length by \(e_i=(p-1)r_i\). In a step from length \(l+e_i\)
to length \(l\) one has \(l\ge s\ge e_i\).
Two distinct primes \(R_i,\widetilde R_i\) give
\[
 R_i^{p-1}V_l+\widetilde R_i^{\,p-1}V_l=V_{l+e_i},
\]
by computing the intersection. Thus at most one choice can
lower the current rank to strictly less than half. With
probability \(1-q^{-\Omega(N)}\) the final rank on \(V_s\)
is at least \(2^{-k}t(w)\). The required conditions on
the monic prime \(D\) are affine of that rank if consistent.
Apply \eqref{eq:row-multiple-affine} and absorb the polynomial
factor into the exponent. This proves the first inequality.

For clarity we supply the passage to the rough mean.
Cauchy--Schwarz for each Fourier coefficient followed by
Parseval bounds the squared mass at ranks \(>j\) by
\(O(q^{-\eta j})\). Every frequency of rank at most \(j\)
factors through the indicated classes. Indeed each \(j+1\)
consecutive columns give a nonzero relation supported on
exponents divisible by \(p\), hence a polynomial dividing
\(I_j\) after normalization. Multiplying the relations to
reach \(I_j\) shows that \(L_w\) vanishes on
\(t^{pa}I_j V_{S-\deg I_j}\), \(0\le a<c-j\).
These ranges overlap and cover the differences of the classes.
Projection onto classes simply retains their annihilator
in frequency space.

In a dyadic band \(T<t(w)\le 2T\) let \(g_T\) be the part
left after projection. Then \(|g_T|^2\) has frequencies of
rank at most \(4T\). A nonzero frequency factoring through
a squarefree modulus of degree \(\le S\) with all prime
degrees \(>4T\) has rank \(>4T\) if \(c>4T\). Indeed a
relation among its first \(4T+1\) columns would annihilate
the nonzero local functional at some prime after multiplication
by the \(p\)-th power of a nonzero polynomial of degree
\(\le 4T\). That multiplier is a unit, and \(V_S\) covers
the full residue ring.

For \(4T<\min(y,c)\) apply the nonnegative upper block sieve
of Section~\ref{sec:blocks} on primes of degrees in
\((4T,y]\) with total test degree at most \(S\). The preceding
rank separation factors the mean of \(|g_T|^2\) times this
sieve exactly. Its ordinary mean is
\(O_q((1+T)^2 V_y(F))\), by the local product and the
bounded relative error of the block sieve. In the complementary
range use the trivial bound \(1\ll_{q,\delta}(1+T)^2 V_y(F)\)
for the sieve cost, since \(y<c\) for small \(\kappa\).
The same block sieve from degree one gives
\(\Prob({\cal R})\ll_q V_y(F)\).
Cauchy--Schwarz and summation of the dyadic bounds prove
\eqref{eq:row-multiple-rank}, with a possible decrease of
\(\eta'\).
\end{proof}

\subsection{Cancellation and removal of the selection}

\begin{proof}[Proof of Theorem~\ref{th:row-multiple}]
We verify the signed estimate with \(g\) inserted, keeping
track of the prime factors of the new multiplier.
First impose \((DR,AC)=1\) in the selected sum, at
exponentially small cost on the rough set by averaging the
prime slots. This is translation invariant. The block sieve
of Section~\ref{sec:blocks} replaces \(\one_{\cal R}\) in
mean absolute value on each row by a linear combination \(W_0\)
of tests \(L_A\mid A,\ L_C\mid C\), where \(L_A L_C\) is
squarefree, prime to \(EJ\), and
\(\deg(L_A L_C)\le c/100\). Coefficients have modulus at
most one. The error is \(O_{q,\delta,B_2}(\kappa^{B_2}V_y(F))\)
for arbitrary fixed \(B_2\). In fact truncation in the blocks
\((2^{-j-1}y,2^{-j}y]\) at the even orders
\(2\lceil\kappa^{-1/2}\rceil+2j\) has total degree
\(O(\sqrt\kappa N)\) even with one extra test. The block
errors are bounded by the corresponding elementary symmetric
sums of the next order. Each has mean at most \(C^{k+1}/(k+1)!\)
at order \(k+1\), and the survival probabilities in the
blocks are bounded away from zero. The Chinese remainder
theorem gives independence on all the expanded terms.
Use just one forbidden class at primes of \(F\).
Also \(\E_x|W_0|^2\le\prod_{\deg\pi\le y}(1+8/|\pi|)\ll_q
N^{O(1)}\) by the same degree bound.

Set \(T=N^{1/10}\). On the selected support we may require
\begin{gather*}
 \deg K\ge c_0+r+v+s-1-T,\qquad
 \deg\prod_\pi\pi^{\lfloor\ord_\pi K/2\rfloor}\le T,\\
 \sum_{\substack{\pi\mid K\\\deg\pi\le\sqrt N}}\deg\pi
                   \le\delta N/20,\qquad
 H\ne0,\qquad\deg(\rad H,F)\le T
\end{gather*}
at total cost \(q^{-\Omega(T)}\), including \(W_0\).
Here and below \(c_0=n-\iota-u\). We give the regularity estimates. At primes of \(DR\) both critical polynomials are
units on the support, by squarefreeness and coprimality.
The primes of \(E\) are units for \(K\), and those of \(J\)
for \(H\). Away from these respective exclusions the changes
in the two rational derivatives are
\(\mp(Rx/D)'\). For a modulus \(L\) away from the excluded
primes, with \(\deg(L\rad L)\le m\), uniform jets give
the divisibility probability
\(\prod_{\pi^e\parallel L}|\pi|^{-e+\lfloor e/p\rfloor}\).
This uses the invertibility of \(R/D\) in each jet ring.
At the top the independent monomial changes have leading
multipliers \(\pm(r+i-s)\) for \(x=t^i\), losing only one
residue class modulo \(p\) and at most one extra place from
the degrees. These facts give the lower degree bounds,
the small prime bound and the moderate square bound by the
same product estimates. For instance a collected square
\(L^2\) with \(T/2\le\deg L\le T\) costs at most
\(\sum_L |L|^{-4/3}\) in that range.
For small prime degree use the exponential moment
\(N^{1/(4\sqrt N)}\) on a collected squarefree divisor
with degree between \(\delta N/40\) and \(\delta N/20\).
For a collected divisor of \(F\) between \(T/2\) and \(T\)
use \(q^{-T/60}\prod_{\pi\mid F}(1+|\pi|^{-1+1/30})\).

For the large primes vary \(x\) further by
\[
 D_* (tY^p+t^2 Z^p),\qquad Y,Z\in V_{c-1}.
\]
In the rational derivatives the increments are
\(\pm R^p(Y^p+2tZ^p)\) and in their derivatives they are
\(\pm 2R^pZ^p\). Except for at most one \(Z\) the latter
test gives a nonzero numerator with \(O(N)\) candidate
primes. At any candidate of degree \(>T/2\), \(Y\) gives
an additional saving \(q^{-\min(c-1,\deg\pi)}\).
The same \(Y\)-test applies to large primes of \(F\).
All the probability estimates can be taken on the
unrestricted row away from the indicated primes.
Cauchy--Schwarz with the second moment of \(W_0\) proves
the asserted cost. The regularity tests are invariant on
the translates being used.

Choose the twisting character and a phase on each row
before summing. Insert the uniform translation by \(D_*z^p\)
and regroup by \(A,J,D,R\). In each group the remaining
choices are contained in
\[
 E=E_0+Jt_1,\quad C=C_0-At_1,\quad t_1\in\M_\Delta,
 \qquad E_0\equiv F/A\bmod J,\quad \deg E_0<u .
\]
Use \(E_0=0\) if \(J=1\), and \(C_0=(F-E_0A)/J\).
The inverse exists in every contributing row.
Excluded entries receive zero weight. For fixed \(D,R\)
the enlarged population has at most
\(q^{N+\iota-v+u+\Delta}=q^{N+\iota}\) entries against
normalization \(q^{-N}\). The factor
\(b_1(A+JD_*z^p,J)\) is common to the group. Cauchy--Schwarz
in \(z\) leaves two independent choices \(t_1,t_2\) and the
absolute mean of the product of the two translated \(C\)-signs,
two sieve sums and an additive character of \(z\).
The selection, regularity, and row phases are constant in \(z\).

For the common prime check the identity is now
\[
 K(t_1)=K(0)+K_1t_1-Ht_1^2-DRF t_1'
\]
for a fixed \(K_1\), by expanding the Wronskian.
Outside \(DRF\), given \(t_1\bmod\pi\), exactly one derivative
produces a zero. At primes of \(F\) outside \(DRH\) the
condition is quadratic with at most two roots.
These facts bound the total distinct degree
of shared primes by \(4T\) except on a proportion
\(q^{-\Omega(T)}\) of the pairs. For the large primes, at primes outside \(DRF\) of degree \(>T/2\) in the
first polynomial, vary the second parameter by \(Y^p+tZ^p\)
with both lengths \(\lfloor\Delta/p\rfloor-1\).
The two coordinates of its first jet vary by an invertible
linear transformation of \(Y^p,Z^p\), so the polynomial
zero bound costs at most \(2q^{-T/2}\) per prime.
Large primes of \(F\) outside \(H\) use the quadratic bound
on the first draw. For the smaller shared primes collect a
product in \([T/2,T]\) and use independence of two jets,
with the product estimate just used for \(F\), now also
applied to the prime divisors of the fixed first polynomial.
The primes of \(F\) in \(H\) cost at most \(T\) by regularity.

For \(C_z=C-ED_*z^p\), the critical polynomial for the
ordinary resultant identity is
\[
                W(ED_*,C_z)=R^{p-2}K.
\]
In fact differentiating \(R^{p-1}\) gives the coefficient
\(-1\) in \(k\). All factors at \(EDR\) contribute constants
since \(C_z\) is a unit there and has fixed residue.
At every prime of \(K\) outside \(EDR\) Pellet's formula
and reciprocity of resultants give a quadratic character of
an affine linear polynomial in \(z\) to the indicated
multiplicity, with zero interpreted literally. Indeed
\(W(ED_*,C_z)\equiv ED_*C_z'\bmod C_z\),
\(\operatorname{Res}(C_z,ED_*)\) is fixed, and the varying
factor modulo a prime is \(C-ED_*z^p\), which is constant
times a \(p\)-th power of a linear polynomial in its residue
field. All degrees and leading coefficients needed in the
formula are fixed in the translate.

Expanding the two sieves imposes either inconsistent conditions
or one class \(z\bmod L\), \(\deg L\le c/50\).
The sum of their masses is \(N^{O(1)}\), by the same local
product \(1+8/|\pi|\) as before. This also bounds exceptional
pairs. For a nonexceptional pair put \(z=z_0+Lw\),
\(w\in V_{c-\deg L}\). There is a simple unshared prime of
\(K(t_1)\) of degree \(>\sqrt N\) outside \(L\), by the
three regularity bounds and the common prime estimate.
Keep its quadratic character. Group all remaining factors,
including masks, by prime and then into a bounded number of
periods of degree at most \(2\theta N\). This is possible
by \eqref{eq:row-multiple-g}. Apply subgroup differencing
successively with the multiples of each period, adding
two unrestricted steps for the additive twist. Each
Cauchy--Schwarz step removes one periodic factor and
duplicates the other factors. The increments all project
uniformly to the retained prime since each period is coprime
to it and the available length exceeds the sum of their
degrees. Its subset sums therefore collide with probability
\(O(q^{-\sqrt N})\). Otherwise the last complete average is a
quadratic character sum of a bounded number of distinct
linear factors, \(O(q^{-\sqrt N/2})\) by Weil's bound~\cite{Weil}.
This gives \(q^{-\Omega(\sqrt N)}\) after the bounded number
of roots. Summation and the population bound prove
\eqref{eq:row-multiple-est} with \(g\) inserted and with
\(B_2\) in place of \(B_0\).

Finally on the rows of Lemma~\ref{lem:row-multiple-density}
put \(h_1=1/g^{[j]}\). The bound is \(O(\kappa^{-2})\)
and the Fourier norm is \(O_{q,j}(\kappa^{-2})\).
Use \(h_1g\) in place of one. The error on the sifted set
is bounded by Lemma~\ref{lem:row-multiple-rank} times
\(O(\kappa^{-2})\). Take \(B_2=B_0+4\) and \(j\) sufficiently
large in terms of \(\kappa,B_0\). Only the supremum bound is
used on the block sieve error, expanding \(h_1\) in characters
after that step. The Fourier norm therefore multiplies only
a stretched exponential error. The omitted rows are
exponentially few and contribute at most their normalized
mass. This proves the theorem.
\end{proof}

\endgroup

\section{A wider range for the signed row estimate}\label{sec:odd-band}
We extend the preceding method beyond the restriction
\((p-1)\Delta\le m-\delta N\). Return to the rows
\eqref{eq:row-res-rows}. Write \(x_0\) for their free variable.
\begin{theorem}\label{th:odd-band}
Suppose \(0\le u\le v\), \(\Delta\ge\sqrt N\) and
\begin{equation}\label{eq:odd-band}
                        4v\le N+u-\delta N
\end{equation}
with \(\delta>0\) fixed. For any set \(\mathcal B\)
of the indicated rows and any one function \(b_1(A,J)\)
bounded by one, for every fixed \(L>0\) one has
\begin{align*}
 &q^{-u-v}\sum_{\mathcal B}\max_{\xi}
     \left|\E_{x_0}\one_{AC\ {\rm rough}}\,
                     b_1(A,J)\mu(C)\xi(x_0)\right|\\
 &\hspace{20pt}\ll_L
        \kappa^L q^{-u-v}\#\mathcal B\, V_y(F)
                              +q^{-\Omega(N^{1/10})}.
\end{align*}
The assertion is for all sufficiently small fixed \(\kappa\)
followed by all sufficiently large \(N\). The threshold
on \(N\) and the last saving may depend on \(\kappa\).
\end{theorem}

We use the direction \(D R^{p-1}V_{c_0}^p\) of Section~\ref{sec:row-multiple}. Its critical polynomial is \(W(ED,CR)\),
where \(W(B,U)=BU'-B'U\). The additional input is a
mean square bound for its smoothness probability before
averaging over the multiplier \(R\). In the variance the
two numerator factors in the same residue class differ
by a multiple of \(B^2\). This allows the two conditions
at infinity to be counted by a pair of matrices sharing
the same row variable. A second use of the shared residue
is needed at low rank, where a sum with a small number
of linear conditions becomes a matching between two
images.

\subsection{Lengths for the variance}

First observe that \eqref{eq:odd-band} gives
\[
                  m-3\Delta=N-4v+2u\ge\delta N+u.
\]
In characteristic three we therefore have
\(m-(p-1)\Delta\ge\delta N\), so Theorem~\ref{th:row-multiple}
already proves Theorem~\ref{th:odd-band}. Throughout the
variance argument, up to the end of Section~\ref{sec:odd-var},
assume \(p\ge5\). By the same theorem we may assume
\(\Delta\ge m/(p-1)-\varepsilon N\), where
\(\varepsilon>0\) will be sufficiently small.
Take
\[
 s=\lfloor\varepsilon N\rfloor,\qquad
 r=\lfloor m/(p-1)-\varepsilon N\rfloor,\qquad
 S=s+(p-1)r,\qquad c_0=\lceil(m-S)/p\rceil .
\]
The multiplier \(D\) has degree \(s\), \(R\) degree \(r\).
Let \(B=ED,\ b=v+s\). The critical degree is \(2b+d\)
where \(d=m+r-s+O_j(1)\) and \(d\not\equiv-1\bmod p\).
The bounded change allows fixed coefficient conditions
indexed by \(j\). Put \(a=\lfloor d/p\rfloor\).
We choose lengths \(\tau,G,z,x,h,w\), allowing real
thresholds \(\tau,G\), with
\begin{gather}
 \tau>\max(0,\Delta-r),\qquad
             G>\tau/(p-3),\qquad pG<b,\qquad z>\max(pG,a+\tau,a+G),
                                  \label{eq:odd-size1}\\
 x=b+w,\qquad h=2b+z,\qquad x+z=d,\qquad
        \min(x,h)>b+2a+\tau,\qquad b>\tau,
                                  \label{eq:odd-size2}\\
 d/2-2a>\tau,\qquad
    d>3a+3\tau+2(a+\tau)/p,\qquad 2(a+G)<d .
                                  \label{eq:odd-size3}
\end{gather}
Every strict comparison has a positive linear margin.
There is an interval of \(\gg N\) choices of \(z\).

Here are details of feasibility. At the limiting values
\(s=0,\ r=a=m/(p-1),\ d=m+a,\ b=v,\ \tau=\Delta-a\)
we have
\[
 m-3\Delta=N-4v+2u\ge\delta N+u,\qquad
 d-b-3a-2\tau=N-4v+u\ge\delta N.
\]
Also \(pa>3\Delta\), so
\(a+\tau>p\tau/(p-3)\), and \(b\ge a\).
One can take \(z\) just above \(a+\tau\).
The first two differences in \eqref{eq:odd-size3}
are \(m/2-a/2-\Delta\) and
\(m-3\Delta+a-2\Delta/p\), respectively.
Also \(2(a+\tau/(p-3))\le2\Delta<d\).
In the first expression \(a\le m/4\) gives
\(m/2-a/2-\Delta\ge m/24\). In the second one
\(a>2\Delta/p\). Thus all required positive margins
hold even at \(p=5\), since \(m\gg_\delta N\). More formally, take \(z\)
above its limiting lower endpoint by a sufficiently
small fixed multiple of \(N\), then \(G,\tau\) just
above their lower bounds, and finally take \(\varepsilon\)
sufficiently small, absorbing rounding. Compactness of
the limiting normalized lengths gives uniform margins,
including at \(\Delta=m/(p-1)\).

\subsection{Polynomial characters and removal of the divisor terms}

For a rational function let \(\residue\) extract the
coefficient of \(t^{-1}\) at infinity. We use a fixed
nontrivial additive character of \(k\) after this
operation. Put \(\Car(\sum_{i=0}^{p-1} t^i x_i^p)=x_{p-1}\)
on \(k(t)\). Recall from Section~\ref{sub:row-cartier-dual}, that its kernel
consists precisely of derivatives.
Write \(\denom\) for the reduced monic denominator.

We will use the following consequence of the Riemann
hypothesis for Hayes characters. A degree pattern here can
record the number of distinct irreducibles of each degree
and each multiplicity, including repeated factors.
For any function \(f\) of that pattern bounded by \(q^{o(N)}\)
on degree \(l=O(N)\) monics, and a nonprincipal character
\(\chi\) of residue and leading coefficient classes of
total modulus length \(O(N)\),
\begin{equation}\label{eq:odd-pattern}
                 \left|\sum_{Y\in\M_l}f(Y)\chi(Y)\right|
                                  \le q^{l/2+o(N)}.
\end{equation}
One may distinguish the valuations at the primes of a
fixed polynomial of degree \(O(N)\).
To prove this, attach an independent variable of modulus
one to each pair (prime degree, positive multiplicity)
in the Euler product, with the same variable at all primes
of that degree and multiplicity. Truncate to primes
and local terms of degrees at most \(l\), which leaves
the coefficient being extracted unchanged.
On \(|z_0|=q^{-1/2-\eta}\)
for fixed \(0<\eta<1/2\), the terms of multiplicity at least
two and the quadratic remainders in the logarithm are
absolutely summable. Finitely many small local factors
may first be bounded separately. For multiplicity one sum
by degree, using the trivial bound through
\(\lfloor\log_q N\rfloor\) and the nonprincipal prime bound
\(O_q((1+N)q^{i/2}/i)\) at degree \(i\) thereafter
by \cite[Lemma 3.1]{Goro}.
More explicitly the two degree ranges contribute at most
\[
 O_q\left(\sum_{i\le\log_q N} q^{(1/2-\eta)i}
       +(1+N)\sum_{i>\log_q N}q^{-\eta i}/i\right)=o(N)
\]
to an upper bound for the log modulus.
Omission of any primes dividing a fixed polynomial of
degree \(O(N)\) has the same cost by the same split.
There are \(q^{o(N)}\) patterns, as follows from the
convergence at every real \(0<z_0<1\) of
\(\prod_{i,j\ge1}(1-z_0^{ij})^{-1}\).
Extract coefficients and let \(\eta\) decrease to zero.
For the extra valuations first split off the entire
supported part and omit its primes. There are only
\(q^{o(N)}\) possibilities of degree \(O(N)\) on a fixed
support of degree \(O(N)\). Indeed there are \(o(N)\)
primes on it, so the number of exponent vectors is at most
\(\binom{O(N)+o(N)}{o(N)}=q^{o(N)}\) by a bound on
their sum. This proves \eqref{eq:odd-pattern}.

For a fixed smoothness threshold \(\theta N\), \(\theta>0\),
use the bounded nonnegative weight \(w_h(Y)\) of Proposition~\ref{prop:row-car-marginal},
of mean one on \(\M_h\). Explicitly take one prime in
each of finitely many disjoint degree intervals in
\([\rho_1 N,\theta N]\), and an arbitrary monic residual
factor of degree in \([\rho N,2\rho N]\), with
\(0<2\rho<\rho_1\). Choose the intervals so that varying
the prime degrees independently leaves the residual in
the indicated interval. Divide the indicator by its mean.
Disjointness and the residual bound ensure uniqueness.
The prime polynomial formula gives a mean bounded below
before division. This construction is uniform in the
normalized lengths by a finite cover. In particular
the weight is a function of the degree pattern alone.
Choose all these constants before taking \(\kappa\) small.

For now let \(B\) be squarefree of degree \(b\), with all
prime degrees \(>\kappa N\). The definition below may
use any such \(B\), independently of \(D,E\).
Let
\[
 {\cal I}_B=\{M\text{ monic}:(M,B)=1,\quad
                    \deg M\le pG,\quad\deg\rad M\le G\}.
\]
We use the Ramanujan sums
\[
 c_M(Y)=\sum_{L\mid(M,Y)}|L|\mu(M/L)
       =\sum_{T\bmod M}^{*}e_M(TY),
\]
where \(e_M(H)\) is the chosen character of
\(\residue(H/M)\) and the star means unit numerators.
With \(\E_B\) denoting the uniform mean on
\(Y\in\M_h\) prime to \(B\), define
\begin{equation}\label{eq:odd-corr}
 a_M=\frac{\E_B w_h(Y)c_M(Y)}{\varphi(M)},\qquad
 \weightfun_B(Y)=\one_{(Y,B)=1}
          \left(w_h(Y)-\sum_{M\in{\cal I}_B}a_M c_M(Y)\right).
\end{equation}
Here \(\varphi\) is the order of the unit group.
The set includes \(1\). The correction satisfies
\begin{align}
 |a_M|&\le q^{-\deg M+o(N)},\qquad
       \|\weightfun_B\|_\infty\le q^{o(N)},\label{eq:odd-coeff}\\
 a_1&=1+q^{-\Omega(N)},\qquad
 |a_M|\le q^{-\deg M-\Omega(N)}
               \quad(0<\deg M\le\eta_1 N),\label{eq:odd-smallcoeff}
\end{align}
for some fixed \(\eta_1>0\), possibly depending on
\(\kappa\). The first bound follows from the divisor
formula and the unrestricted mean of
\(|L|\one_{L\mid Y}\). In the second, sum first over
\(L\mid Y\), then over \(M/L\) with weight \(1/|M/L|\).
For the last two assertions the excluded nonunits at
\(B\) have density \(q^{-\kappa N+o(N)}\). For
\(\deg M<\min(\rho,\rho_1)N\) the prime slots are units
at \(M\) and the residual factor is uniform modulo \(M\).
In particular the unrestricted mean of \(w_h c_M\)
vanishes in this range for \(M\ne1\). Removing the nonunits
changes the mean by at most \(O(|M|q^{-\kappa N+o(N)})\).
Take \(\eta_1\) small enough compared with \(\kappa\).
The coefficients \(a_M\) for \(M\) prime to \(B\) depend
only on its pattern for this fixed \(B\), by permuting
the primes of each degree off \(B\). Hence on units
at \(B\) the same is true of \(\weightfun_B(Y)\). We use
\eqref{eq:odd-pattern} also after division by a specified
factor, distinguishing the valuations at its primes.

\begin{lemma}\label{lem:odd-proj}
Let \(S_1\) be monic with
\(\deg S_1+j_1\le pG,\ \deg\rad S_1\le G\),
where \(j_1\ge0\). The squared \(L^2\) norm of the
projection of \(\weightfun_B\) onto \(Y\bmod B^2 S_1\)
and the first \(j_1\) coefficients below the leading one,
with uniform monic measure, is at most
\[
                         q^{\deg S_1+j_1-z+o(N)}.
\]
\end{lemma}
\begin{proof}
First observe that
\(\E_B \weightfun_B c_L=0\) for \(L\in{\cal I}_B\).
Indeed the Ramanujan sums in \eqref{eq:odd-corr} are
orthogonal under this measure, with squared norms
\(\varphi(M)\), provided \(b+2pG\le h\).
This inequality holds since \(h=2b+z,\ z>pG\)
and \(pG<b\).
Orthogonality follows by Chinese remaindering and the
unit numerator expression. Consequently the mean on every
class of \((Y,S_1)\) among units at \(B\) is zero.
Remove the primes of \(B\) from \(S_1\) in this observation,
then use divisor inversion on the remaining divisors.

For a fixed gcd \(g=(Y,S_1)\) prime to \(B\), divide
out \(g\). This leaves the unit modulus \(B^2S_1/g\)
and transports the leading coefficient conditions by
a triangular bijection. All joint classes have the same
size by the length inequality \(z>\deg S_1+j_1\).
The principal mean is zero by the observation just made.
By \eqref{eq:odd-pattern} each normalized nonprincipal
coefficient is at most \(q^{-(h-\deg g)/2+o(N)}\).
Parseval on at most \(q^{2b+\deg S_1-\deg g+j_1}\)
characters gives the result in this stratum. Averaging
over the gcd proves the lemma.
\end{proof}

\section{The mean square on the prescribed critical class}
\label{sec:odd-var}

We keep the lengths of \eqref{eq:odd-size1}--\eqref{eq:odd-size3}.

Use the Hankel matrices and the convention for agreement at infinity
from Section~\ref{sec:hankel}.
We will use two counts. If a proper fraction of reduced
denominator degree \(j\) has its first \(L\) negative
coefficients supported on indices divisible by \(p\),
then either its derivative vanishes or \(2j>L\).
Indeed the derivative numerator has degree at most
\(2j-L-2\). In the second case the number of possibilities
is at most \(q^{2j-L+\lfloor L/p\rfloor}\).
For fixed prefix take one reduced fraction \(P_0/Q_0\).
For another \(P/Q\) the difference numerator has degree
\(<2j-L\) and determines the monic \(Q\) by reduction
modulo \(Q_0\), then \(P\). If the derivative vanishes,
the fraction is a \(p\)-th power. In particular for a
string supported on multiples of \(p\), of total length
\(L_0\), the number of rank \(r_1\) Hankel strings as
in Lemma~\ref{lem:odd-rec}, with \(2r_1<L_0\) and
\(r_1\) below both dimensions, is at most
\(q^{2r_1/p+O(\log N)}\). With denominator degree \(e_1\)
the proper rational part costs \(q^{2e_1/p}\) and
the terminal digits cost \(q^{(r_1-e_1)/p+O(1)}\).
Boundedly many extra digits change these counts by
a bounded factor.

\subsection{Statement and reduction to a pair of matrices}

An admissible unit \(\xi\bmod B^2\) is one for which
the finite residues of \(\xi/B^2\) vanish at every
prime of \(B\), in the sense of rational differentials.
There are \(\varphi(B)\) such units. Indeed the value
modulo \(B\) is arbitrary and the derivative at its
roots is prescribed by
\(\xi'=(B''/B')\xi\bmod B\).
Let \(W_0(Y)\) denote \(\weightfun_B(Y)\) multiplied, if desired,
by the indicator of a prescribed residue modulo a
fixed polynomial and a prescribed bounded number of
leading coefficients. These additional lengths are
fixed before taking \(N\) large. The prescriptions can
be chosen for each \(B\). Put
\[
 {\cal V}(B,X,\xi)=q^{2b+a}\E_{Y\in\M_h}
       W_0(Y)\one_{XY\equiv\xi\bmod B^2}
                     \one_{\Car(XY/B^2)=0}.
\]

\begin{proposition}\label{prop:odd-variance}
Uniformly for these tests one has
\[
 q^{-b}\sum_B \E_{X\in\M_x}
       q^{-b}\sum_{\xi\ {\rm admissible\ unit}}
        |{\cal V}(B,X,\xi)|^2
                         \le q^{-\tau-\Omega(N)} ,
\]
where \(B\) runs over the rough squarefree denominators
above. We do not impose any distribution condition on
the factorization of \(X\).
\end{proposition}

\begin{proof}
For \((X,B)=1\) reindex the sum of squares over \(\xi\)
by the class of \(Y\bmod B^2\). One can use all these
classes since \(W_0\) vanishes on nonunits, and the Cartier
test implies admissibility of \(XY\bmod B^2\). For
\((X,B)\ne1\) the original sum is zero. Enlarge it to
the nonnegative sum of squares indexed by \(Y\bmod B^2\)
with the same Cartier test. This allows an unrestricted
\(X\)-average without any cancellation of a nonunit
in a congruence. Expanding, the second monic has the
form \(Y_1=Y+B^2 Z\), \(Z\in V_z\), and the second
Cartier condition reduces to \(\Car(XZ)=0\).
The resulting upper bound is
\begin{equation}\label{eq:odd-square}
 q^{-b}\sum_B q^{b+2a}
    \E_{X,Y,Z} W_0(Y)\overline{W_0(Y+B^2Z)}
           \one_{\Car(XY/B^2)=0}\one_{\Car(XZ)=0}.
\end{equation}
The factor is \(q^{4b+2a-b-2b}\), including the residue
normalization and the coincidence of the \(Y\)-residues.

Use Fourier inversion with
\[
 \phi=U^p/B^2,\quad U\in t^{-a}V_{b+a},\qquad
 \beta=\sum_{i=1}^a\beta_i t^{-pi},\quad\beta_i\in k .
\]
These are precisely the \(b+a\) and \(a\) tests, in
dimensions over \(k\). For the first group the nonnegative
powers in \(U\) test the finite residues, since powers
of Frobenius run over all residues at the squarefree
\(B\). The negative powers test the polynomial part.
For \(XZ\), \(\deg XZ<d\), so the same \(a\) negative
powers suffice. For the first monic product the leading
term is allowed because \(d\not\equiv-1\bmod p\).
To check the finite part explicitly,
for \(U_+\in V_b\) the coefficient
\(\residue(U_+^pXY/B^2)\) is the sum over \(\pi\mid B\)
of the traces of \(U_+^p\) times the simple pole coefficients
of \(XY/B^2\) at a root of \(\pi\). No double pole term
enters this sum since \((U_+^p)'=0\). Nondegeneracy of
finite field trace and the Chinese remainder theorem give
all the required tests. At the other end \(t^{-pi}\)
tests the coefficient of degree \(pi-1\) of the polynomial
quotient. Thus the phase is the character of
\(\residue X(\phi Y+\beta Z)\), and inversion cancels
the prefactor in \eqref{eq:odd-square}.

Averaging in the free coefficients of \(X\) imposes
the vanishing of the first \(x\) negative coefficients
of \(\phi Y+\beta Z\), with a remaining phase from
the leading term. If the combined matrix
\[
                 [\,H_\phi^{x,h}\mid H_\beta^{x,z}\,]
\]
has rank \(R_0\), the absolute contribution is at most
\(q^{-R_0+o(N)}\). This bound is sufficient except
when both fractions are very special. In what follows
all rank sums and splits of degrees cost only polynomial
factors, included in \(q^{o(N)}\).

\paragraph{The first fraction.}
Write \(r_1=\rk H_\phi^{x,h}\).
For full rank the bound suffices by
\eqref{eq:odd-size2}, since there are \(q^{b+2a}\)
pairs of parameters. Otherwise use
Lemma~\ref{lem:odd-rec} with approximant \(P/Q\),
\(e_1=\deg Q,\ t_1=r_1-e_1\). Then
\[
              H=B^2 P/Q
\]
agrees with \(U^p\) through \(d-1-t_1\) places.
In particular its polynomial part is a \(p\)-th power.

Suppose \(H'\ne0\), and write \(g=\deg(B^2,Q)\).
The proper part has reduced denominator degree \(e_1-g\).
By the sparse prefix count the number of choices of
this proper part, including the as yet unspecified
negative coefficients of \(U^p\), is at most
\[
                  q^{2(e_1-g)-d+t_1+a+O(1)}.
\]
Indeed, for \(L_0=d-1-t_1\) the prefix count is
\(q^{2(e_1-g)-L_0+\lfloor L_0/p\rfloor}\), and at most
\(a-\lfloor L_0/p\rfloor\) coefficients of \(U^p\)
remain free on the negative side. The same convention
is used for the second fraction below. Every prime of \(B\)
not in \(Q\) divides the numerator of the derivative
of this proper part. Indeed \(H\) has at least a double
zero there. The numerator is nonzero of degree \(O(N)\).
Thus the part of \(B\) outside \(Q\) has \(q^{o(N)}\)
choices. Its remaining squarefree part has degree at
most \(g\) and costs \(q^{g+o(N)}\). The polynomial
part of \(H\) is \(U_+^p\) with \(\deg U_+<b\).
Its value at \(B\) outside \(Q\) is fixed by the
vanishing of \(H\), leaving at most \(q^g\) choices
by bijectivity of Frobenius there. These data determine
\(U,B\). Hence the normalized count averaged in \(B\)
is at most \(q^{2r_1-d+a-b+o(N)}\). Its geometric mean
with the trivial \(q^{b+a}\), multiplied by
\(q^{a-r_1+o(N)}\) for \(\beta\) and the rank saving,
gives \(q^{-d/2+2a+o(N)}\), as required.

We are left with \(H=L^p\). Put \(k_1=\deg\denom L\),
and let \(B_1\mid B\) be the product of primes at
which \(L\) has order at most zero. For \(L=0\)
take \(B_1=1,\ \denom L=1\).
If \(b_1=\deg B_1\), then
\[
                 Q=B_1^2(\denom L)^p,\qquad
                    e_1=2b_1+pk_1.
\]
This identity allows intersections between \(B_1\)
and \(\denom L\). The numerator of \(L\) has degree
\(< b+k_1\) and is divisible by \(B/B_1\).
Counting the denominator, the numerator and the
terminal coefficients gives at most
\[
 q^{b_1+2k_1+t_1/p+o(N)}\le q^{r_1/2+o(N)}
\]
choices of \(U\) at fixed \(B\). The \(q^{o(N)}\)
includes the choices of \(B_1\).

\paragraph{The second fraction.}
On the first block the left kernel contains
\(Q V_{x-r_1}\), by the rational approximation including
the terminal loss. Consequently
\[
 R_0\ge R_1=r_1+r_2,\qquad
             r_2=\rk H_{Q\beta}^{x-r_1,z}.
\]
Fix \(\epsilon_0>0\) sufficiently small in terms of all
the preceding margins. If
\(r_1/2+r_2>a+\tau+\epsilon_0 N\),
the trivial count of \(\beta\) and the last count of
\(U\) suffice. Otherwise \(R_1\le2(a+\tau+\epsilon_0N)<x\)
by \eqref{eq:odd-size2} and \(b>\tau\), and
\(r_2<z\) by \eqref{eq:odd-size1}. Apply
Lemma~\ref{lem:odd-rec} to the second block with
denominator \(Q_2\) of degree \(e_2\),
\(t_2=r_2-e_2\). Dividing the approximant by \(Q\)
gives a proper fraction with denominator dividing
\(Q Q_2\) agreeing with \(\beta\) through
\[
            x-r_1+z-1-t_2+e_1=d-1-t_1-t_2
\]
places. The polynomial part before division is included
in this approximation.

If this proper fraction has nonzero derivative, let
\(\ell\) be the degree cancelled from \(Q Q_2\).
Its sparse prefix count including the terminal choices
of \(\beta\) is at most
\[
       q^{2(e_1+e_2-\ell)-d+t_1+t_2+a+O(1)} .
\]
Restore \(Q Q_2\) by a monic factor of degree \(\ell\).
Given this product, \(Q,B_1,\denom L\) have only
\(q^{o(N)}\) choices. Completing \(B\) costs
\(q^{-b_1}\) after normalization. The numerator of
\(L\) and terminal part of \(U^p\) cost
\(q^{b_1+k_1+t_1/p+O(1)}\). Thus the average count
is at most \(q^{2R_1-d+a+k_1+o(N)}\).
After the rank saving the exponent is at most
\[
  2(a+\tau+\epsilon_0N)-d+a+
                   2(a+\tau+\epsilon_0N)/p+o(N),
\]
strictly below \(-\tau\) by \eqref{eq:odd-size3}.
This handles all cancellations in the second denominator.

\paragraph{Counting the simultaneous powers.}
Write the proper approximant to \(\beta\) as \(M_1^p\).
Put
\[
 D_0=[Q,\denom(M_1^p)],\qquad
                T=\deg D_0+t_1+t_2\le R_1 .
\]
We can assume the rational function
\begin{equation}\label{eq:odd-pole}
                 (L^p/B^2)Y+M_1^p Z
\end{equation}
has no finite poles. Indeed the two approximation errors
can affect only the last \(t_1+t_2+1\) of the first
\(x\) negative positions after multiplication by \(Y,Z\).
The extra one allows the leading monomial of \(Y\).
The first \(x-t_1-t_2-1\) positions must vanish and
this number exceeds \(\deg D_0\). A proper fraction of
denominator dividing \(D_0\) cannot have so many zero
initial coefficients unless it is zero.

For a contributing term \(Y\) is a unit at \(B\).
If \(\pi\mid B_1\) and \(L\) has pole order \(i\)
there, including \(i=0\) for a unit, then \(M_1\)
must have a pole of order at least \(i+1\). In fact
the first term of \eqref{eq:odd-pole} has pole order
\(pi+2\). It follows that \(D_0\) is a \(p\)-th power.
For each fixed \(B\) the number of pairs with these
parameters is at most
\begin{equation}\label{eq:odd-pcount}
                            q^{3T/p+o(N)} .
\end{equation}
To see this let \(\deg D_0=pj_0\). Its root has
\(q^{j_0}\) choices, and the two reduced denominators
and \(B_1\) are divisors, with \(q^{o(N)}\) choices.
The numerators cost at most
\(q^{b_1+\deg\denom L+\deg\denom M_1}\).
The exponent is at most \(2j_0\), since at primes
of \(B_1\) the extra unit of order is paid by
the larger pole order of \(M_1\), and elsewhere the
maximum of the two orders suffices in each copy.
The terminal choices cost at most
\(q^{(2t_1+t_2)/p+O(1)}\).
This proves \eqref{eq:odd-pcount}. In particular the
restriction at the primes shared with \(B\) matters
even for counting rational powers.

Choose a real threshold \(T_*\) strictly between
\(p\tau/(p-3)\) and \(pG\), with linear margins.
For \(T>T_*\), \eqref{eq:odd-pcount} and
\(R_0\ge T\) suffice. For smaller \(T\) we need
a bound using the centering of the weight.

\paragraph{Matching the two images.}
Write \(Y=Y_0+B^2Z_1,\ Y_1=Y_0+B^2Z_2\), where
the common base \(Y_0\) is a monic lift in degree \(h\)
of a uniform class modulo \(B^2\). Then \(Z_1,Z_2\)
are independent uniform elements of \(V_z\), and
\(Z=Z_2-Z_1\). For fixed \(Y_0\), after averaging
in \(X\) the surviving pairs satisfy an affine matching
condition on the images of
\begin{equation}\label{eq:odd-twoimages}
            H_{U^p-\beta}^{x,z},\qquad H_\beta^{x,z}.
\end{equation}
The image vectors have a fixed sum, namely the negative
of the vector of the first \(x\) negative coefficients of
\(\phi Y_0\). This follows by writing
\[
 \phi Y+\beta Z
      =\phi Y_0+(U^p-\beta)Z_1+\beta Z_2 .
\]
The phase from
the leading term \(t^x\) separates into the two
variables and a constant.

Each map of rank \(l_i\), \(i=1,2\), in
\eqref{eq:odd-twoimages} is determined by a residue
and terminal digits of total length \emph{exactly}
\(l_i\le T\), with residue modulus dividing \(D_0\).
In fact the rational parts are \((L-M_1)^p,M_1^p\)
and agree through \(d-1-t_1-t_2\) places.
Take reduced denominators and the actual lengths of
the discrepancies in the first \(d-1=x+z-1\) places.
Their sums of lengths are at most \(T<\min(x,z)\),
so Lemma~\ref{lem:odd-rec} proves the assertion. The
leading phase requires at most one more terminal
digit in each box. In the \(Y_i\)-coordinate the
residue test together with the base is a residue
modulo \(B^2\) times the corresponding denominator,
even when the latter meets \(B\). The top digits
are related by a triangular change. The additional
fixed tests in \(W_0\) enlarge the lengths by \(O_j(1)\).
The radical of each additional modulus beyond \(B^2\)
has degree at most \(T/p+O_j(1)<G\).

For this base let \(f_i\) be the mean of the weighted
phase on each image in \eqref{eq:odd-twoimages}, as a
function of the image value. Each value has probability
\(q^{-l_i}\). The matching with the other image is
one-to-one on subsets of the images. Cauchy--Schwarz
on these subsets bounds the absolute contribution by
\[
                    q^{-(l_1+l_2)/2}\|f_1\|_2\|f_2\|_2
\]
with normalized norms. In detail, each matched pair has
mass \(q^{-l_1-l_2}\), and the two unnormalized squared
norms in Cauchy--Schwarz are at most
\(q^{l_i}\|f_i\|_2^2\), since each image value occurs in at
most one pair. After averaging over the base,
the square of each norm has mean at most
\(q^{l_i-z+o(N)}\) by Lemma~\ref{lem:odd-proj}.
Indeed project first onto the stated residue and digit
data which include the phase and the extra tests,
then condition on the image. Keeping the extra tests
as indicators can only lower the first squared norm.
A second Cauchy--Schwarz now gives \(q^{-z+o(N)}\)
per frequency pair. By \eqref{eq:odd-pcount} the sum
costs at most \(q^{-z+3T_*/p+o(N)}\), which is
\(q^{-\tau-\Omega(N)}\) since
\(z>pG\) and \((p-3)G>\tau\).
This includes zero frequencies. Together the bounds
prove the proposition.
\end{proof}

\subsection{The unweighted classes and the correction on them}

Let \(I=I_0^p\) be a fixed monic \(p\)-th power,
\(i=\deg I\), and prescribe a residue modulo \(I\)
and \(j_0\) leading coefficients of a monic
\(K\) of degree \(2b+d\). The bottom and top tests
are fixed before \(N\) grows. For an admissible unit
\(\xi\) prescribe \(K\equiv\xi\bmod B^2\) as well.
Write \(a_*=\lfloor(d-i-j_0)/p\rfloor\).
If nonempty, the class with \(\Car(K/B^2)=0\)
has size
\begin{equation}\label{eq:odd-kclass}
                         q^{d-i-j_0-a_*}.
\end{equation}
Indeed its differences before the Cartier test are
\(B^2 I V_{d-i-j_0}\), and Cartier on the quotient
has image \(I_0 V_{a_*}\).

For \(X\) monic of degree \(x\) and a unit at \(B I\)
the conditions on \(K=XY\) prescribe \(Y\bmod B^2 I\)
and \(j_0\) top digits of \(Y\). The box of differences
is \(B^2 I V_{z-i-j_0}\).
Except for \(q^{x-\Omega(N)}\) choices among squarefree
\(X\), the number of \(Y\)'s satisfying all the
conditions is
\begin{equation}\label{eq:odd-yclass}
                         q^{z-i-j_0-a_*}.
\end{equation}
The inhomogeneous Cartier test lies in \(I_0 V_{a_*}\)
by subtraction of a member of the \(K\)-class. We need
surjectivity of \(Z\mapsto \Car(XZ)\) for
\(Z\in V_{z-i-j_0}\) onto \(V_{a_*}\).
An annihilator gives a nonzero sparse
\(\beta=\sum_{j=1}^{a_*}b_j t^{-pj}\)
with \(\residue(\beta XZ)=0\) on this box.
At rank \(r_0\) of \(H_\beta^{x,z-i-j_0}\) this costs
at most \(q^{-r_0}\) in the monic \(X\)-box.
For \(r_0>a_*+\epsilon_1 N\) use the trivial count,
with \(\epsilon_1\) sufficiently small. Otherwise
\(2r_0<d-i-j_0-1\) and both dimensions exceed \(r_0\),
so the count is \(q^{2r_0/p+O(\log N)}\).
This suffices at ranks bounded below by any fixed
positive fraction of \(N\). At smaller ranks the
approximant is a proper \(p\)-th power with denominator
\(Q\), and at most \(r_0\) terminal positions are lost.
Annihilation against all \(Z\) forces the first
\(z-i-j_0-r_0-1\) negative coefficients of the rational
part times \(X\) to vanish. This is more than \(\deg Q\),
so \(Q\mid X\). This contradicts squarefreeness unless
\(Q=1\). A nonzero purely terminal string would have
its first nonzero position \(l\) in
\((x,x+z-i-j_0]\). The coefficient at position \(l-x\)
in \(\beta X\) is then nonzero, a contradiction.
This also handles a possible last position unseen by
the free \(X\)-matrix. This proves \eqref{eq:odd-yclass}.

\begin{lemma}\label{lem:odd-return}
Averaged with mass \(q^{-x}\) over \(X\) of degree
\(x\) prime to \(BI\), the absolute error from replacing
\(\sum_{M\in{\cal I}_B}a_M c_M(Y)\) by \(1\) in
the \(Y\)-sum of \eqref{eq:odd-yclass} is
\(O(q^{z-i-j_0-a_*-\Omega(N)})\).
This is uniform in \(B,\xi\) and the fixed data.
\end{lemma}
\begin{proof}
The term \(a_1-1\) is harmless on the surjective
classes by \eqref{eq:odd-smallcoeff}. For the mean over
all \(X\), its cost follows also by the Fourier count
below with \(M=1\). Treat it as coefficient \(a_1-1\)
at \(M=1\).

Write \(Y=Y_0+B^2 Z,\ Z\in V_z\) before the fixed tests,
where \(Y_0\) depends on \(X,\xi\).
Expand the latter tests additively on \(Z\), with a bounded
number of frequencies \(\lambda_0\) supported on \(I\)
and at the top. These frequencies are independent of \(X\)
as a set since the required residue and leading values,
after dividing by \(X\), affect only the phases.
Expand the \(a\) Cartier tests at infinity and the
Ramanujan sum. The finite Cartier tests are automatic.
After normalizing by \eqref{eq:odd-yclass}, at a cost of
a bounded factor depending on the fixed data, it suffices
to count
\begin{equation}\label{eq:odd-returnfreq}
        \residue\big((\beta X+B^2 T/M+\lambda_0)Z\big)=0
                         \qquad(Z\in V_z)
\end{equation}
with \(\beta=\sum_{j=1}^a b_j t^{-pj}\) and \(T\bmod M\)
a unit numerator. For \(M=1\) take the zero fraction.
All shifts \(Y_0\) have disappeared from this test.

Put \(r_0=\rk H_\beta^{x,z},\ m_0=\deg M\).
At each \(T\) the probability over \(X\), enlarged to
all monics, is at most \(q^{-r_0}\).
For each \(X\) there is at most one \(T\) since
\((B,M)=1,\ m_0\le pG<z\).
Thus including the coefficient, the cost per
\((\beta,M)\) is at most
\(q^{-\max(r_0,m_0)+o(N)}\), with an additional
exponential saving when \(m_0\le\eta_1 N\).
There are at most \(q^{G+o(N)}\) such moduli,
by first choosing their radical and then the
multiplicities on that fixed support.

For \(r_0>a+G+\epsilon_1 N\) use the trivial
\(q^a\) choices of \(\beta\). Below this cutoff the
rank is less than both dimensions and \(2r_0<d-1\)
if \(\epsilon_1\) is sufficiently small, so there
are \(q^{2r_0/p+O(\log N)}\) choices.
For \(r_0\ge2G\) this saves a positive linear exponent,
since \(2(1-2/p)>1\).
For \(r_0<2G\) and \(r_0+m_0+O_j(1)<z\),
\eqref{eq:odd-returnfreq} implies
\(M\mid I Q\), where \(Q\) is the denominator of the
rational approximant to \(\beta\).
Indeed after losing the terminal positions, the proper
part of the sum of fractions has at least its denominator
degree in zero initial positions. More explicitly the loss
from \(\beta X\) is at most \(r_0-\deg Q+1\) and the
common denominator divides \(Q M I\).
This leaves \(q^{o(N)}\) possible \(M\)'s. The rank
saving suffices if \(r_0\) exceeds a small fixed multiple
of \(N\). At the very small ranks use \(m_0\le\deg Q+i\)
and \eqref{eq:odd-smallcoeff}. Finally when
\(r_0+m_0+O_j(1)\ge z,\ r_0<2G\), we have
\(m_0\ge z-2G-O_j(1)>(p-2)G\) with margin.
This beats \(G+4G/p\) for the moduli and frequencies.
All errors are exponentially small, as claimed.
\end{proof}

\subsection{Smoothness and the transfer to a single target}

\begin{corollary}\label{cor:odd-smooth}
For all but \(q^{2b-\tau-\Omega(N)}\) pairs
\((B,\xi)\) as in Proposition~\ref{prop:odd-variance},
a positive proportion of the class in
\eqref{eq:odd-kclass} is \(\theta N\)-smooth.
The assertion holds simultaneously for any fixed finite
set of the extra jet prescriptions. The proportion is
bounded below independently of these prescriptions
and their fixed lengths.
\end{corollary}
\begin{proof}
For each of the \(\gg N\) choices of \(z\) in the
permitted interval take squarefree \(X\)'s of degree
\(x\) made up of distinct primes of degrees in
\([\rho_1 N,\theta N]\), prime to \(B I\). One may
decrease \(\rho_1\) uniformly for these choices.
Their number is \(\gg q^x/N\), by varying the prime
degrees in disjoint short intervals with the last one
fixed by subtraction, as in Proposition~\ref{prop:row-car-marginal}.
The prime polynomial formula gives the lower bound
with constants uniform by a finite cover of the
normalized lengths. The exclusions at \(B I\) cost
exponentially little for fixed \(I\).

Use Proposition~\ref{prop:odd-variance} with the extra
\(Y\)-tests for the prescribed \(K=XY\) conditions.
These tests can be selected separately for each \(X\)
by summing the squared bounds for the bounded number
of choices. In fact, for a fixed \(K\)-test, each unit \(X\)
determines one residue and one sequence of leading digits
of \(Y\). For each \(X\) the corresponding square is at
most the sum of squares over all these possible tests.
The ratio between the inverse normalization
\(q^{h-2b-a}\) in that proposition and
\eqref{eq:odd-yclass} is bounded for the fixed tests.
Thus, outside the asserted number of pairs, the
\(X\)-average of the absolute error from \(\weightfun_B\),
in units of \eqref{eq:odd-yclass}, is exponentially
small. This follows by Cauchy--Schwarz and Markov,
retaining a sufficiently small fraction of the
strict exponential saving beyond \(\tau\). The union
over all the lengths costs only a polynomial.
By \eqref{eq:odd-yclass}, Lemma~\ref{lem:odd-return} and
the unit condition at \(B\), the count with weight
\(w_h(Y)\) on the indicated \(X\)'s is at least
\[
             \gg q^x q^{z-i-j_0-a_*}/N
                       =q^{d-i-j_0-a_*}/N
                \quad\text{up to a fixed positive factor}.
\]
Here one can restrict to the surjective \(X\)'s
when taking the lower bound, since the error bounds
were in absolute mean and \(w_h\) is nonnegative.
Each smooth product occurs with bounded total weight
even after summing over the lengths, since \(w_h\) is
bounded and every prime of \(X\) has degree at least
\(\rho_1 N\).
The bound follows from \eqref{eq:odd-kclass}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:odd-band}]
We detail the transfer, since the modulus on which
\(\xi\) was prescribed is larger than the exterior
modulus. We use the prime \(D\) of degree \(s\) and
independent prime slots \(R_i\) for \(R\) of total
degree \(r\), each of linear length with
\((p-1)\deg R_i\le s\), exactly as in Section~\ref{sec:row-multiple}.
Discard intersections and repetitions as there.
Use \(0<\theta<\inf_N c_0/(100N)\), and consider
\[
     K=W(B,CR),\qquad B=ED,\qquad
        g=\E_{D,R}\one_{\{K\ne0,\ K\ \theta N\text{-smooth}\}} .
\]
Every summand is invariant under
\(x_0\mapsto x_0+DR^{p-1}Z^p\), \(Z\in V_{c_0}\).
The proof of Theorem~\ref{th:row-multiple} needs the inequality
\(r-\Delta\gg N\) only in the multiplicative mixing step
of Lemma~\ref{lem:row-multiple-density}. We replace its density conclusion
as follows.

Fix the finite and leading jets of the row used in
that lemma. Explicitly they prescribe \(x_0\bmod I\)
and the top \(h_j\) coordinates of \(x_0\), where
\[
 I=\left(\operatorname{lcm}_{M\ {\rm monic},\,\deg M\le j}
                  M\right)^p,\qquad
                          h_j=p(j+1).
\]
For \(C\) these data are a residue modulo \(I\) and
\(h_0=h_j+1-\iota\) coefficients below the leading one,
including the digit forced by monicity when \(\iota=0\).
For \(U=CR\), the condition \(R\mid U\) can be removed
without changing \(W(B,U)\). The kernel translations
by \(B I V_r^p\) visit each residue at \(R\) exactly
once. Indeed \((BI,R)=1\), \(R\) is squarefree, and
\[
 b+i+p(r-1)<\deg C+r-h_0
\]
follows from the margin \(m-S\gg N\). Each orbit has
exactly one multiple of \(R\), and division of such a
multiple recovers precisely the required \(C\)-class.
The fixed residue modulo \(E\) is \(FR/J\), and the
residue at \(D\) is free. We may restrict to units
there at loss \(q^{-s}\). For fixed \(U\bmod B\)
the residue of \(K\) at \(B^2\) is exactly the
admissible class determined by
\[
                          K\equiv-B'U\bmod B.
\]
Indeed the variation \(U\mapsto U+BZ\) changes \(K\)
by \(B^2 Z'\). With the fixed finite and top data the
image is uniform on the full corresponding Cartier
class because the variations give \(B^2 I Z'\) in the
available length, precisely the differences in
\eqref{eq:odd-kclass} before scaling. To check the top
convention, if \(U\) has degree \(b+d_0\), then
\(d_0=m+1-\iota+r-s\). Prescribing \(h_0\) top
digits of \(U\) leaves the variation
\(B I V_{d_0-i-h_0}\). The highest \(K\)-coefficient
which can vary has degree at most \(2b+d_0-h_0-2\).
The skipped leading positions in this difference space
relative to \(2b\) are precisely the indices
\(-1\bmod p\). If the forced higher digits are zero,
require the first available coefficient to be nonzero,
at cost at most \(q/(q-1)\) in proportion. Otherwise
take the fixed leading coefficient. After division by
it the degree is \(2b+d\) with the claimed bounded
change and \(d\not\equiv-1\bmod p\). The fixed higher
digits, including leading zeros if any, impose only
boundedly many top positions of this monic polynomial.
For example one may take the number of prescribed
positions below its leading term to be
\(\max(0,d-(d_0-h_0-1))\) when the leading term is
already fixed. In this case the difference space is
\(B^2 I\) times the derivatives of \(V_{d_0-i-h_0}\).
If the first available free coefficient was fixed
instead, the same space with vanishing of that
coefficient gives the full differences below it.
This also follows by integrating the polynomial
difference divided by \(B^2 I\), using \(I'=0\).
All possible scalings and extra jets form a bounded
list at fixed \(j\).

For fixed \(E,D\) let \(f_{E,D}(\zeta)\) be the
fraction of unit residues at \(D\) which are bad in
Corollary~\ref{cor:odd-smooth} for the prescribed value
\(U\bmod E=\zeta\). Include all the possible fixed
data, so that there is no dependence on \(R,J\) in
the definition of the function. The map on unit
residues just described, including a fixed nonzero
scaling, is bijective. With \(G_E=(k[t]/E)^\times\),
\begin{equation}\label{eq:odd-bad}
 q^{-v}\sum_E\E_D \E_{\zeta\in G_E} f_{E,D}(\zeta)
                           \le q^{-\tau-\Omega(N)} .
\end{equation}
Here we sum over rough squarefree \(E\) prime to \(F\)
and count a bad denominator only when \(D\nmid E\).
Each \(B\) occurs with at most \(O(N)\) distinguished
prime factors \(D\), and \(\#\cP_s\gg q^s/s\).
The unit group sizes are \(q^b(1+o(1))\) at the fixed
cutoff. These facts justify the normalization in
\eqref{eq:odd-bad}.

The prime slots of \(R\) give
\(\big|\E_R\chi(R)\big|\le q^{-r/2+o(N)}\)
for every nonprincipal character on \(G_E\), assigning
zero to nonunits, by the prime character bound.
By multiplicative Parseval, the mean square over
\(\zeta\in G_E\) of the deviation of
\(\E_R f_{E,D}(\zeta R)\) from its constant part is
at most \(q^{-r+o(N)}\E_{G_E} f_{E,D}\),
since \(0\le f_{E,D}\le1\).
For fixed \(E\) the values \(F/J\bmod E\) are distinct
for the allowed monics \(J\) of degree \(u\le v\).
The normalized \(q^{-u}\)-sum costs at most \(q^{v-u}\)
relative to the group mean. Consequently the mean square
error after averaging \(D\), normalized by \(q^{-v-u}\)
over \(E,J\), is at most
\[
                  q^{\Delta-r-\tau-\Omega(N)} .
\]
The constant part has exponentially small mean by
\eqref{eq:odd-bad}. All slot intersections omitted from
the character calculation have exponentially small mass
for each row. It follows that outside exponentially few
rows in this normalization every jet mean of \(g\)
is bounded below by a fixed positive constant.
This is the required substitute for Lemma~\ref{lem:row-multiple-density}.

For clarity the other steps of Section~\ref{sec:row-multiple}, use
\(s,c_0,m-S\gg N\), the bounded prime slots of \(R\),
\(m\gg N\) and \(\Delta\ge\sqrt N\). They use no
comparison between \(r\) and \(\Delta\).
Lemma~\ref{lem:row-multiple-rank} gives concentration on the fixed jet
partition. Insert the reciprocal of the projected
mean times \(g\), choosing \(j\) large at fixed
\(\kappa\), and apply the block approximation before
expanding the reciprocal in characters. The signed
calculation in the proof of Theorem~\ref{th:row-multiple} groups by
\(A,J,D,R\). The free exterior parameter has length
\(\Delta\) and the two signs after Cauchy--Schwarz
have critical factors \(R^{p-2}W(B,CR)\).
The regularity tests use \(m\) and \(c_0\), and the
common prime test uses the length \(\Delta\).
Subgroup differences leave a complete character test
at a simple unshared prime of degree \(>\sqrt N\).
Thus that proof gives exactly the asserted estimate
with the new density input. All averages over exterior
factors here have kept \(F\) fixed.
\end{proof}

\chapterline{III. From signed averages to irreducible pairs}
\section{Empty marks and estimates for rough pairs}\label{sec:row-third}
\begingroup
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{1.5em}

Theorem~\ref{th:odd-band} has a gap condition. Two positive exterior
degrees in the excluded strip have small total weight. If both are
zero, the weight of the pair of empty divisors is one. We handle this
case separately, using a construction of multiple translates in
the spirit of Balog and Ruzsa~\cite{BR}.

\subsection{The two signs with no exterior factors}

The prime direction here permits finitely many refinements of the
fixed jets after choosing the roughness cutoff.
\begin{lemma}\label{lem:row-third-origin}
For \(q\) fixed and odd, \(P\) uniform in \(\M_N\),
\(F\in\M_{N+1}\), \(Q=F-P\), write
\(\mathcal R=\{p_*(PQ)>y\}\). For every \(B>0\),
sufficiently small fixed \(\kappa\) and sufficiently large
\(N\), uniformly in \(F\) and additive twists,
\[
  \left|\E_P\one_{\mathcal R}\mu(P)\mu(Q)\xi(P)\right|
                        \ll_{q,B}\kappa^B V_y(F).
\]
\end{lemma}

\begin{proof}
Take \(s=N/5+O(p)\) with \(p\mid N-s\), \(c=(N-s)/p\),
and \(0<\theta<\liminf c/(100N)\).
Consider any class \(\mathcal C\) of \(P\) with a fixed
residue modulo a monic \(p\)-th power \(M\) divisible by
\(I_j\) of \eqref{eq:row-res-jets}, and \(h\) prescribed
digits below the leading term. Assume \(PQ\) is a unit at
\(M\), \(j\) sufficiently large, and
\(\deg M+h\le C_1 q^j\). We keep \(j\) fixed before letting
\(N\) grow. The constant \(C_1\) will be fixed throughout.
Write \(V_{M,y}\) for the product \(V_y(F)\) omitting
primes of \(M\). The upper and lower block approximations
give \(\Prob_{\mathcal C}(\mathcal R)\asymp V_{M,y}\)
uniformly, since the product tests off \(M\) use only
\(O(\sqrt\kappa N)\) digits.

\paragraph{Two smooth critical polynomials.}
Starting at \(b_1=1\), form
\[
 L_a=\operatorname{lcm}_{i<l\le a}(b_l-b_i),
 \qquad b_{a+1}=b_a+t^{h+3} M L_a ,
 \qquad L=L_k ,
\]
with \(L_1=1\) and monic associates understood. For fixed
\(k\) these degrees are \(O_k(\deg M+h+1)\).
Draw \(D\) uniformly among degree \(s\) monic primes with
the prescribed \(h\) digits of \(P\) and the residue of
\(P-F\bmod M\). This residue is a unit. Independently take
\(U\) uniform in \(V_N\) with
\(U\equiv-b_k^p F\bmod ML^p\). For each \(i\),
\[
                     H_i=W(D,U+b_i^p F)
\]
is nonzero and \(\theta N\)-smooth with probability at least
\(\delta_0>0\) independent of \(k,j,h,M,D,F\).
Indeed the second argument has degree \(N+1+p\deg b_i\)
and fixed top digits through the coefficient at degree \(N\).
Its residue is fixed modulo \(ML^p\). The image calculation
in Lemma~\ref{lem:row-multiple-density} gives the full
corresponding class in Lemma~\ref{lem:row-multiple-jets}.
The leading multiplier is \(N+1+p\deg b_i-s=1\) in the
field. We may use a fixed small roughness parameter in
that lemma, since \(D\) is prime of degree \(s\).

Choose \(k\delta_0>2\), and draw independently a uniform
pair \(i<l\le k\). With \(d=b_i-b_l\) put
\[
    Z=(U+b_i^pF)/d^p,\qquad P=Z+D z_0^p ,
\]
where \(z_0\) is any monic of degree \(c\), congruent to
one modulo \(ML\), with the next \(h+1\) leading digits
zero. Since \(b_k\equiv b_l\bmod ML_l\), we have
\(Z\equiv F\bmod M\) and \(Z\) is a polynomial.
The degree gaps give \(\deg Z<N-h\), hence \(P\in\mathcal C\).
We obtain
\[
            H=W(D,P)=H_i/d^p,\qquad
            K=W(D,Q)=-H_l/d^p.
\]
The expected number of smooth \(H_i\)'s exceeds two, so a
positive proportion of draws give two nonzero smooth
polynomials \(H,K\), uniformly in the fixed data.

For each pair \(i,l\) put \(I=M(L/d)^p\), up to a unit,
\(h'=p\deg d\), \(\ell=\deg I+h'\).
Partition \(\mathcal C\) by residue modulo \(I\) and the
first \(h'\) digits. The conditional distribution given
such a subclass on the support is the product of uniform
\(P\) in that subclass and uniform prime \(D\) with one
residue modulo \(I\) and one block of \(h'\) top digits.
Indeed, for fixed \(D\), varying \(U\) gives precisely
\(I V_{N-\ell}\) as differences, and the subclass of \(D\)
maps bijectively to that of \(P\). On the new residue digits
the multiplier \(z_0^p\) is a unit and on the leading digits
it acts triangularly with diagonal one. The two tests are
independent for large \(N\). If all monic \(D\)'s with
the original prescribed data were used, the marginal of
\(P\) would thus be uniform in \(\mathcal C\).
With prime \(D\)'s its density \(a_{il}\) against this
uniform measure is constant on each subclass and at most
\[
         (1+o(1))\prod_{\pi\mid I,\ \pi\nmid M}
                        (1-|\pi|^{-1})^{-1}\le2 .
\]
This follows by the prime character estimate on the fixed
jet classes, with zero density for excluded residues.
Indeed \(\deg I\ll_{k,C_1}q^j\) and the new primes have
degrees \(>j\), so the sum of their reciprocal norms is
\(O_{k,C_1}(1/j)\).

\paragraph{A simple prime and survival.}
Require \(D\nmid PQ\), and a prime \(\pi\nmid DFK\)
of degree in \([\rho N,\tau N]\) with \(\pi\parallel H\).
Take \(0<\tau<\theta\) with \(6\tau N<s/3\), then
\(\rho>0\) sufficiently small. To check this requirement
before restricting to smooth values, on each product
subclass count such primes. At \(\pi\nmid F\), for fixed
\(D\) a unit there, the two conditions \(H=0,\ H'\ne0\)
modulo \(\pi\) have probability
\(|\pi|^{-1}(1-|\pi|^{-1})\), by the free first two
derivatives of \(P\). On this event \(K\ne0\bmod\pi\)
is \(W(D,F)\ne0\bmod\pi\), of probability
\(1-|\pi|^{-1}\) with uniform unit jets of \(D\).
The same calculation factors at any two distinct primes.
The jets of \(P\) are exactly uniform. Those of prime \(D\)
modulo the product of the two third powers have exponentially
small relative error in every unit class by the Hayes prime
bound, since the total degree is \(<s/3\) in addition to
the fixed digits. Consequently the count has mean
\(\log(\tau/\rho)+o(1)\) and variance at most that mean
plus \(o(1)\). Primes of \(F\) in the range have negligible
reciprocal mass. Chebyshev's inequality makes the cost of
a missing prime arbitrarily small. Also \(D\mid PQ\) costs
\(O(q^{-s})\) by the free \(P\) coordinate. Finally exclude
\(\pi\mid PQ\) at primes of \(I\) outside \(M\), at cost
\(O_{k,C_1}(1/j)\) by the marginal bound. Thus the indicator
\(g_D(P)\) of these requirements together with the two
smoothness conditions has mean bounded below by a positive
constant in the joint law, for large \(j\).

Put \(g=\E_{i,l} a_{il}\E_{D\mid P,i,l}g_D(P)\), with
zero on unsupported subclasses in the respective terms.
Then \(0\le g\le2\). For fixed \(D\) use the translations
\[
                 P\longmapsto P+D I^p Y^p,\qquad
                 Y\in V_{c-\ell}.
\]
They preserve the product subclass, \(H,K\), and the whole
selection. On each selected orbit the remaining sieve
primes off \(I\) forbid exactly
\(2-\one_{\pi\mid F}\) classes of \(Y\bmod\pi\), as
\(s>y\). The block sieve gives survival at least
\(V_{M,y}/2\). Write \(f(P)=\mu(P)\mu(Q)\xi(P)\).
On each orbit the block approximation with total degree
\(\le c/100\) costs \(O_{q,B}(\kappa^B V_{M,y})\) in mean,
since omitting the extra primes of \(I\) costs a bounded
factor. In a test class for \(Y\), the two Pellet formulas
use \(H,K\) and fixed residues at \(D\), exactly as in
Theorem~\ref{th:row-multiple}. Keep the simple prime just
found, of degree \(>y\) for small \(\kappa\). Its quadratic
character occurs only once. The other primes of \(HK\)
give bounded functions of their respective residues, even
when they divide \(I\). Group these into periods of degree
at most \(2\theta N\) and use the subgroup differences
and complete Weil bound of that theorem. The resulting
\(q^{-\Omega(N)}\) bound survives summing the polynomial
total masses of the tests. In conditional expectations
under uniform \(P\) in \(\mathcal C\) restricted to
\(\mathcal R\), denoted by \(\E^*\), we have proved
\begin{equation}\label{eq:row-third-origin-sel}
              \E^* g\gg_q1,\qquad
              |\E^* gf|\ll_{q,B}\kappa^B .
\end{equation}

\paragraph{Removing the weight.}
Refine by the common modulus and top length
\[
           M_+=(ML^p)^{p+1}I_{j+a},\qquad
           h_+=(p+1)p\deg L+h_{j+a}
\]
for a sufficiently large fixed integer \(a\).
These satisfy \(\deg M_++h_+\le C_1 q^{j+a}\).
Indeed first fix \(C_1\) to dominate twice the bound for
\((\deg I_j+h_j)/q^j\), and then choose \(a\) to absorb
the fixed multiple of \(\deg M+h+1\) from the construction
of \(L\). Let \(g^+\) be the uniform unsifted mean on each
refined class. We claim that
\begin{equation}\label{eq:row-third-origin-tail}
             \E^*|g-g^+|\ll_q (1+j)^{C_2}q^{-j/3}.
\end{equation}

Work on a supported subclass for a fixed pair, writing
\(P=P_a+IX\), \(D=D_a+ID'\) where \(X\in V_{N-\ell}\)
is uniform and \(D'\in V_{s-\ell}\) is subject to primality
of \(D\). For a frequency \(w\) on \(X\) the annihilation
of \(D I^{p-1} V_{c-\ell}^p\) is a system on \(D'\) of rank
\[
       r(w)=\operatorname{rank}
       (w(I^p t^{i+pl}))_{0\le i<s-\ell,\ 0\le l<c-\ell}.
\]
Its probability is \(O_q((1+r)^2 q^{-r})\) for \(r=r(w)\).
To verify uniformity in \(I,h'\), repeat the proof of
\eqref{eq:row-multiple-affine} in the \(s-\ell\) free digits,
testing only primes off \(I\). For \(r<(s-\ell)/8\) the
upper sieve loses at most
\((1+r)|I|/\varphi(I)\) up to an absolute field constant
from the discarded primes and primes of \(I\). Dividing
by the density \((1+o(1))|I|/(s\varphi(I))\) of primes
in this subclass cancels the extra factor. For larger
rank count all monics. Thus Cauchy--Schwarz and Parseval
bound the squared Fourier mass of the conditional average
over prime \(D\) above rank \(T\) by \(O_q((1+T)^2 q^{-T})\).

At rank at most \(j\), consecutive column relations as in
Lemma~\ref{lem:row-multiple-rank} imply vanishing on
\[
          I^p I_j V_{N-(p+1)\ell-\deg I_j-h_j}.
\]
In fact the shifts by \(t^{pl}\), \(0\le l<c-\ell-j\),
of \(I^p I_j V_{s-\ell-\deg I_j}\) span this space.
In the \(P\) coordinate one additional factor \(I\)
appears. Since \(I^{p+1}I_j\mid M_+\) and
\(h_+\ge(p+1)h'+h_j\), these frequencies are retained.
For a band \(T<r\le2T\) in the difference from projection,
every frequency of its squared modulus has rank at most
\(4T\). The rank separation proof in that same lemma
works on \(X\) with tests off \(I\) of total degree
\(\le s-\ell\), since \(I^p\) is a unit at those primes.
It gives an upper bound for the squared mass on
\(\mathcal R\) by its unsifted bound times
\(O_q((1+T)^2 V_{I,y})\). This includes the trivial range
\(4T\ge y\). If the subclass permits survival at \(I\),
its survival probability is comparable to \(V_{I,y}\)
by the block sieve. Otherwise it makes no contribution.
Cauchy--Schwarz, summation over \(T=2^b j\), and averaging
over subclasses and pairs, using \(a_{il}\le2\), give
\eqref{eq:row-third-origin-tail}.

Start with \(M=I_{j_0},h=h_{j_0}\) where \(j_0\) is
large enough that the last error is at most \(\kappa^B\)
at all subsequent levels. By \eqref{eq:row-third-origin-sel}
we have \(0\le g^+/2\le1\),
\(\E^*(g^+/2)\ge b_0>0\), and
\(|\E^*(fg^+/2)|\ll_{q,B}\kappa^B\), with \(b_0\)
independent of the level. On splitting off \(g^+/2\)
and conditioning the remainder on the refinement,
\[
  |\E^* f|\le C_{q,B}\kappa^B+
       (1-b_0)\max_{\mathcal C_+}
                          |\E^*_{\mathcal C_+} f|.
\]
Only admissible children occur. Iterate with \(j\) increased
by \(a\) each time until \((1-b_0)^b\le\kappa^B\) after
\(b\) steps. All sizes are fixed before \(N\) tends to
infinity. Averaging over the initial classes on the rough
set, whose probability is \(O_q(V_y(F))\), proves the lemma.
\end{proof}

\subsection{Reciprocal masses and truncation}
In what follows work on squarefree coprime rough pairs
\(X+Y=F\) and give each pair mass
\[
                  \mathfrak w_F=\frac{Nn}{q^N\Gd_q(F)}.
\]
Squares and common factors may be omitted throughout at
exponentially small cost for fixed \(\kappa\). Indeed either
a square of a prime of degree \(>y\) divides an endpoint or
a prime of \(F\) of that size does. The bound by all monics
still works with the first coefficient of the degree \(n\)
member prescribed. We have \(NnV_y(F)/\Gd_q(F)\ll_q
\kappa^{-2}\) by the prime product formula. Also
\begin{equation}\label{eq:row-third-recip}
 \sum_{\substack{\deg T\le n,\ T\ {\rm squarefree}\\p_*(T)>y}}
                      \frac{C^{\omega(T)}}{|T|}
                 \ll_{q,C}\kappa^{-C}\qquad(C\ge1),
\end{equation}
by the Euler product. The number \(\omega(T)\) counts prime
factors. A pattern records the multiset of prime degrees,
with multiplicities of degrees.

For each positive degree \(j\le n\) the sum of \(1/|T|\) over
squarefree rough \(T\) of degree \(j\) is \(O_{q,\kappa}(1/N)\).
To see this, mark a largest prime of \(T\), use the prime polynomial
bound at its degree \(>y\), and apply \eqref{eq:row-third-recip}
to the residual product. In particular the two reciprocal sums over
positive degrees within \(\sqrt N\) of one another cost
\(O_{q,\kappa}(N^{-1/2})\). When \(m\gg N\), the block sieve bounds
the rough row probability by \(O_q(V_y(F))\), so this strip contributes
\(o_\kappa(1)\) after normalization. A single positive rough degree
cannot lie within \(\sqrt N\) of zero for large \(N\).
Coefficients bounded by \(C^{\omega(J)}\) can be divided by this
quantity after grouping the rows by \(\omega(J)\). The reciprocal
sum \eqref{eq:row-third-recip} then absorbs the factors. We shall
also use exponential weights on the full patterns.
On the rough pairs, for every fixed
\(C\ge1\),
\begin{equation}\label{eq:row-third-moment}
 \sum_{X,Y}\mathfrak w_F C^{\omega(X)+\omega(Y)}
                         \ll_{q,C}\kappa^{-O_C(1)} .
\end{equation}
By Cauchy--Schwarz it suffices to weight one endpoint.
Fix the product of all but a largest prime of that endpoint
and denote its remaining prime degree by \(l>y\).
The number of choices for that prime leaving the other
endpoint rough is
\(\ll_q q^l\Gd_q(F)/(l y)\). Indeed sieve just through
degree \(y/20\), with square sieve support of degree
\(\le y/10\), on primes not dividing \(F\). The fixed
product is a unit at the tested primes, the root costs
\(1/(|\pi|-1)\) among primes, and at most one leading digit
is prescribed. The prime progression estimate of
\cite[Lemma 3.1]{Goro} bounds the total remainder by
\(q^{l/2+y/5+o(N)}\). The sieve denominator is
\(\gg_q y/\Gd_q(F)\), by comparison with the squarefree
reciprocal sum through degree \(y/20\) and deletion of
the primes of \(F\). This also follows by the square
minimization in \eqref{eq:row-multiple-affine}, replacing
\(1/|\pi|\) by \(1/(|\pi|-1)\). Now sum the fixed products
using \eqref{eq:row-third-recip} and \(l>y\).
This proves \eqref{eq:row-third-moment}. Truncate at
\(\kappa^{-B_3}\) with \(B_3\) sufficiently large and use
the next moment on the discarded tail, accounting also
for all choices of \(J\mid Y\). This proves the claimed
extension.

\endgroup

\section{Reciprocal sums for large exterior degrees}\label{sec:large-marks}
\begingroup
The next estimate takes the absolute value after summing the exterior
divisors. We include the Fourier numerator in one of the two populations
in a bilinear sum, using the reciprocal energy method
of Bagshaw~\cite[Sections~3--5]{Bag}. Write \(R=k[t]\).
For a monic modulus \(B\), write \(e_B(L)\) for a fixed nontrivial
additive character of \(k\) applied to \(\residue(L/B)\).

\begin{lemma}\label{lem:row-res-energy}
Let \(1\le h\le d\), and \(d,r=O(N)\). For monic \(B\) of
degree \(r\), give mass \(q^{-h-d}\) to each
\(Y/X\bmod B\) with \(0\ne Y\in V_h,\ X\in\M_d,\ (X,B)=1\),
adding masses at coincident points. Denote the resulting measure
by \(\nu_B\). For fixed \(k_0\ge1\), let
\(\mathcal E_{k_0}(\nu)=\sum_s|\nu^{*k_0}(s)|^2\), with
counting measure on residues. Then
\[
 q^{-r}\sum_{B\in\M_r}\mathcal E_{k_0}(\nu_B)
            \le q^{-\min(r,k_0(h+d))+o(N)} .
\]
For \(1/X\) alone with mass \(q^{-d}\) the bound is
\(q^{-\min(r,k_0d)+o(N)}\).
\end{lemma}
\begin{proof}
A modular equality which fails over \(k(t)\) allows at most
\(q^{o(N)}\) moduli by the divisor bound on its nonzero
numerator. It contributes \(q^{-r+o(N)}\). For rational equality
split the measure on \(k(t)\) according to \(g=\deg(X,Y)\).
The \(2k_0\)-th root of the energy is a norm by Fourier
transformation on the finite additive span of the support.
The triangle inequality over \(g\) costs only a polynomial.
In one part the reduced lengths are \(D=d-g,\ H=h-g\),
and the multiplicity is at most \(q^g\).

For \(2k_0\) reduced denominators of degree \(D\) let \(L\)
be their least common multiple, of degree \(l\). The maximum
valuation at each prime must occur at least twice, by reduction
of the cleared equality at that prime. Thus \(l\le k_0D\).
There are at most \(q^{l+o(N)}\) lists of denominators with
this \(l\). The linear map on numerators
\[
       (Y_i)\longmapsto\sum_i\pm Y_i L/X_i,\qquad Y_i\in V_H ,
\]
has rank at least \(Hl/D\). Indeed at \(H=D\) it is onto
\(V_l\), since the ideals generated by the \(L/X_i\) modulo
\(L\) span \(R/(L)\), and each coefficient can be reduced
modulo \(X_i\). The successive rank increments as \(H\)
increases are nonincreasing, by multiplication by \(t\) on
successive quotients. The number of solutions is therefore
at most
\[
         q^{l+2k_0H-Hl/D+o(N)}
                        \le q^{k_0(D+H)+o(N)} .
\]
Restoring the \(2k_0\) common divisors and the original
normalization proves the first assertion. For constant numerator
one, just the bound \(l\le k_0d\) suffices.
\end{proof}

\begin{proposition}\label{prop:row-res-edge}
In \eqref{eq:row-res-rows} suppose
\(0\le u\le v\le N/2+1,\ m\ge0\) and, for some \(\delta>0\),
\begin{equation}\label{eq:row-res-edge}
       8v+5u\ge6N+\delta N ,
       \qquad\text{equivalently}\qquad
       13m\le N+3\Delta-2\delta N .
\end{equation}
For either ordering of the summands let \(|b_2(A)|\le1\)
be supported on rough squarefree \(A\) prime to \(F\).
Then, for fixed \(B_0>0\) and all sufficiently small fixed
\(\kappa\), the sum over all monic factorizations of the
prescribed degrees satisfies
\[
 q^{-N}\left|\sum_{\substack{EA+JC=F\\ EA,\ JC\ {\rm rough}}}
                     b_2(A)\mu(C)\right|
 \ll_{q,\delta,B_0} \kappa^{B_0}\frac{\Gd_q(F)}{(1+y)^4}
                         +q^{-\Omega_\delta(N)} .
\]
In particular this covers \(u+v>12N/13\) with margin, even
without a large gap between the two degrees.
\end{proposition}

\begin{proof}
Set \(a=N+\iota-v,\ c_0=n-\iota-u\), so
\(a=c_0-\Delta+O(1)\) and \(0\le\Delta\le m+O(1)\).
The assumption gives \(7m<c_0+\Delta\), hence \(6m<c_0\),
with margins. Apply the sieve of Section~\ref{sec:blocks} with the tests
\[
    T\mid JC,\qquad AW\mid F-JC,\qquad
    TW\text{ squarefree},\quad (W,F)=1,\quad
    \deg(TW)\le\tau N .
\]
Here \(T,W\) are supported in degrees \(\le y\) and
\(\tau>0\) is sufficiently small compared with the margin.
At primes of \(F\) test \(JC\) alone. Split \(T=D D'\)
according as the prime divides \(C\) or does not, and write
\(C=D C',\ J=D'J'\). In the signed sum \(C'\) is prime to
\(T\), giving sign \(\mu(D)\mu(C')\). Put
\(M=AW,\ R_0=a+\deg W,\ l=\deg C',\ j'=\deg J'\).
Then \(J'\equiv (F/T)/C'\bmod M\) with unit residues.
If \(\iota=0\), \(JC\) has degree \(n\), and its next
coefficient must be the next coefficient of \(F\) minus one.
Split by the next coefficients of \(J',C'\) to impose this.
For \(\iota=1\) no further condition is needed. The split
costs \(O_q(1)\).

Fourier expansion of the allowed affine \(J'\)-class gives
\[
 q^{-h_0}\sum_{H\in V_{h_0}}\psi_H e_M\bigl((F/T)H/C'\bigr),
 \qquad h_0=R_0-j'+1-\iota=m+O(\tau N+1),
\]
with \(|\psi_H|=1\) independent of \(C'\) on a fixed top
class. If \(h_0=0\) only the constant term occurs.
For \(H=0\) the signed sum over \(C'\) is \(q^{o(N)}\) in
absolute value. Indeed the reciprocal series for the
unrestricted M\"obius function with a fixed next-coefficient
character is \(1-qz\) for the principal character and one
otherwise. The primes excluded at \(MT\) cost \(q^{o(N)}\)
by the fixed-support divisor estimate.

For \(H\ne0\) put \(G=(M,H)\), \(g=\deg G\),
\(B=M/G,\ r=R_0-g,\ H=GH'\), \(h=h_0-g\).
Thus \(H'\in V_h\setminus\{0\}\) is a unit at \(B\).
For fixed \(G,W\) the modulus \(B\) determines \(A\).
Extending the absolute values to all squarefree \(B\) in
the mean is harmless. In summing over \(G\) at fixed \(g\)
the change of modulus and the \(q^g\) choices cost at most
\(q^{r+g-a}=q^{\deg W}\) relative to the normalized \(A\)-mean.
The number of numerators is now bounded by \(q^h\).

On degree \(l=c_0+O(\tau N)\), split \(\mu=\mu_s+\mu_l\)
at \(\lfloor l/3\rfloor\), with the lower degrees in \(\mu_s\).
The convolution identity
\[
                  \mu=-\mu_s*\mu_s*1+\mu_l*\mu_l*1
\]
follows by expansion. When the two short factors have total
degree below \(l/3\), complete the remaining variable of
degree \(k'>2l/3\) modulo \(B\). The bound, with the top digit
and extra excluded primes treated by Fourier expansion and
inclusion--exclusion, is \(q^{o(N)}(q^{r/2}+q^{k'-r})\)
by the prime Kloosterman bound and the Chinese remainder
theorem. Indeed the extra exclusions off \(B\) give \(q^{o(N)}\)
terms by inclusion and exclusion. After each division the multiplier
is still a unit. If the remaining free length is below \(r\), complete
the affine coset by additive Fourier inversion, whose coefficient
norm is one. The complete sum is at most \(2^{\omega(B)}q^{r/2}\)
by the prime bound~\cite[Lemma~3.10]{Bag}. At length at least \(r\)
the complete Ramanujan sum has modulus at most one, with at most
\(q^{k'-r}\) repeats. Both \(k'-r/2\)
and \(r\) exceed \(h\) with margin, since \(c_0>6m\).

In the remaining terms group the two short factors together in
\(\mu_s*\mu_s*1\) and isolate one long factor in \(\mu_l*\mu_l*1\).
This separates the two factors \(X,Y\)
of \(C'=XY\) with degrees \(x\le y_1,\ x+y_1=l\),
\(x\ge l/3-O(1)\). The coefficients separate and are
\(q^{o(N)}\)-bounded, also after the top digit split.
The phase is \(e_B(b_0 H'/(XY))\) with \(b_0\) a unit.
For two positive populations \(\alpha_0,\beta_0\) of mass
at most one, allowing coefficients dominated by each, the
normalized bilinear Fourier sum \(\mathcal S\) satisfies
\[
     |\mathcal S|^4\le
       q^r\|\alpha_0\|_1^2\|\alpha_0\|_2^2
                        \mathcal E_2(\beta_0).
\]
Apply Cauchy--Schwarz twice and use Fourier orthogonality
in the second variable. Group \(H'/Y,1/X\) and, alternatively,
\(1/Y,H'/X\). Lemma~\ref{lem:row-res-energy} and H\"older in
\(B\) give respective average savings \(q^{-s_i+o(N)}\) with
\begin{align*}
   4s_1&=\min(h+y_1,r)+\min(2x,r)-r,\\
   4s_2&=\min(y_1,r)+\min(2h+2x,r)-r .
\end{align*}
As \(x>2m,\ y_1>3m,\ h+y_1\le r\) with margins, these are
\[
 4s_1=\min(h+y_1,m+\Delta+x)+O(\tau N+1),\qquad
 4s_2=\min(y_1,2m+\Delta+x-g)+O(\tau N+1).
\]
The first exceeds \(4h\) when \(x>3m-\Delta\) with margin.
The second does so when \(x<c_0-4m\) with margin.
These two ranges overlap by \(7m<c_0+\Delta\).
The savings absorb the \(q^h\) numerators and all
\(q^{O(\tau N)+o(N)}\) losses on first choosing \(\tau\)
small enough. Including \(q^{-h_0}\) and the original
\(q^{a+l}\) restores the normalization \(q^N\) up to those
losses.

For the error in the sieve we repeat the split without the sign.
Here \(C'\) must be prime to \(D'\) and \(M\), with no coprimality
condition at \(D\). The zero Fourier frequency for this split is
\[
 q^{N-a}\frac{\varphi(A)}{|A|}
         \frac{\varphi(W)}{|W|^2}
         \frac{\varphi(D')}{|D'|\,|T|}
   + O\big(q^{-h_0+o(N)}\big).
\]
Indeed count \(C'\) of degree \(l\) prime to \(MD'\) by inclusion and
exclusion, including the leading coefficient test where present,
and multiply by \(q^{-h_0}\). Summing the compatible next-coefficient
classes cancels the extra digit fixed on \(C'\). For \(H\ne0\) the
completion just proved applies with \(k'=l\) and the remaining
modulus of degree \(r=a-g+O(\tau N)\). Consequently the nonzero
frequencies
per split after completion cost at most
\(q^{\max(a/2,c_0-a+m)+O(\tau N)+o(N)}\) per \(A\).
Both exponents are below \(N-a=v+O(1)\) with margin,
since \(c_0=v+m+O(1)>6m\) and \(\Delta\le m+O(1)\).
The zero frequency gives base mass
\(q^{N-a}\varphi(A)/|A|\) per \(A\). When \(\iota=0\)
the single lost top coefficient multiplies the mass by
\(q^{-1}\), exactly compensating the extra degree of \(JC\).
For each small prime the two local excluded probabilities are
\((2-|\pi|^{-1})/|\pi|\) for \(JC\) and
\((1-|\pi|^{-1})/|\pi|\) for \(F-JC\) away from \(F\).
At primes of \(F\) only the first is used.
The block approximation of Section~\ref{sec:blocks}
now costs \(O(\kappa^{B_0})\) times the product of the
survival factors. The product is
\(\ll_q\Gd_q(F)/(1+y)^3\), and the rough \(A\)'s supply
one more factor \(O_q((1+y)^{-1})\).
\end{proof}

\subsection{Extension across half the degree}\label{sub:edge-extension}
We need a slight extension of the degree convention of
Proposition~\ref{prop:row-res-edge}. Its bound still holds
for the ordered exterior degrees in the rectangle
\begin{equation}\label{eq:row-pos-edge}
 .4188N\le u\le v\le .502N,\qquad v\ge .498N .
\end{equation}
In particular \(m=N-u-v\) can be slightly negative.
Here are the checks in its proof. We have
\[
 c_0>6m,\qquad c_0+\Delta>7m,\qquad c_0/3>m+\Delta,
                   \qquad v>\max(a/2,c_0-a+m)
\]
with fixed margins, where \(c_0=n-\iota-u\) and
\(a=N+\iota-v\). For the third inequality use
\(m+\Delta=N-2u\). The two prime-factor convolution
ranges, the two energy bounds and the unsigned completion
therefore have the same strict inequalities as in that
proof when \(m\ge0\). In particular \(h+y_1\le r\)
in the notation there follows from \(x\ge c_0/3-O(\tau N+1)\)
and the third inequality. When \(m<0\), the only change
in the expansion of the tested \(J'\)-class is that
\(h_0=R_0-j'+1-\iota\) can be negative. If \(h_0\le0\)
there are exactly \(q^{-h_0}\) choices in each residue
class of the free box and only the zero frequency occurs.
The same inverse series and the same unsigned principal
term apply with this multiplicity. If \(h_0>0\) then
\(h\le O(\tau N+1)\), and both energy savings, the
long variable completion and the unsigned error have
a fixed linear margin. For instance
\(x\ge c_0/3-O(\tau N+1)\),
\(y_1\ge c_0/2-O(\tau N+1)\) and
\(r=a+O(\tau N+1)\). These bounds in the two displayed
minima in Proposition~\ref{prop:row-res-edge} suffice.
The same sieve error proof applies. This proves the
extension.
\endgroup

\section{Pattern measures and unsigned tests}\label{sec:row-positive}
\begingroup
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{1.5em}
\subsection{The two measures and the order of limits}

Keep \(n=N+1\), \(d_X=N+\iota\), \(d_Y=n-\iota\),
\(\iota\in\{0,1\}\), and \(y=\lfloor\kappa n\rfloor\).
Normalize the parts of each pattern by the degree of
\emph{its own} endpoint, so each total is one. This changes
the normalized exterior degrees in the row estimates by
\(O(1/N)\). All applications below with linear margins
allow this change. Write \(\mass(S)\) for the sum of the
parts in a subset \(S\) of a pattern and
\(\mu(S)=(-1)^{\#S}\). The parts label the individual
primes. A sum over subsets is taken with this multiplicity.
Denote the indicator of a one-part pattern by \(\onepart\).

Let \(\patternmeasure\) be the counting measure of
Section~\ref{sec:row-third}, with mass
\(Nn/(q^N\Gd_q(F))\) on each rough squarefree coprime
pair with sum \(F\). In an argument of a measure, we
write \((f,g)\) for the product \(f(X)g(Y)\).
For degree \(d\), use the comparison measure \(\lambda_d\)
on patterns of parts \(j/d\) of integer degrees \(j>y\),
with mass
\[
               d\prod_{j>y}\frac1{j^{m_j}m_j!},
               \qquad \sum j m_j=d .
\]
This is \(d\) times the restricted cycle distribution of a
uniform random permutation. In particular
\(\lambda_d(\onepart)=1\). Set
\[
         \discrepancy=\patternmeasure-\lambda_{d_X}\otimes\lambda_{d_Y}.
\]
In the estimates with this measure \(o_*(1)\) denotes a
quantity whose absolute value tends uniformly to zero in
the following sense. Take the upper limit in \(N\) with
\(\kappa\) fixed, uniformly in \(F\), and then let
\(\kappa\) decrease to zero. No rate of decrease of
\(\kappa\) with \(N\) is required.

Here are three facts we use about these measures.
We include proofs to specify the precision needed.

\paragraph{Unsigned tests.}
For a bounded coefficient on the pattern of a marked
subset of \(X\) with mass at most \(1/2-\varepsilon\) for
a fixed \(\varepsilon>0\), sum this
coefficient over such subsets. The resulting unsigned test
paired with any bounded function of the pattern of \(Y\)
has \(\discrepancy\)-integral \(o_*(1)\).
The coefficients can also depend on the
other pattern. The same assertion holds with the endpoints
interchanged. We allow bounds by any fixed power of
\(\kappa^{-1}\).

First fix a margin \(\varepsilon>0\) below half.
Write \(X=EA\) with \(E\) marked. Fix the ordered prime
degrees of \(Y\). The condition on their product is
\(Y\equiv F\bmod E\), with one next coefficient imposed
when \(d_Y=n\). For each fixed degree list use ordered
prime slots, dividing by the factorials of the degree
multiplicities. Require roughness of \(A\) by the block
sieve on primes of degrees \(\le y\) away from \(F\).
At a prime of \(F\), \(Y\) is a unit, so no test is
necessary. For a term of modulus \(M\), the product is now
in the specified unit class modulo \(EM\).
By \eqref{eq:hayes}, the absolute
nonprincipal error for each modulus is
\(q^{d_Y/2+o_\kappa(N)}\) by multiplication of the
prime character estimates. Thus any total test degree
below \(\varepsilon N/2\) is permissible after summing
over \(E\). The number of lists for fixed \(\kappa\)
is polynomial in \(N\).
On the principal term the local probabilities at the
tested primes are \(1/(|\pi|-1)\). The product through
degree \(y\) off \(F\) is
\begin{equation}\label{eq:row-pos-prod}
 \prod_{\substack{\deg\pi\le y\\ \pi\nmid F}}
       \left(1-\frac1{|\pi|-1}\right)
       =(1+o_\kappa(1))\Gd_q(F)\prod_{\deg\pi\le y}(1-|\pi|^{-1})
\end{equation}
for \(N\to\infty\). The last product is the random
permutation small-cycle survival factor to first order
when the ratio of the remaining length to \(y\) tends to
infinity. More precisely, for a remaining length \(l\ge N/3\)
the cycle mass before multiplication by \(d_X\) is
\[
 [z^l]\exp\left(\sum_{j>y} z^j/j\right)
       =\sum_{j\le l}[z^j]\exp\left(-\sum_{i\le y}z^i/i\right).
\]
Truncating inclusion and exclusion by the same degree
blocks in the cycle calculation gives independent
means \(1/i\) in the factorial moments up to the
total test degree. These give the product
\(\exp(-\sum_{i\le y}1/i)\) with arbitrary power
precision in \(\kappa\) by the block error estimate,
and the finite field product in \eqref{eq:row-pos-prod}
has ratio \(1+o_\kappa(1)\) to this one by the zeta
function. The factor \(q^{-1}\) for a prescribed top
coefficient, when present, leaves \(q^N\) choices
before the residue test. Also
\(\varphi(E)/|E|=1+o_\kappa(1)\) uniformly on rough
\(E\). The prime polynomial formula for the slots of
\(E\) and \(Y\) therefore gives the product of the
two pattern measures for tests bounded by any fixed
power of \(\kappa^{-1}\), up to arbitrary power error
for fixed \(\varepsilon\). Repetitions, common factors
and intersections with \(F\) cost exponentially little
as in Section~\ref{sec:row-third}.

The test may also have a bound \(C^{\omega(X)+\omega(Y)}\)
for fixed \(C\). Indeed truncate at a sufficiently large
power of \(\kappa^{-1}\), as after
\eqref{eq:row-third-moment}, including all marking
multiplicities in the next moment. For the comparison
measure the corresponding moment bound follows by
designating a largest part, costing at most
\(O(C/\kappa)\) after multiplication by the total
degree, and summing the remaining parts with the
exponential series
\(\exp(\sum_{y<j\le n} C/j)\).
This proves the unsigned assertion. We deliberately retain
a fixed margin in it.

\paragraph{One signed pattern under the comparison measure.}
We record two elementary densities which will also be
used for the constants below. For real masses \(x>0\)
and cutoff \(z>0\) let \(\rho(x;z)\) be the sum of the
densities of positive lists with parts at least \(z\)
and total \(x\), weighted by
\[
                  \frac{1}{k!}\prod_{i=1}^k\frac{dx_i}{x_i}.
\]
Here the density is in the total mass, so the last
variable is fixed by subtraction. The empty list gives
a separate unit atom at zero. Define \(\rho_-(x;z)\) by
inserting \((-1)^k\) and keeping the same empty atom.
For \(x\ge z\),
\begin{equation}\label{eq:row-pos-buch}
  \rho(x;z)=\frac{\omega_0(x/z)}z,\qquad
  \rho_-(x;z)=-\frac{\varrho(x/z-1)}x .
\end{equation}
Indeed multiply by \(x=\sum x_i\) and mark one part.
This gives
\[
 u\omega_0(u)=1+\int_1^{u-1}\omega_0(t)\,dt
                      \quad(u\ge1)
\]
with integral zero for \(u\le2\). The signed recursion
gives the Dickman function \(\varrho=1\) on \([0,1]\),
\(u\varrho'(u)=-\varrho(u-1)\) for \(u>1\).
Equivalently \(u\varrho(u)=\int_{u-1}^u\varrho(t)\,dt\)
for \(u\ge1\). This identity and the differential equation
give positivity, monotonicity and
\(\varrho(u)\le1/\lfloor u\rfloor!\) by induction.
Also \(\omega_0(u)\le1\) for \(u\ge1\) and
\begin{equation}\label{eq:row-pos-buchbound}
                    \omega_0(u)<.568\quad(u\ge2).
\end{equation}
On \([2,3]\) the function is \((1+\log(u-1))/u\).
Its maximum is \(1/v\) at \(v\log v=1\), less than
\(.568\). The recursion preserves the bound thereafter.

For fixed \(\kappa\), marked subsets under \(\lambda_d\)
give products of the corresponding list measures in
the limit, with the total fixed at one. This follows
by separating the factorials and taking Riemann sums.
Only boundedly many parts occur, and equal-degree ties
among distinct parts have vanishing mass. For residual
length bounded away from zero and from the first cutoff,
the density approximation is uniform, by fixing the
last part by subtraction in each list. For example the
Riemann boxes meeting one of the finitely many bounding
hyperplanes have volume \(O_\kappa(1/N)\) in the free
coordinates. The one-part term is evaluated directly.
In particular, the \(\lambda_d\)-mean of a signed test
\[
        \mu(X)\sum_{S\subseteq X}\mu(S) f(S),
                \qquad \mass(S)\le .51
\]
is smaller than any fixed power of \(\kappa\) in the
iterated limit for fixed bounded weights on the marked
subset. This holds also with extra fixed exponential
bounds in its number of parts. The unmarked complement
has mass \(\ge.49\), and its signed density in
\eqref{eq:row-pos-buch} decays faster than those powers.
The total absolute mass of the marks is polynomial in
\(\kappa^{-1}\). These arguments apply also to
coefficients depending on the pattern of the other
endpoint when that pattern is held fixed.

\endgroup

\section{A second use of the exterior factors at a fixed target}
\label{sec:row-tworows}
\begingroup
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{1.5em}

We keep the adjacent degrees, the two orientations and the
normalization of Section~\ref{sec:row-positive}. We use a
second copy of a summand \emph{before} taking its critical
polynomial. There are two reasons for doing so. A common
cofactor can carry an arbitrary weight which disappears on
squaring. Also, the prescribed residue for the surviving
sign now has two varying inputs. We will count coincidences
of those residues. The subsequent sign calculation uses
another grouping, for which the sizes of the groups need not
be uniform.

In this section all limits and estimates are
uniform in the monic target \(F\) of degree \(n=N+1\).
We write \(X+Y=F\), \(d_X=N+\iota,\ d_Y=n-\iota\).
For this section allow cutoffs
\[
 y_X=\lfloor\kappa_X n\rfloor,\qquad
 y_Y=\lfloor\kappa n\rfloor,\qquad
                 \kappa^{10}\le\kappa_X\le\kappa .
\]
Use the corresponding cutoffs in both pattern measures.
The notation \(o_*(1)\) has the order of limits specified
in Section~\ref{sec:row-positive}. A quantity is called
negligible to every power if for every fixed \(L>0\) its
upper limit in absolute value is \(O_L(\kappa^L)\).
All statements concerning patterns count individual prime
factors, even when their degrees coincide.

\begin{theorem}\label{th:row-tworows}
Fix an odd field \(k=\F_q\) and \(\delta>0\).
Write \(v\) for the least prime degree of \(X\). On rough
squarefree coprime pairs, let \(f\) be a bounded function
of the degree pattern of \(X\). In
\[
 \patternmeasure\left(
  f(X)\mu(Y)
  \sum_{\substack{J\mid Y,\ u=\deg J>0\\
                   v\le u,\ v+2u\le(1-\delta)N}}
                         a(v,J)\right)
\]
the integral is negligible to every power, uniformly for
\(|f|,|a|\le1\). The same conclusion holds with any further
restriction on the two integer degrees. Bounds by fixed
powers of \(\kappa^{-1}\) are allowed. For pattern weights
on the marked subset of \(Y\), the assertion holds also
for \(\discrepancy\).
\end{theorem}

The length condition \(v+2u<N\) is independent of the
characteristic. The price of using two copies is the
second occurrence of \(u\). In particular the theorem
applies to a small prime of \(X\) even when the mark on
\(Y\) is much larger than that prime. The assertion for
the comparison term follows from
\eqref{eq:row-pos-buch}, since the unmarked signed part of
\(Y\) has mass at least \(1/2\).
We prove the counting assertion next.

\subsection{The first square and the new rows}

Take \(E\) a prime of degree \(v\), \(X=EA\), and write
\(Y=JC\). Choose a least prime with weight reciprocal
to the number of least primes. At fixed \(v\) the
coefficient on \(X\), including that reciprocal and the
condition of minimality, is a single function of \(A\).
In particular it does not depend on \(J\). We absorb the
factor \(\mu(J)\) into the coefficient of \(J\).
We may impose \((EJ,F)=1\) and \((E,J)=1\), and take \(J\)
rough squarefree. The remaining square and common factor
exclusions may be suppressed with exponentially small
normalized error for fixed \(\kappa\), as in
Section~\ref{sec:row-third}. Indeed every offending prime
has degree \(>\min(y_X,y_Y)\) and the number of counted
factorizations per pair is bounded for fixed \(\kappa\).
We retain roughness of \(A,C\).

Divide the \(u\)'s into a bounded number of intervals of
length \(\epsilon N\), with \(\epsilon>0\) sufficiently
small in terms of \(\delta,p\), where \(p=\operatorname{char}k\).
For fixed \(v\) and one interval it suffices to bound
\[
 S_v=\E_{A\in\M_{d_X-v}}\one_{p_*(A)>y_X} f_v(A)
       q^{-v}\sum_{E\in\cP_v}
           \sum_{J\mid F-EA}
                a_1(v,J)\one_{p_*(C)>y_Y}\mu(C).
\]
Here \(p_*\) denotes the least prime degree, the indicated
restrictions are in force, and a term with \(F-EA\) of
the wrong degree or leading coefficient is omitted.
The mass multiplier for this expression is
\(q^\iota Nn/\Gd_q(F)\).
By Cauchy--Schwarz, \(|S_v|^2\) is bounded by
\(O_q(1/(1+y_X))\) times the mean square of the inner
normalized sum with \(\one_{p_*(A)>y_X}\) retained.
This survival bound follows from the block sieve, or
the upper square sieve.

Write \(E_i,J_i,C_i,u_i\), \(i=1,2\), for the two
copies, so that \(J_i C_i=F-E_i A\).
The diagonal \(E_1=E_2\) costs \(O_\kappa(q^{-v})\)
by the bounded number of divisors with the required
roughness. For distinct primes we may also discard, with
exponentially small cost, all cases except
\begin{equation}\label{eq:row-tworows-clean}
 (J_1,J_2)=1,\qquad
             (J_1J_2,E_1E_2 F(E_1-E_2))=1 .
\end{equation}
In fact for \(L=(J_1,J_2)\) compatibility requires
\(L\mid E_1-E_2\), and the proportion of admissible \(A\)
is at most \(q^{-u_1-u_2}|L|\) by the Chinese remainder
theorem. For given \(L\ne1\), counting multiples among the
two \(J_i\)'s supplies \(|L|^{-2}\), and counting \(E_2\)
at fixed \(E_1\) supplies \(|L|^{-1}\), with no choices
when \(\deg L\ge v\). Summing \(|L|^{-2}\) over
\(\deg L>y_Y\) suffices. With \(L=1\) the other exclusions
cost exponentially little by counting multiples of the
large primes in the fixed product for each \(E_1,E_2\).
We use here \(d_X-v-u_1-u_2\ge\delta N\).

In the case \(\iota=1\) both copies prescribe the next
coefficient of \(A\) and must agree. Otherwise there is
no such prescription. All compatible rows have the form
\begin{align}
 A&=A_0+J_1J_2 x,\qquad x\in V_m,\qquad
                         m=N-v-u_1-u_2,\nonumber\\
 C_1&=C_{10}-B' x,\qquad C_2=C_{20}-B x,\qquad
       B'=E_1 J_2,\quad B=E_2 J_1,\label{eq:row-tworows-row}\\
 B'C_2-B C_1&=F(E_1-E_2).\nonumber
\end{align}
Thus \((C_2,B)=(C_1,B')=1\), and the normalized row
weight before averaging \(x\) is
\(q^{-2v-u_1-u_2-\iota}\).
Any extra restrictions on the four exterior polynomials
can be included in a row coefficient of modulus at most one.

Put \({\cal R}=\{p_*(A)>y_X,\ p_*(C_1 C_2)>y_Y\}\).
The product of its local probabilities is
\[
 V=\prod_{\deg\pi\le y_Y}(1-\nu_\pi/|\pi|),
\]
where \(\nu_\pi\) counts the forbidden residues of \(x\).
For \(\deg\pi\le y_X\) there are three distinct roots
except that the two \(C_i\)-roots coincide at primes of
\(E_1-E_2\), and all three coincide at primes of \(F\).
For \(y_X<\deg\pi\le y_Y\) there are two roots with
the same coincidence rule, except that a constant unit
imposes no condition. The latter exception can occur at
\(E_i\).

\paragraph{The three forbidden classes over \(\F_3\).}
In this field discard every row of \eqref{eq:row-tworows-row} on
which the three forbidden residues exhaust the field at a linear
prime. Its contribution to the square with roughness imposed is
exactly zero. The decision depends only on the row and precedes
both the selection and the truncated sieve. This remains valid
for unequal cutoffs, since both tend to infinity for fixed
\(\kappa\). On retained rows the three linear primes each have a
survival probability at least \(1/3\), and every other norm is
at least nine. Thus \(V\gg_q(1+y_Y)^{-3}\). Omitting degrees
through \(4T\) costs \(O_q((1+T)^3)\) and all block products are
bounded below. The coincidence count below can only decrease
under this deletion. The second grouping permits arbitrary subsets
of rows, and the orders \(-1,-2\) used in the exceptional ratio
test are both nonzero modulo three.

For every odd \(q\), the upper bound on the retained rows is

\begin{equation}\label{eq:row-tworows-V}
 V\ll_q
 \frac{\Gd_q(F)^2}{(1+y_X)(1+y_Y)^2}
                \prod_{\pi\mid E_1-E_2}(1+O_q(|\pi|^{-1})).
\end{equation}
This follows by comparison with three, then two, independent
prime products. The first-order correction at a prime of
\(F\) is at most \(2/|\pi|\), and the factors at the
two \(E_i\)'s cost a bounded amount.
The last product has bounded mean over distinct degree
\(v\) primes. Indeed on expanding with a fixed positive
constant in the \(O\)-term, a squarefree divisor \(L\)
of degree \(l<v\) has probability \(O_q((1+l)^2/|L|)\)
by \eqref{eq:row-multiple-affine} applied to \(E_2\).
The resulting series with weights
\((1+l)^2 O_q(1)^{\omega(L)}/|L|^2\) converges.

We may omit \(|u_1-u_2|<\sqrt N\) at a cost which tends
to zero on the required scale for fixed \(\kappa\).
Indeed the rough row probability is \(O_q(V)\) by the
block upper sieve. The reciprocal mass of the rough
\(J_i\)'s at each positive degree is \(O_\kappa(1/N)\)
as in Section~\ref{sec:row-third}. The strip therefore
costs \(O_\kappa(N^{-1/2})\) in the two reciprocal sums.
Relabel the remaining rows so that
\[
                  \sqrt N\le\Delta=u_1-u_2\le\epsilon N .
\]

\subsection{Coincidences of the prescribed residues}

Take fixed lengths \(r,s\gg N\), with
\(S=s+(p-1)r<\delta N/2\) and \(r>2\epsilon N\).
For example first choose \(r=\lfloor\delta N/(8p)\rfloor\)
and \(s=\lfloor\delta N/8\rfloor\), and then choose
\(\epsilon\) small enough. Take \(c=\lceil(m-S)/p\rceil\)
and the independent prime slots \(D,R=\prod R_i\) of
Section~\ref{sec:row-multiple}, with \(\deg D=s\),
\(\deg R=r\), \((p-1)\deg R_i\le s\).
Discard repetitions and intersections with \(B B'\).
Use
\begin{align*}
 D_*&=DR^{p-1},\qquad K=W(BD,C_2 R),\\
 g_{D,R}(x)&=\one_{\{K\ne0,\ K\ \theta N\text{-smooth}\}},
                   \qquad g=\E_{D,R}g_{D,R},
\end{align*}
with zero on the discarded choices. Choose
\(0<\theta<\inf_N c/(100N)\) for large \(N\).
The selection is invariant under \(x\mapsto x+D_* z^p\),
\(z\in V_c\).

\begin{lemma}\label{lem:row-tworows-density}
For fixed \(j\), outside
\(q^{2v+u_1+u_2-\Omega(N)}\) rows the mean \(g^{[j]}\)
of \(g\) on each of the classes \eqref{eq:row-res-jets}
is \(\gg\kappa_X^2\). The lower bound is independent of
\(j\).
\end{lemma}
\begin{proof}
For given \(E_2,J_1\) the required residue modulo \(B\) is
\[
              \zeta=\frac{F(E_1-E_2)}{E_1J_2}\pmod B .
\]
Give each permitted \(E_1,J_2\) mass \(q^{-v-u_2}\)
and write \(m_B(z)\) for the resulting mass at a unit \(z\),
keeping the factorization \(E_2,J_1\) fixed in that notation.
We claim
\begin{equation}\label{eq:row-tworows-coll}
 q^{-v-u_1}\sum_{E_2,J_1}\sum_z m_B(z)^2
                         \le q^{-v-u_2+o(N)} .
\end{equation}

Apply Proposition~\ref{prop:odd-transfer} in Appendix~\ref{sub:odd-transfer}
with \(H=F,\ D=E_2,\ E=E_1,\ J=J_1,\ M=J_2\) and
\(V=q^v,\ U=q^{u_2},\ W=q^{u_1}\). Condition \eqref{eq:row-tworows-clean}
gives the required coprimalities and \(v\le u_2\le u_1\) gives
the required ordering. The bound there is \(O_q(q^{-v-u_2})\),
which proves \eqref{eq:row-tworows-coll}.
Here \(\deg C_2=\deg B+m+1-\iota\).
Thus the proof of Lemma~\ref{lem:row-multiple-density}
applies with \(B\) in place of the exterior denominator
\(E\) there and \(\zeta\) in place of \(F/J\).
In detail, the jets of \(x\) prescribe those of \(C_2\),
including one extra leading digit for \(\iota=0\).
For \(U=C_2R\), delete \(R\mid U\) by the kernel
\(BD I_j V_r^p\). The available margin is \(m-S\gg N\).
The marginal probability of smoothness with \(U\bmod B\)
free and the indicated jets fixed is
\(\gg\kappa_X^2\) by Lemma~\ref{lem:row-multiple-jets}
and the image calculation there. One can use a fixed
small multiple of \(\kappa_X\) for the lower bound on
prime degrees. The functions of the unit residue used in
the marginal calculation depend only on \(B,D\) and the
finite and leading jets.

For each jet choice the error \(e_B(z)\) on inserting
\(R z\bmod B\) in place of a uniform unit satisfies
\[
           \sum_{z\in(k[t]/B)^\times}|e_B(z)|^2
                         \le q^{v+u_1-r+o(N)}
\]
by \eqref{eq:row-multiple-mix} and Parseval. The average
over \(D\) preserves this bound. Intersections of slots
with the additional factors of \(B'\) may be subtracted
afterwards at exponentially small cost per row.
By Cauchy--Schwarz and \eqref{eq:row-tworows-coll},
the mean absolute error over rows, normalized by
\(q^{2v+u_1+u_2}\), is at most
\[
                   q^{(\Delta-r)/2+o(N)} .
\]
The bounded number of jet choices for fixed \(j\) permits
all their values to depend on the row. The claimed conclusion
follows from \(r>2\epsilon N\).
\end{proof}

\subsection{The second grouping and a common prime test}

At fixed degrees \(v,u_1,u_2\), every subset of the compatible rows
satisfying \eqref{eq:row-tworows-clean} satisfies
\begin{align}
 q^{-2v-u_1-u_2}\sum_{\rm rows}
   \left|\E_x\one_{\cal R}\mu(C_1)\mu(C_2)\right|
 &\ll_L \kappa^L q^{-2v-u_1-u_2}\sum_{\rm rows} V
                      +q^{-\Omega(N^{1/10})} .\label{eq:row-tworows-sum}
\end{align}
The last saving may depend on \(\kappa\). We give the
details of the changes from the single row argument.

The rank estimate of Lemma~\ref{lem:row-multiple-rank}
is unchanged. Its passage to the rough mean now gives
\[
             \E_x\one_{\cal R}|g-g^{[j]}|
                 \ll V(1+j)^{C_0} q^{-\eta j}
\]
for some fixed \(C_0,\eta>0\). Indeed the local tests are
unions of at most three classes. Omitting the primes of
degrees \(\le4T\) costs \(O_q((1+T)^3)\) in the product,
and the Fourier separation on the remaining primes is
identical. In the trivial range \(4T\ge y_Y\) use
\(V\gg_q(1+y_Y)^{-3}\). On the good rows insert
\(g/g^{[j]}\), choosing \(j\) large in terms of \(\kappa,L\).
Expand \(1/g^{[j]}\) into additive characters only after
paying the block sieve error. Its supremum norm is
\(O(\kappa_X^{-2})\) and for fixed \(j,\kappa\) the
Fourier norm is bounded independently of \(N\).
The exceptional rows cost exponentially little.

For the selected estimate one may impose
\((DR,C_2)=1\) at exponentially small mean cost by the
prime slots. This condition is invariant on the translates.
Replace \(\one_{\cal R}\) by the truncated block sieve \(W_0\)
of Section~\ref{sec:row-multiple} using the distinct forbidden
residues at each prime. Its total degree is at most \(c/100\),
its mean absolute error is \(O_L(\kappa^{L+25}V)\), and its
second moment is \(N^{O_q(1)}\). To see this use the even
block orders there with upper cutoff \(y_Y\), deleting the
test on \(A\) above \(y_X\). The sums of root probabilities
on the blocks remain bounded, the products are bounded below
on each block, and the local absolute second moment products
are bounded by \(\prod_{\deg\pi\le y_Y}(1+O_q(1)/|\pi|)\).
All the expanded tests for the indicated moments fit in \(V_m\).

Set \(T=N^{1/10}\). On the selected support require that
\[
 \deg K\ge\deg C_2+r+\deg B+s-1-T,\quad
 \deg\prod_\pi\pi^{\lfloor\operatorname{ord}_\pi K/2\rfloor}
                 \le T,\quad
 \sum_{\substack{\pi\mid K\\\deg\pi\le\sqrt N}}\deg\pi
                     \le\delta N/20 .
\]
These invariant conditions cost \(q^{-\Omega(T)}\)
including the sieve. The proof is precisely the single
\(K\) calculation of Section~\ref{sec:row-multiple}.
The denominator \(B\) is squarefree and \(C_2\) is a unit
there. At \(D,R\) the critical polynomial is a unit by the
exclusions. The variation away from these primes in the
rational derivative is \(-(Rx/D)'\), the free length is
\(m\ge\delta N\), and the large square test uses the
independent variations \(D_*(tY_0^p+t^2Z_0^p)\) with
\(Y_0,Z_0\in V_{c-1}\). Thus the jet probabilities,
the leading term count and the collected divisor bounds
in that proof apply without a condition on a second
critical polynomial.

Fix a row phase for the absolute value and a character
on the row. Average the selected sum on replacing
\(x\) by \(x+D_*z^p\), \(z\in V_c\), and group the
\emph{untranslated} entries by
\[
                          C_1,\ E_1,\ J_2 .
\]
First define the populations without \(D,R\) or selection
conditions. An entry consists of a clean row and a choice
of \(x\) on it. At fixed \(E_1,J_2,C_1\) it is determined
by \(E_2,J_1\), since \(E_1A=F-J_1C_1\).
With \(P_0=q^{2v+u_1+u_2+m}\) the total population
is at most \(P_0\). The number of possible groups is at most
\[
 q^{d_Y-u_1+v+u_2}
                 =P_0 q^{1-\iota-\Delta}.
\]
Discard groups of size less than \(q^{\Delta/2}\).
Their total relative mass is at most \(q^{1-\Delta/2}\).
All exclusions depending on \(D,R\) give zero weights in
the original groups. In particular the group sizes used
for normalization are independent of \(D,R\).

We may at this stage also discard entries at whose
\emph{starting point} \(C_2\) has a squared prime factor
of degree \(>\sqrt N\). For each fixed row the cost
is \(q^{-\Omega(\sqrt N)}\) in relative mass. Away from
\(B\), primes of degree \(\le m/2\) have square probability
\(|\pi|^{-2}\). For larger degrees write the variation of
\(x\) as \(Y_0^p+tZ_0^p\), with independent boxes of
length \(\lfloor m/p\rfloor-1\), added to an independent
uniform point. In the rational function \(C_2/B\) the
derivative then changes by \(-Z_0^p\). Except for at most
one \(Z_0\) its numerator is nonzero, giving \(O(N)\)
candidate primes, at each of which the \(Y_0\) condition
saves exponentially. This deletion is made after introducing
\(z\) and requires no invariance. For this deletion and the
small groups, the absolute mean of a translated sieve for
each entry is \(N^{O_q(1)}\), by summing the tests of
degree at most \(c/100\) in \(z\). Indeed \(D_*\) is a
unit at the sieve primes for sufficiently small \(\kappa\)
and the Frobenius is bijective there.

In a group the function
\[
                z\longmapsto\mu(C_1-E_1J_2D_* z^p)
\]
is common. Apply Cauchy--Schwarz in \(z\) to eliminate
it, with the remaining sum normalized by the actual group
size. This leaves two independent uniform entries in the
group, with the absolute \(z\)-mean of the product of their
translated \(C_2\)-signs, two sieves and an additive
character. The selection and row phases have modulus at
most one and are constant in \(z\). Average the squared
bound with group masses equal to the group sizes divided
by \(P_0\), and over \(D,R\). Their total mass is at most
one, so Cauchy--Schwarz bounds the original normalized
mean by the square root of this average.

For the two entries \(\alpha,\beta\) write
\(L_\alpha=C_{2,\alpha}/B_\alpha\), and likewise for
\(\beta\). If \((L_\alpha/L_\beta)'=0\), the ratio
is a \(p\)-th power. A prime dividing \(B_\alpha\)
but not \(B_\beta\) would have order
\(-1-\operatorname{ord}_\pi C_{2,\beta}\) in the ratio.
All denominator primes have degree \(>\sqrt N\) for large
\(N\), so the starting point exclusion makes this order
\(-1\) or \(-2\), impossible in odd characteristic.
Consequently \(B_\alpha=B_\beta\) by symmetry and
squarefreeness. For given \(B\) there are at most
\(O_\kappa(1)\) ways to choose \(E_2,J_1\), since \(E_2\)
is a prime divisor of \(B\) of degree \(v\).
The proportion of such pairs in a retained group is
\(O_\kappa(q^{-\Delta/2})\).

Otherwise any common prime of the two \(K\)'s of degree
\(>\sqrt N\) on the selected support divides the nonzero
numerator of
\[
                  \frac{L_\alpha'}{L_\alpha}
                        -\frac{L_\beta'}{L_\beta}.
\]
In fact neither denominator nor \(DR\) can vanish there.
A zero of either \(C_2\) would be simple at the starting
point, so its \(K\) could not vanish. The two logarithmic
derivatives must both equal \(D'/D-R'/R\).
The candidate list is independent of \(D,R\) and has
size \(O(N)\). For any fixed \(R\) and a candidate \(\pi\)
off its support, the equation for \(D\) has probability
\(q^{-\Omega(\sqrt N)}\). For all monic \(D\) one may add
\(Y_0^p+tZ_0^p\) with boxes of length
\(\lfloor s/p\rfloor-1\). The resulting linear condition
on the two residue coordinates has at least one nonzero
coefficient, since the change of the derivative is \(Z_0^p\).
Restricting to primes costs \(O_q(s)\). This argument
takes place in the unselected population and so is valid
with the selection indicators still present.

Expand both sieves. Each consistent term prescribes one
class \(z\bmod M\) with \(\deg M\le c/50\). The sum of
the masses with absolute coefficients is \(N^{O_q(1)}\)
by the local product bound, including for the exceptional
pairs. Outside those pairs, the regularity conditions and
the common prime test give a simple unshared prime of
\(K_\alpha\) of degree \(>\sqrt N\) outside \(M\).
Indeed the degree of \(K_\alpha\) is at least
\(m-1-T\), the repeated part costs at most \(3T\)
in total degree and the distinct small primes at most
\(\delta N/20\). All its primes have degree at most
\(\theta N\). As in Section~\ref{sec:row-multiple},
\[
            W(BD_*,C_2-BD_*z^p)=R^{p-2}K .
\]
Thus Pellet's formula on the class \(z=z_0+Mw\) leaves
a quadratic character of one nonconstant linear factor
at the retained prime and a bounded number of other
periods of degree \(\le2\theta N\), prime to it, together
with an additive character. Group the other factors by
prime before forming these periods. The subgroup
differencing argument at the end of the proof of
Theorem~\ref{th:row-multiple} applies since
\(c-\deg M> 3\theta N\). In particular the retained
complete average has distinct shifts except with probability
\(O(q^{-\sqrt N})\), and Weil's bound then saves
\(q^{\Omega(\sqrt N)}\). All roots taken in differencing
are of bounded order for the fixed parameters. This proves
the selected estimate, and the removal above proves
\eqref{eq:row-tworows-sum}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:row-tworows}]
Sum \eqref{eq:row-tworows-sum} with the row weights
from \eqref{eq:row-tworows-row}. By
\eqref{eq:row-tworows-V}, the bounded mean of the divisor
product, the bound \(q^{-v}\#\cP_v\le 1/v\) and
\eqref{eq:row-third-recip}, we get
\[
 |S_v|^2\ll_L
 \frac{\Gd_q(F)^2}{v^2(1+y_X)^2(1+y_Y)^2}
       \left(\kappa^{L-2}+o_\kappa(1)\right).
\]
Here the thin strip and the diagonal are included in
\(o_\kappa(1)\), uniformly in \(v\). The first factor
\(1/(1+y_X)\) from Cauchy--Schwarz is essential.
Taking square roots and summing \(1/v\) over
\(y_X<v\le n\) costs \(O(\log(2/\kappa_X))\).
The normalization and any allowed polynomial bounds
are absorbed by taking \(L\) large. This proves the theorem.
\end{proof}

\subsection{Consequences through the half-degree boundary}
\label{sub:row-tworows-boundary}

Use the notation of Section~\ref{sec:row-positive} for
patterns, measures and signed and unsigned tests. We now
normalize subset masses by the degree of their own endpoint.
Fixed margins absorb \(O(1/N)\) changes of convention.

With equal cutoffs put \(V_*(u)=(1+u)/4\).
For \(0\le u\le .45\), let a signed test on \(Y\) have
marked subset \(U\) of mass \(u\), with a bounded
coefficient on its pattern. Thus it has the form
\(\mu(Y)\sum_U a(U)\), with the stated mass restrictions.
The coefficients may include \(\mu(U)\).

\begin{corollary}\label{cor:row-tworows-small}
Suppose \(d>0\) is fixed and on the support of the signed
test we have, with fixed margins,
\[
                 d<V_*(u),\qquad d+2u<1 .
\]
Then in its \(\discrepancy\)-integral against any bounded pattern
weight on \(X\) one can delete all \(X\) having a part
smaller than \(d\), with error \(o_*(1)\).
The same holds with a non-strict cutoff.
\end{corollary}
\begin{proof}
Choose the least prime as above. For its degree at most
the mark degree apply Theorem~\ref{th:row-tworows}.
In the opposite order use Theorem~\ref{th:odd-band},
since its band is exactly the upper bound \(V_*(u)\)
with margin. The coefficient on the cofactor is common
for every prime of the given degree, and the powers
of the cutoff are absorbed as in Section~\ref{sec:row-third}.
Positive degrees within \(\sqrt N\) in the latter
application cost \(o_\kappa(1)\) by the rough row count.
If \(u=0\) the prime degree already exceeds \(\sqrt N\).
The comparison term follows from \eqref{eq:row-pos-buch}.
\end{proof}

In this corollary one may also use weights bounded by
\(C^{\omega(X)+\omega(Y)}\) arising from a sum of marked
patterns with the coefficient of each mark bounded by
\(C^{\omega(U)}\) and the other weight bounded by
\(C^{\omega(X)}\), for fixed \(C\).
Indeed truncate the two coefficients at a sufficiently
large power of \(\kappa^{-1}\) and use the moment bound
following \eqref{eq:row-third-moment} and its comparison
counterpart in Section~\ref{sec:row-positive}.
This truncation also works with unequal cutoffs, since for
positive moments one may decrease both to \(\lfloor\kappa^{10} n\rfloor\).

\begin{lemma}\label{lem:row-tworows-half}
With equal cutoffs let \(U_X\) be an unsigned subset
test on \(X\) through mass \(1/2\), including arbitrary
bounded coefficients on the marked pattern and the
option of half weight on ties. Let \(Z_Y\) be a signed
test through mass \(.45\) as above. Then
\[
                       \discrepancy(U_X,Z_Y)=o_*(1).
\]
This also holds with the fixed exponential bounds just
described.
\end{lemma}
\begin{proof}
We first change the cutoff for \(X\) alone to
\(\kappa_X=\kappa^{10}\), leaving \(Y\) unchanged.
On the added set the least degree \(v\) on \(X\) is
at most \(y_Y\). For every positive mark on \(Y\)
we have \(v<\deg J\), so Theorem~\ref{th:row-tworows}
applies with a fixed margin. For the empty mark we use
Theorem~\ref{th:row-multiple} with \(u=0\) and these
two cutoffs. To verify this use the smaller cutoff
in the marginal smoothness lemma, and in the row sieve
test \(A\) through \(y_X\) and \(C\) through \(y_Y\).
At \(E\), if it occurs in the second range, \(C\) is a
constant unit. Elsewhere the local tests have at most
two roots. The rank separation and the block approximation
use total degree \(O(\sqrt\kappa N)\) and the same
product argument as for \eqref{eq:row-tworows-sum},
now with at most two classes. The product is
\(O_q(\Gd_q(F)/((1+y_X)(1+y_Y)))\).
The reciprocal of the density costs \(O(\kappa_X^{-2})\),
absorbed by increasing the power in the block error.
In the common prime argument of
Theorem~\ref{th:row-multiple} the free length is
\(v>y_X\), which exceeds \(2N^{1/10}\) for large \(N\)
at fixed \(\kappa\). The remaining bounds are unchanged.
This proves an \(o_*(1)\) cost for the change, also for
the comparison term by the signed density estimate.

With the smaller cutoff on \(X\) the unsigned argument
of Section~\ref{sec:row-positive} works up to
\(1/2-\kappa^4\). In fact its only sieve is on the
unmarked part of \(X\), and the total degree
\(O(\kappa^5 N)\) of the block tests fits inside the new
margin. Prime character errors on the slots of \(Y\)
are exponentially small for fixed \(\kappa\), and the
block and comparison errors beat any fixed power of
\(\kappa\). This proves the result below the strip.

In the remaining strip first delete \(X\)'s with a
part \(<d_0\), for a sufficiently small \emph{fixed}
\(0<d_0<1/(10p)\). On the original cutoff this is
Corollary~\ref{cor:row-tworows-small}, and the added
set was treated above. The comparison mass of the
remaining \(X\)-patterns counted with these marks is
\(O_{d_0}(\kappa^4)+o_\kappa(1)\), by the continuous
list limit with parts at least \(d_0\). For each such
pattern the cost of counting the absolute marked sum
on \(Y\) is \(O_q(\kappa^{-2})\) times its comparison
mass for bounded coefficients. This follows by imposing
\(X\equiv F\bmod J\), using the product of prime
character sums on \(X\) and a block upper sieve on
\(Y/J\) of degree \(O(\sqrt\kappa N)\), as in the unsigned test in Section~\ref{sec:row-positive}. The small prime product
costs \(O_q(\Gd_q(F)/(1+y_Y))\) and the sum of the
reciprocal masses of \(J\) costs \(O_q(\kappa^{-1})\).
For coefficients \(C^{\omega(U)}\) one can instead
use a strip of width \(\kappa^b\) for any fixed
\(b>C+2\), with the cutoff on \(X\) changed to
\(\kappa^{2b+2}\). The proof above and
Theorem~\ref{th:row-tworows} work with \(10\) replaced
by any fixed larger exponent, by increasing \(L\).
The weights on \(X\) in the strip after deletion are
bounded in terms of \(d_0,C\). This proves the lemma.
\end{proof}

\endgroup

\section{Completing the lower bound in odd characteristic}
\label{sec:odd-pos}

\subsection{The measure and the allowable changes of tests}

Return to all odd characteristics. Use the measures \(\patternmeasure,\discrepancy\)
of Section~\ref{sec:row-positive}, and write \(m(S)\) for the mass of a
subset \(S\), normalized by the degree of its own endpoint. In this
section \(s,u\) denote such masses. Recall that \(\mu(S)=(-1)^{\# S}\)
and \(\onepart\) is the one-part indicator.
\paragraph{Testing rules.}
An unsigned test sums a coefficient on a marked
subset of an endpoint over all such subsets. A signed
test is its product with the sign of the whole endpoint.
Use half weight on a tie at mass \(1/2\) in a primed sum.
We recall the following rules with their dependencies
to make clear which changes can be made before using
an absolute bound.

\begin{enumerate}
\item An unsigned test through mass \(1/2-\epsilon\)
for fixed \(\epsilon>0\) paired with any bounded
pattern weight on the other endpoint has
\(\discrepancy\)-integral \(o_*(1)\), by the unsigned estimate
in Section~\ref{sec:row-positive}. A signed test through mass \(.45\)
can be paired with an unsigned test through \(1/2\)
with the same conclusion, by Lemma~\ref{lem:row-tworows-half}.
The single signed comparison mean through \(1/2\)
is negligible by \eqref{eq:row-pos-buch}.
\item Two signed tests through mass \(.24\) have
\(\discrepancy\)-integral \(o_*(1)\). Indeed the larger mass
is below \((1+\text{smaller mass})/4\) by a fixed
margin. Use Theorem~\ref{th:odd-band} with the sign on
the other cofactor as \(b_1\). The reciprocal sums
and the strip of positive degrees within \(\sqrt N\)
are handled as in Section~\ref{sec:row-third}. At two empty marks
use Lemma~\ref{lem:row-third-origin}. The distinction between \(N,n\)
in normalizing these masses is absorbed by the margins.
\item If the signed mark on \(Y\) has mass \(u\)
and \(X\) has any bounded pattern weight, we may
delete the \(X\)'s with a part below \(d\) whenever,
throughout the range in question,
\begin{equation}\label{eq:odd-erase}
                  d<(1+u)/4,\qquad d+2u<1
\end{equation}
with fixed margins. Use Theorem~\ref{th:row-tworows} for the
least prime degree at most the degree of the mark.
For the other order apply Theorem~\ref{th:odd-band}
with that prime as exterior factor, exactly as in Corollary~\ref{cor:row-tworows-small}. At given prime degree the weight on
the cofactor, including the reciprocal of the number
of least primes, is common to all primes of that
degree. The near diagonal contributes \(o_\kappa(1)\)
by the rough row count when both marks are positive.
With an empty mark the least prime is already
above \(\sqrt N\). In particular the deletion applies
to weights restricted to the indicated small-part
set, in which case the whole integral is negligible.
The roles can be reversed.
\item For scalar signed tests with coefficients
\(\mu(S)f(s),\mu(U)g(u)\) on the marks, use Proposition~\ref{prop:row-res-edge} whenever \(s\ge u\) and
\(8s+5u>6\) with margin. The exterior variables
are unweighted at each pair of fixed degrees.
The extension in Section~\ref{sub:edge-extension} covers
interchange of a near-half unsigned mark with its
complement when the other mass is at least \(.45\)
and the near-half mark exceeds \(.499\).
This gives the same negligibility assertion in
these ranges for \(\discrepancy\). In the interchange the
comparison term is small by the signed list density,
since the unmarked mass after the interchange
is still bounded below.
\end{enumerate}
To spell out rule 4, the sign at the first endpoint is
\(\mu(X)\mu(S)=\mu(X\setminus S)\). Thus for two signed
marks the cofactor weights are \(\mu(A),\mu(C)\) in
\eqref{eq:row-res-rows}. For an unsigned mark with coefficient
\(\mu(S)f(s)\), take \(X\setminus S\) as the exterior factor.
If \(s>.499\) its new exterior mass is in \([.5,.501)\).
When both marks need this interchange, make it on both sides.
With the other mass at least \(.45\), ordering the resulting
degrees puts them in \eqref{eq:row-pos-edge} for all large \(N\).
In either range, summing Proposition~\ref{prop:row-res-edge} over
\(O(N^2)\) degree pairs and multiplying by \(Nn/\Gd_q(F)\) costs
\(O(\kappa^{B_0-4})+o_\kappa(1)\). Take \(B_0>4\).
Repeated or shared prime factors cost exponentially little for
fixed \(\kappa\), as in Section~\ref{sec:row-third}.

In rule 3 if the least prime degree is always at most
the mark degree, the second inequality alone suffices.
We allow tests whose marked coefficients are bounded
by a fixed exponential in the number of their marked
parts. Such bounds, also on the unrestricted endpoint,
follow by the truncation using Section~\ref{sec:row-third} and the
moment discussion of Section~\ref{sec:row-positive}. In particular
they apply to coefficients obtained by collecting
unions of two or three marked sets.

Set \(c=.46\) and
\[
          \markedtest(X)=-\mu(X)\sum_{s\le1/2}^{\prime}\mu(S)(c-s),
                   \qquad s=m(S).
\]
The restriction to a mass interval \(I\) will be
denoted by \(\markedtest_I\), and similarly on \(Y\).
By complementation, \(T(X)=\sum_{s\le1/2}'\mu(S)\)
satisfies \(\mu(X)T(X)=-T(X)\).
The prime identity
\(\onepart=(1-\mu)\sum_{s\le1/2}'\mu(S)(1/2-s)\)
follows by pairing complementary subsets in the full
linear divisor sum. Thus \(\onepart-\markedtest\) is an unsigned
scalar test, the sum of \(\sum'\mu(S)(c-s)\) and
\((1-2c)T\). By rules 1 and 4,
\[
                    \discrepancy(\onepart,\onepart)=\discrepancy(\markedtest,\markedtest)+o_*(1).
\]
For example for a signed mass above \(.45\) and an
unsigned one above \(.499\) the interchange in rule 4
has the required margin. Both masses at least \(.49\)
are already in the edge range for signed tests.

Split at \(.24,.49\), putting the splitting points
in the upper intervals. Two masses below \(.24\)
are negligible by rule 2. Hence the total contribution
with a mass below \(.24\) is the sum over the two
orientations of \(\discrepancy(\onepart,\markedtest_{[0,.24)})\), up to
\(o_*(1)\). The rest requires two estimates, one for
the middle square and one for a strip meeting half.

\subsection{Small marks}

In each orientation,
\begin{equation}\label{eq:odd-low}
              |\discrepancy(\onepart,\markedtest_{[0,.24)})|
                            \le .011+o_*(1).
\end{equation}
We first eliminate all but one exceptional pattern length. Take
\(b_0=.238\), let \(N_j\) count \(j\)-element
subsets through half with the tie convention, and set
\[
 Q=\frac23-\frac{\mu(X)}3-\frac{N_1+N_2}3,\qquad
 D_4=\one_{\{\#X=4,\ \min X\ge b_0\}} .
\]
After deletion below \(b_0\) by \eqref{eq:odd-erase},
\(\onepart=Q+2D_4\). Indeed \(N_1+N_2\) is \(0,1,3,7\)
at lengths one through four. The \(Q\)-term is
negligible by rules 1 and 2. The \(D_4\)-term on
\([.024,.24)\) can be deleted as well, since its
least part is at most \(1/4<(1+.024)/4\), and
\(1/4+2\cdot.24<1\).

Let \(g\) be equal to
one through \(l=.024\) and then linear down to zero
at \(H=.08\). With \(A(Y)=\sum_U\mu(U)g(m(U))\) put
\[
      W(Y)=c A(Y)^2+
         \sum_{x\in Y,\ x\le l}x A(Y\setminus\{x\})^2.
\]
To see the coefficient of a union \(U\) of mass at most \(l\),
assign each of its labelled parts to the first mark, the second
mark, or both. The sum of the three signs is \(-1\). Designating
one part \(x\) in the second term removes its minus sign and
contributes its mass. The coefficient is thus \(\mu(U)(c-u)\).
All other unions have mass at most \(2H+l=.184\). These terms
were just
shown to be negligible against \(D_4\) with sign
on \(Y\). Replacing the marked weight by this
nonnegative square sum, then taking absolute values
and using rule 1, costs at most
\[
  2\lambda_{d_X}(D_4)\lambda_{d_Y}(W)+o_*(1)
  \le 2\cdot .00024\,
     \frac{(c+l)(.568)^2\exp(2)}{H-l}+o_*(1)
                         <.011+o_*(1)
\]
as follows from the next calculation.
In the continuous list limit of
\eqref{eq:row-pos-buch} write
\(\nu_+=\delta_0+\rho(t;\kappa)\,dt\),
\(\nu_-=\delta_0+\rho_-(t;\kappa)\,dt\),
using zero densities below \(\kappa\).
The unmarked remainder has mass at least \(1-2H-l\)
and density at most \(.568/\kappa\). This bound must
be used \emph{after} taking account of the signs.
For fixed positive remainder one has
\[
       \rho(t;\kappa)=e^{-\gamma_0}/\kappa+O_B(\kappa^B)
                   \qquad (1-2H-l\le t\le1)
\]
for every fixed \(B\), where \(\gamma_0\) is Euler's
constant. This follows directly from the cycle
inclusion and exclusion calculation in the unsigned
estimate of Section~\ref{sec:row-positive}, taking the
continuous limit, with relative error smaller than
any power. In particular \(e^{-\gamma_0}\le .568\).
The error remains negligible on summing the absolute
list masses of the marks. Separate the common part of
the two marks, of mass \(t\), from their disjoint
parts. For the second sum the designated part gives
an additional factor at most \(\int_0^l x\,dx/x=l\).
Consequently
\[
 \lambda_{d_Y}(W)\le
    (c+l)\frac{.568}{\kappa}
       \int_{[0,H]}\left(\int g(t+w)\,d\nu_-(w)\right)^2
                                              d\nu_+(t)+o_*(1).
\]
The cumulative signed measure at \(w\ge0\) is
\(\varrho(w/\kappa)\) by \eqref{eq:row-pos-buch}.
Integration by parts gives the inner integral as
\(\int_0^\infty(-g'(t+w))\varrho(w/\kappa)\,dw\).
The Dickman bound gives \(\int_0^\infty\varrho\le e\).
The atom at zero and \(t<2\kappa\) thus contribute
\(O(\kappa)\) after the outside factor. For the rest
use \(\rho(t;\kappa)\le .568/\kappa\) and the
\(L^2\) convolution bound with \(\|g'\|_2^2=1/(H-l)\).
This proves
\[
 \lambda_{d_Y}(W)
        \le\frac{(c+l)(.568)^2e^2}{H-l}+o_*(1)<20.61+o_*(1).
\]
Meanwhile \(\lambda_{d_X}(D_4)\) is bounded in the
limit by \((1-4b_0)^3/(3!\,4!\, b_0^4)<.00024\),
by simplex volume. This proves \eqref{eq:odd-low}.

\subsection{The middle square and a sieve on the unmarked part}

Write \(I_a=[a,b)\), \(I_l=[l,e)\), where
\[
 a=i/100,\quad l=j/100,\quad 24\le j\le i\le48,
          \qquad b=a+.01,\quad e=l+.01 .
\]
Use \(I_a\) on \(X\), \(I_l\) on \(Y\).
In adding the two orientations count equal intervals
with half weight each. The following upper bound
counts them with full weight, which is harmless.
If \(8a+5l\ge6.0001\) the whole rectangle is
negligible by rule 4, ordering the actual marks
when the intervals agree. In all other rectangles put
\begin{align}
 d_Y'&=\min\{1-2b,(1+a)/4\}-.0001,\nonumber\\
 R_1&=\min\{(1-2e)/6,\ 1.99d_Y'\},\qquad H=R_1/2,
                    \label{eq:odd-middle}\\
 d_X'&=\min\{l,1-2e-2R_1\}-.0001 .\nonumber
\end{align}
These are positive. We will use the lower bounds
\(d_X',d_Y'\) in different ways.

First, by rule 3 applied to the signed mark on \(X\),
we may restrict each marked subset \(U\) of \(Y\)
to have all its parts at least \(d_Y'\). The difference
is supported on \(Y\)'s having a smaller part.
If \(e\le d_Y'\) the contribution is now zero.
For each retained \(U\), insert the factor
\begin{equation}\label{eq:odd-square-insert}
       W_H(Y\setminus U)=
        \left(\sum_{T\subseteq Y\setminus U}
                  \mu(T)(1-m(T)/H)_+\right)^2 .
\end{equation}
It is one on every \(Y\) with no part below \(d_Y'\),
since \(H<d_Y'\). Its insertion therefore has negligible
cost by the very same deletion. This uses the signed
test on \(X\) before any restriction on its pattern.

Now replace \(-\mu(X)\) in \(\markedtest_{I_a}\) by
\(1-\mu(X)\), with negligible error by the unsigned
test on \(X\). After collecting unions on \(Y\),
the sign is still on \(Y\) and all the new marks have
mass between \(l\) and \(e+R_1<1/2\).
We may delete \(X\)'s with a part below \(d_X'\).
Indeed their least part is smaller than every new
mark, and \(d_X'+2(e+R_1)<1\), so Theorem~\ref{th:row-tworows},
applies. This reversal of the order of testing is
the reason for the square on the \emph{unmarked}
part of \(Y\). The two deletions would not follow
merely by restricting arbitrary pattern functions
on both sides at once.

For instance the marks \((s,u)=(.34,.32)\) have
\(4s-u=1.04\) and \(8s+5u=4.32\). Neither direct bound
eliminates that pair at these masses. For its rectangle
we have \(d_Y'=.2999,\ R_1=.34/6\), and
\(d_X'=.34-2R_1-.0001\). Thus the retained \(U\) has one
part, and every retained \(X\) has at most four parts.
The estimate below includes this rectangle in the error.

After the deletions the comparison term is negligible
by the signed density on the unmarked part of \(Y\),
whose mass is at least \(1-e-R_1\).
Take absolute values, keeping the nonnegative factors
\(1-\mu(X)\) and \eqref{eq:odd-square-insert}.
The new upper bound in the counting measure may now
be evaluated in the comparison measure with \(o_*(1)\)
error by the unsigned test on the expanded unions
on \(Y\). Its validity follows from \(e+R_1<1/2\)
with fixed margin. In particular no unsigned estimate
is being used with a sharp restriction on the
unmarked factors of both endpoints.

For the explicit constant define
\[
          D(t,d)=\max\{1/t,.568/d\},\qquad
          J(a,b)=\int_a^b |c-t|\,dt .
\]
The list density \(\rho(x;d)\) of \eqref{eq:row-pos-buch}, is
zero below \(d\), is \(1/x\) between \(d\) and \(2d\),
and is at most \(.568/d\) thereafter. Thus it is
at most \(D(t,d)\) on \(x\ge t\).
The signed density is nonpositive on positive masses.
The factor \(1-\mu(X)\) gives
the difference of the products of the two unsigned
and the two signed densities. Therefore the first
endpoint costs at most
\[
                   J(a,b)D(a,d_X')D(1-b,d_X')+o_*(1).
\]

For the second endpoint the marked list costs
\(J(l,e)D(l,d_Y')\). We verify that the remaining
square costs at most \(1/H+o_*(1)\) per such list.
Let \(\nu_\pm\) be the positive and signed list
measures with cutoff \(\kappa\), including the unit
atom at zero, as in the proof of \eqref{eq:odd-low}. Let \(\varrho\)
be the Dickman function and let \(\gamma_0\) be
Euler's constant. Then
\[
 \nu_-([0,t])=\varrho(t/\kappa),\qquad
 \nu_+*\nu_-=\delta_0,\qquad
                    \int_0^\infty\varrho(t)\,dt=e^{\gamma_0}.
\]
The convolution identity follows by assigning each
part to one of the two lists with opposite signs.
For the integral evaluate the cumulative convolution
at one and use
\(\rho(x;\kappa)\sim e^{-\gamma_0}/\kappa\)
uniformly on each fixed interval bounded away from zero,
as proved by cycle inclusion and exclusion in Section~\ref{sec:row-positive}. Dominated convergence after the change
\(x=1-\kappa t\) uses
\(\rho\le1/\kappa\) and
\(\varrho(t)\le1/\lfloor t\rfloor!\).

First take the continuous list limit for fixed
\(\kappa\). In expanding the square the unmarked
remainder has mass at least \(1-e-2H\). Its density
can be replaced by \(e^{-\gamma_0}/\kappa\) with
arbitrary power error in \(\kappa\), before taking
absolute values, by the same inclusion and exclusion.
The absolute masses of all marks grow at most as a
fixed power of \(\kappa^{-1}\). Separating the common
part of the two marks from the two disjoint parts
gives, by integration by parts,
\[
 \frac{e^{-\gamma_0}}{\kappa}\int_{[0,H]}
      \left(\frac1H\int_0^{H-t}\varrho(x/\kappa)\,dx\right)^2
                           d\nu_+(t)+o_*(1).
\]
The inner expression in parentheses is at most
\(\kappa e^{\gamma_0}/H\) and
\(\kappa\nu_+([0,H])\longrightarrow H e^{-\gamma_0}\).
This proves the asserted cost.

Consequently a retained rectangle is bounded by
\begin{equation}\label{eq:odd-rect}
     J(a,b)J(l,e)D(a,d_X')D(1-b,d_X')D(l,d_Y')\,2/R_1
                       +o_*(1).
\end{equation}
Grouped rational upper bounds for the sums over \(i\)
are given by
\[
\begin{array}{c|ccccc}
 i&24\text{--}28&29\text{--}33&34\text{--}38&39\text{--}43&44\text{--}48\\
 \hline
 \text{upper bound}&0&.0059&.0569&.0617&.1256
\end{array}
\]
They can be checked by the following exact loop.
For each \(i\) take \(j=24,\ldots,i\),
skip \(8i+5j>600\), compute \eqref{eq:odd-middle},
skip \(e\le d_Y'\), and add \eqref{eq:odd-rect}
without its error, using
\(2J(a,b)=(b-c)|b-c|-(a-c)|a-c|\).
Round up to the next multiple of \(10^{-4}\) only
after summing each group. The cost per orientation
is less than \(.251+o_*(1)\).

\subsection{The strip meeting half}

It remains to estimate the integral with
\(.49\le s\le1/2\) and \(.24\le u<.49\).
For \(u\ge .417\), rule 4 applies since
\(8\cdot .49+5\cdot .417>6\).
For \(.24\le u\le .36\), replace \(-\mu(X)\)
by \(1-\mu(X)\) using Lemma~\ref{lem:row-tworows-half}, and delete
below \(.26\) by \eqref{eq:odd-erase}.
On odd patterns the only possible composite length
is three, the largest part is at most \(.48\) and
every pair exceeds half. Thus there is no mark in the
required strip.

For the remaining range use four uniform distributions with parameters
\begin{equation}\label{eq:rampparam}
 B=.36,\quad C=.417,\quad A=.440,\quad
 r=.026,\quad l_0=.080,\quad r'=.005,\quad c=.46 .
\end{equation}
For clarity the intervals for \(U_1,\ldots,U_4\)
are \([.254,.280]\), \([.334,.360]\), \([.417,.422]\),
\([.435,.440]\). With \(b_i=\E U_i\) set
\begin{gather*}
 \gamma=(c-b_2)/l_0,\qquad \eta=(c-b_3)/(b_4-b_3),\\
 w(t)=\sum_{i=1}^4 a_i\E(U_i-t)_+,\quad
 (a_i)=(\gamma,-1-\gamma,1-\eta,\eta).
\end{gather*}
Then \(w\) is supported on \([.254,.440]\)
and agrees with \(c-t\) on \([.36,.417]\).
By the two vanishing statements the smaller mark
weight can be replaced by \(w\). Now convert the
larger signed test to the factor \(1-\mu(X)\) as
before and delete all patterns of \(X\) with a part
below \(d=.119\), since \(d+2A<1\) and \(d<1/4\).
After taking absolute values the first endpoint weight is
\[
 f(X)=\one_{\{\min X\ge d\}}(1-\mu(X))
              \sum_{.49\le s\le1/2}^{\prime}|c-s|.
\]
The second is \(\left|\sum_U\mu(U)w(m(U))\right|\).
The first comparison mass is at most
\(.568^2J(.49,.5)/d^2+o_*(1)\) by the two list densities.

Apply the three successive cutoffs and upper sums in
Appendix~\ref{app:strip}.
The proof there requires \(B<C<c,\ 2r'\le A-C\),
\(r\le l_0,\ \eta>0\), and for
\(z=(.4997-A)/3=.0199\) requires
\(B-r-l_0>7z,\ 2z<d\). All hold here.
The sieve uses total degree at most \(.4998d_Y\)
and works in every odd characteristic. For verification, in the four upper
sums \(I_0^*,\ldots,I_3^*\) of that section the present
values give respectively the bounds
\[
                   2.861,\quad 6.027,\quad
                   3.077,\quad 5.560 .
\]
These follow with the five subdivisions and the
rational logarithm bounds given there, using
\(m_1=.113,\ \gamma=1.4125,\ \eta=2.25\).
Their sum is less than \(18\). By \eqref{eq:row-fifth-second}, the
absolute contribution of this strip is at most
\[
             18\,\frac{.568^2}{.119^2}\, .01(.495-.46)
                            +o_*(1)<.15+o_*(1).
\]
In particular the sieve was applied only after
all changes depending on scalar exterior degrees.

\begin{proof}[Proof of Theorem~\ref{th:odd}]
For clarity, put \(L=[0,.24)\), \(M=[.24,.49)\) and
\(H=[.49,1/2]\), retaining the tie convention. Rules 2 and 4
dispose of \(L\times L\) and \(H\times H\), respectively.
In the terms involving \(L\) we may restore the one-part test
on the opposite side by rule 1. Thus
\[
 \begin{aligned}
 \discrepancy(\onepart,\onepart)
   ={}&\discrepancy(\onepart,\markedtest_L)
      +\discrepancy(\markedtest_L,\onepart)
      +\discrepancy(\markedtest_M,\markedtest_M)\\
    &+\discrepancy(\markedtest_M,\markedtest_H)
      +\discrepancy(\markedtest_H,\markedtest_M)+o_*(1).
 \end{aligned}
\]
The first two terms cost at most \(.011\) each by
\eqref{eq:odd-low}. The middle square costs at most \(2\cdot .251\)
by \eqref{eq:odd-rect}, since the two orderings of the intervals
were estimated separately. Each remaining strip costs at most
\(.15\), in each case up to \(o_*(1)\). As
\(\lambda_{d_X}(\onepart)=\lambda_{d_Y}(\onepart)=1\), we conclude that
\[
 \patternmeasure(\onepart,\onepart)
      \ge 1-2(.011+.251+.15)-o_*(1)=.176-o_*(1).
\]
Two primes of degrees \(N,n\) are automatically coprime and
squarefree. Both pass the cutoff \(y=\lfloor\kappa n\rfloor\)
for every fixed \(0<\kappa<1/2\) and \(n\ge3\). Consequently
\[
                 \patternmeasure(\onepart,\onepart)
                     =\frac{Nn\,G_q(F)}{q^N\Gd_q(F)}
\]
is independent of \(\kappa\). Take the infimum over \(F\in\M_n\)
and the lower limit as \(N\to\infty\) at fixed \(\kappa\).
Letting \(\kappa\) decrease to zero removes the remaining error
by the convention of Section~\ref{sec:row-positive}. The resulting
lower bound is \(.176>1/6\).
\end{proof}

\appendix
\chapterline{Appendices}
\section{An upper bound for the strip at half the degree}\label{app:strip}
\begingroup
We use the parameters of \eqref{eq:rampparam} and \(d=.119\).
Write \(\weightfun(Y)=\sum_{U\subseteq Y}\mu(U)w(m(U))\), with
\(f,w\) as in Section~\ref{sec:odd-pos}. We will show that
\(\patternmeasure(f,|\weightfun|)\le 18\lambda_{d_X}(f)+o_*(1)\). Throughout,
decimal constants are exact rationals.

\subsection{An upper sieve with the constant retained}

We next give the upper bound used with the second endpoint.
For \(s>0\) define
\[
   G_0(s)=
    \begin{cases}
      s,&s\le1,\\
      2s-1-s\log s,&1\le s\le5/2,\\
      4-(5/2)\log(5/2),&s\ge5/2,
    \end{cases}
       \qquad M_0(s)=1/G_0(s).
\]
The function \(M_0\) is nonincreasing. In the next calculation fix a list of
prime degrees of \(X\) with all parts \(\ge d\).
On \(Y\) mark some distinct primes with total normalized
degree \(s_0\le .4997\), and require the remaining
polynomial to have no prime of degree below \(Z d_Y\),
where \(\kappa/2\le Z\le .0398\).
Each marked prime has degree \(>y\). For an assigned list
of marked prime degrees, the normalized upper bound on
these pairs is the comparison mass of the \(X\)-pattern
times the ordinary marked list weight on \(Y\), times
\begin{equation}\label{eq:row-pos-sieve}
            \frac1Z M_0\left(\frac{.5-s_0-.0002}{2Z}\right).
\end{equation}
Here the marked list weight is the product of the reciprocal
integer degrees, divided by the multiplicity factorials for
unordered slots. There is no factor \(d_Y\) in this list
weight. The bound holds up to a factor \(1+o_\kappa(1)\)
and summable errors tending to zero for fixed \(\kappa\).
It also holds with a nonnegative bounded weight on
the pattern of \(X\) and with separately designated
groups of slots on \(Y\).

To prove this, let \(J\) be the product of the marked
primes. For a square sieve on the quotient \(Y/J\)
omit primes dividing \(FJ\), and work with the principal
probabilities \(1/(|\pi|-1)\). Use square weights with
underlying divisor degrees at most
\[
       H=\left\lfloor d_Y\min\left(
          \frac{.5-s_0-.0002}{2},\frac52 Z\right)\right\rfloor .
\]
A test of modulus \(M\) gives \(X\equiv F\bmod JM\),
with the extra leading digit for \(d_X=n\). For each
nonprincipal character multiply the estimates on the
prime slots of \(X\), using \eqref{eq:hayes}. The total character error
is negligible because \(s_0 d_Y+2H\le .4998d_Y\)
and \(d_X=d_Y+O(1)\). Coefficients of the minimizing
square and all multiplicities are \(q^{o(N)}\), by the
minimization in Lemma~\ref{lem:row-multiple-rank} and the
polynomial divisor bound. No test prime of \(M\) can
divide an \(X\)-slot because \(Z<d\) with a fixed margin.
The principal scalar for those slots is independent of
\(M\), apart from \(1/\varphi(M)\). It can be bounded
from above using all ordered slots after applying the
square. The sum of \(1/\varphi(J)\) over the marked
prime choices is bounded by the stated list weight up
to \(1+o_\kappa(1)\). The monicity convention again leaves
\(q^N\) before the residue condition. After normalization,
the sieve must absorb \(d_Y/\Gd_q(F)\).

For this last point put
\[
 g(D)=\mu^2(D)\one_{(D,FJ)=1}
              \prod_{\pi\mid D}(|\pi|-2)^{-1}.
\]
The reciprocal of the minimizing mean is the sum of
\(g(D)\) through degree \(H\), with prime degrees below
\(Zd_Y\). Without this last restriction, uniformly for
\(0\le H'\le H\),
\begin{equation}\label{eq:row-pos-G}
            \sum_{\deg D\le H'}g(D)
             =\frac{H'+o_\kappa(N)}{\Gd_q(F)} .
\end{equation}
Indeed multiply the generating series by \(1-z\).
The factors of the resulting product are
\((1-z^{\deg\pi}/|\pi|)(1+z^{\deg\pi}/(|\pi|-2))\)
off \(FJ\), and just the first factor on \(FJ\).
At one the value is
\((1+o_\kappa(1))/\Gd_q(F)\), by the singular series
and roughness of \(J\). The sum of absolute coefficients
weighted by one plus the degree is bounded by a power
of \(\log(2N)\). For primes off \(FJ\) this follows by
absolute convergence even with the degree weight. On
\(FJ\) use the divisor product and the sum of
\(\deg\pi/|\pi|\), splitting at
\(2\log_q(2N)\). The same argument gives a polylogarithmic
bound for \(\Gd_q(F)\). Summation against the coefficients
of \((1-z)^{-1}\) proves \eqref{eq:row-pos-G}.

Delete the polynomials having a prime of degree at least
\(Zd_Y\) by the union bound, using \eqref{eq:row-pos-G}
at the complementary length. For \(H>Zd_Y\) the loss
after multiplication by \(\Gd_q(F)\) is at most
\[
          \int_{Zd_Y}^{H}(H-t)\frac{dt}{t}+o_\kappa(N)
\]
by the prime polynomial formula. For \(H\le Zd_Y\)
it is \(o_\kappa(N)\). The resulting lower bound for the
denominator is
\[
                 Zd_Y G_0(H/(Zd_Y))/\Gd_q(F)
\]
up to relative \(o_\kappa(1)\), which
proves \eqref{eq:row-pos-sieve}. This proof works also
when the cutoff is one of the marked degrees and ties
are allowed in the remaining polynomial.

\subsection{Three successive cutoffs on the other side}

We give an explicit upper bound for
\(\patternmeasure(f,|\weightfun|)\) in units of
\(\lambda_{d_X}(f)\). The constants are included
to verify positivity. Put
\[
 z=(.4997-A)/3,\qquad \alpha=2,\qquad\beta=1.21.
\]
Select the smallest part \(x_1\) of \(Y\) if it is
at most \(\alpha z\), then the next smallest \(x_2\)
if it is at most \(\beta z\), then \(x_3\) if it is
at most \(z\). Stop at the first failure. With \(k\)
parts selected, the remaining parts have lower bound
\[
 Z=\begin{cases}
 \alpha z,&k=0,\\
 \max(x_1,\beta z),&k=1,\\
 \max(x_2,z),&k=2,\\
 x_3,&k=3.
 \end{cases}
\]
This is the reason for using decreasing thresholds.
If there are ties we may sum over all eligible choices
for an upper bound, with ties of negligible mass in
the continuous limit.

Write \(\fdiff_x w(t)=w(t)-w(t+x)\).
Sum over the selected parts before taking absolute values. For a remaining subset of
mass \(t\), the summand is bounded by
\(|\fdiff_{x_1}\cdots\fdiff_{x_k}w(t)|\). The total
marked mass \(t_0=t+\sum x_i\) is at most \(A+3z=.4997\).
Indeed when two parts are selected both are at most
\(\beta z\), and when three are selected all are at
most \(z\). Also \(t\ge B-r-l_0-3z>2Z\), since
\(B-r-l_0>7z\) for our parameters.

The upper sieve \eqref{eq:row-pos-sieve} applies here
through \(t_0=.4997\) and \(Z\le2z\).
For precision, its degree is
\(H_0=\lfloor d_Y\min((.4998-t_0)/2,(5/2)Z)\rfloor\).
The total modulus degree is at most \(.4998d_Y\), and
\(2z<d\) ensures that no sieve prime divides an \(X\)-slot.
These are the two size conditions in that proof.
The denominator estimate \eqref{eq:row-pos-G} and the
deletion of large prime factors hold for this entire
range since \(H_0\le(5/2)Zd_Y\). This gives precisely
\(Z^{-1}M_0((.4998-t_0)/(2Z))\) for the unmarked factor.
By \eqref{eq:row-pos-buchbound} the subset of mass \(t\)
has density at most \(.568/Z\). We conclude that
\begin{equation}\label{eq:row-fifth-second}
 \patternmeasure(f,|\weightfun|)\le
       \lambda_{d_X}(f)\sum_{k=0}^3 I_k+o_*(1),
\end{equation}
where, with \(z_1=\alpha z,\ z_2=\beta z,\ z_3=z\),
\[
 I_k=.568\int_{0<x_1<\cdots<x_k\le z_k}
     \int \frac{|\fdiff_{x_1}\cdots\fdiff_{x_k}w(t)|}{Z^2}
        M_0\!\left(\frac{.4998-t-\sum x_i}{2Z}\right)
                          dt\prod_{i=1}^k\frac{dx_i}{x_i}.
\]
For \(k=0\) omit the outer integration. Only the support
of the difference is included. As in
Section~\ref{sec:row-positive}, first take the continuous
list limit for fixed \(\kappa\), then enlarge the
integration regions down to zero. The bounds below are
integrable there.

\subsection{Bounds for the four integrals}

We give finite upper sums so that the last comparison can
be verified using rational arithmetic. For \(t>0\) put
\[
 {\cal U}(x,t)=M_0\!\left(\frac{.4998-x}{2zt}\right),
 \qquad e_0=A-C,\qquad D=\eta(1-\eta)(e_0-r')^2,
\]
\[
 H_1=\frac{m_1(m_1+l_0)+D+((r')^2-r^2)/12}{2}.
\]
Here \(m_1=c-b_2\). All arguments of \({\cal U}\) below satisfy \(x<.4998\).
If \(F_i\) are the four distribution functions then
\[
 w'=\gamma(F_1-F_2)
        -\big(F_2-(1-\eta)F_3-\eta F_4\big).
\]
The two terms before subtraction are nonnegative, each
of integral \(m_1\). For the second one, use the order
of the four intervals and \(F_3\ge F_4\) if \(\eta>1\).
On the second interval \(w'\) decreases from \(\gamma\)
to \(-1\), and it has the appropriate weak signs to
the left and right. Thus \(w\ge0\). Computing second
moments of the uniforms gives \(\int w=H_1\).
For \(B\le x\le C\) one has
\[
 \int_x^\infty w(t)\,dt\le H_2(x)
       :=\frac{(c-x)^2+\max(0,D)+(r')^2/12}{2},
          \qquad
 \int_x^\infty |w'(t)|\,dt=c-x .
\]
In the first formula the exact value uses \(D\) in
place of \(\max(0,D)\). The second follows from
monotonicity and \(w(x)=c-x\).

For a nonnegative measure on \((-\infty,A]\) of mass
at most \(J\) and upper tails bounded by \(H(x)\) on
\([B,C]\), put \(t_i=B+i(C-B)/5\).
An increasing nonnegative function \(U\) has integral at most
\[
 \mathcal T(U,J,H)=U(B)J+
       \sum_{i=0}^{4}\big(U(t_{i+1})-U(t_i)\big)H(t_i)
            +(U(A)-U(C))H(C) .
\]
This is the upper step function at these endpoints.
In particular
\[
                I_0\le I_0^*=
 \frac{.568}{(\alpha z)^2}\mathcal T({\cal U}(\cdot,\alpha),H_1,H_2).
\]
For \(I_1\) integrate \(|w'|\) over the step \(x_1\).
For derivative position \(x\) the marked mass is at
most \(x+x_1\). For \(I_2\) integrate \(|w''|\) over
the two steps. At derivative position \(x\) the marked
mass is at most \(x+2x_2\). The first two uniform
densities are supported through \(B\), the third
through \(C+r'\) and the fourth through \(A\).
Thus the following functions bound the corresponding
weighted derivative integrals, with \(t=x_1/z\) and
\(t=x_2/z\), respectively.
\begin{align*}
 J_1(t)&=\mathcal T\big(x\mapsto{\cal U}(x+tz,\max(t,\beta)),
                                    2m_1,x\mapsto c-x\big),\\
 J_2(t)&=(2\gamma+1){\cal U}(B+2tz,\max(t,1))\\
       &\quad+|1-\eta|{\cal U}(C+r'+2tz,\max(t,1))
                         +\eta{\cal U}(A+2tz,\max(t,1)).
\end{align*}
These bounds are nondecreasing in \(t\). For \(J_1\)
this follows by rewriting \(\mathcal T\) as a
nonnegative linear combination of endpoint values,
since \(2m_1\ge c-B\). Let \(\sum_{[l,r_1]\in [u,v]_5}\)
denote summation over the five equal subdivisions of
\([u,v]\). The steps cancel the reciprocal step sizes.
For \(I_2\) the first step then ranges over \([0,x_2]\).
Using right endpoints for the \(J_i\)'s gives
\begin{align*}
 I_1\le I_1^*&=\frac{.568}{z}\left(
 \sum_{[l,r_1]\in [0,\beta]_5}\frac{r_1-l}{\beta^2}J_1(r_1)
 +\sum_{[l,r_1]\in [\beta,\alpha]_5}
              (1/l-1/r_1)J_1(r_1)\right),\\
 I_2\le I_2^*&=.568\left(
 \sum_{[l,r_1]\in [0,1]_5}\frac{r_1^2-l^2}{2}J_2(r_1)
 +\sum_{[l,r_1]\in [1,\beta]_5}
                      \log(r_1/l)J_2(r_1)\right).
\end{align*}

For \(I_3\) integrate \(|\fdiff_{x_3}w''|\) over the
first two steps. A uniform density of width \(l\)
has difference norm \(2\min(1,x_3/l)\). The ordered
area \(x_3^2/2\) cancels the two and \(1/Z^2\).
For a fixed position
in the difference the marked mass is at most
\(A+x_3+(x_1-u_1)+(x_2-u_2)\), where
\(0\le u_i\le x_i\) are integration positions.
The two normalized excesses \((x_i-u_i)/x_3\), after
symmetrizing in the first two steps, have the law of
independent products of two independent uniforms on
\([0,1]\). Denote these products by \(V_1,V_2\).
Since \(.4998-A>3z\), the argument of \(M_0\) is at least
\(1-(V_1+V_2)/2\). Monotonicity and the arithmetic--geometric
mean inequality bound its average at each position by
\[
 \E\frac{1}{1-(V_1+V_2)/2}
 \le \left(\int_0^1\int_0^1(1-uv)^{-1/2}\,du\,dv\right)^2
 =16(1-\log 2)^2<1.51 .
\]
For the first two uniforms we can also use
\({\cal U}(B+3z,1)\). For the last two when
\(x_3\le z/2\) we can use \(M_0(3/2)<.73\).
Write
\[
 {\cal L}(x,l)=\int_0^x\min(1,t/l)\frac{dt}t
   =\begin{cases} x/l&x\le l,\\ 1+\log(x/l)&x>l.\end{cases}
\]
It follows that
\begin{align*}
 I_3\le I_3^*=.568\big[&
 (2\gamma+1)\min(1.51,{\cal U}(B+3z,1)){\cal L}(z,r)\\
 &+(|1-\eta|+\eta)\big\{.73{\cal L}(z/2,r')\\
 &\hspace{62pt}
       +1.51\big({\cal L}(z,r')-{\cal L}(z/2,r')\big)\big\}\big].
\end{align*}

\subsection{Rational verification}
In every logarithm write its argument as \(2^m x\),
\(1\le x<2\). Use \(m\log2+\log x\), bounding
each logarithm on \([1,2]\) by
\[
 2\sum_{i=0}^{19}\frac{w^{2i+1}}{2i+1}
        \ \le\ \log x\ \le\,
 2\sum_{i=0}^{19}\frac{w^{2i+1}}{2i+1}
       +\frac{2w^{41}}{41(1-w^2)},\qquad w=\frac{x-1}{x+1}.
\]
Use upper endpoints for the positive terms and lower
endpoints for the subtractions in the displayed upper
sums, reversing bounds when taking a reciprocal.

For the differences in \(\mathcal T\), one may first collect the
coefficients of each endpoint value. For the last term in \(I_3^*\)
use \({\cal L}(z,r')-{\cal L}(z/2,r')=\log 2\), since \(z/2>r'\).
Substitution of \eqref{eq:rampparam} gives the following outward
roundings.
\[
\begin{array}{lrrrr}
\toprule
 &I_0^*& I_1^*& I_2^*& I_3^*\\
\midrule
\text{Upper bound}&2.861&6.027&3.077&5.560\\
\bottomrule
\end{array}
\]
Their sum is \(17.525<18\), as required in \eqref{eq:row-fifth-second}.
\endgroup

\section{Coincidences of prescribed residues}\label{sub:odd-transfer}
The following elementary estimate proves \eqref{eq:row-tworows-coll}.
We give the argument for both polynomial and integer intervals since
it uses only divisibility and the sizes of the intervals.
Use either \(\mathbb Z\) with ordinary absolute value, or
\(k[t]\) with \(|A|=q^{\deg A}\) for \(A\ne0\), and
write \(|0|=0\). In the former ring let \(\mathcal B(V)\)
be the integers in \([V,2V)\) for positive integral \(V\).
In the latter let it be all monics of norm \(V\), where
\(V\) is a power of \(q\). In both cases it has size \(V\).
Divisors are positive or monic. The constants below are
absolute over the integers and may depend on \(q\) over
polynomials.

\begin{proposition}\label{prop:odd-transfer}
Fix \(2\le V\le U\le W\) and a nonzero target \(H\).
Take \(D,J\) in \(\mathcal B(V),\mathcal B(W)\),
respectively, with \((D,J)=(H,DJ)=1\).
For \(E,M\) in \(\mathcal B(V),\mathcal B(U)\)
with \((EM(E-D),DJ)=1\), assign mass \(1/(VU)\) at
\[
                     z=H(E-D)/(EM)\pmod{DJ}.
\]
Add the masses to form \(\nu_{D,J}\) on the units.
Any subset of pairs may be used. Then
\begin{equation}\label{eq:odd-transfer}
 \frac1{VW}\sum_{D,J}\sum_z \nu_{D,J}(z)^2
 \le \frac1{VU}
       +O\left(\frac1{VW}
              +\frac{(1+\log V)^3}{V^2 U}\right).
\end{equation}
The first term is the bound for the diagonal. In particular
for any functions of the residues,
\begin{align*}
 \frac1{VW}\sum_{D,J}\sum_z \nu_{D,J}(z)|f_{D,J}(z)|
 &\ll \left(\frac WU\right)^{1/2}
     \left(\frac1{VW}\sum_{D,J}\frac1{|DJ|}
                          \sum_z |f_{D,J}(z)|^2\right)^{1/2}.
\end{align*}
All bounds are uniform in \(H\).
\end{proposition}

\begin{proof}
The last assertion follows by Cauchy--Schwarz since
\(|DJ|\le4VW\). We count ordered coincidences of distinct
pairs \((E,M),(\widetilde E,\widetilde M)\) before normalization.
Reduction at \(D\) gives \(\widetilde M=M+Dk_1\)
with \(|k_1|<U/V\). Put
\[
       A=E-\widetilde E,\qquad B=(E-D)\widetilde E .
\]
The difference of the two cross products after removing
\(H\) is \(D(AM+Bk_1)\). Thus
\begin{equation}\label{eq:odd-integer-line}
                     AM+Bk_1=LJ,\qquad
                         |L|\le 6 VU/W .
\end{equation}
If \(k_1=0\) then \(J\mid A\), hence \(A=0\) since
\(|A|<V\). If \(A=0\), then \(B\) is a unit at \(J\)
and \(J\mid k_1\), giving \(k_1=0\).
We may therefore take both \(A,k_1\) nonzero.
All bounds on auxiliary variables include nonmonics and
all signs as appropriate.

First suppose \(L\ne0\). Fix \(D,E,\widetilde E,k_1,L\).
With \(g=(A,L)\), a necessary condition is \(g\mid Bk_1\).
The possible pairs \(M,J\) then lie on one line with
step \((L/g,A/g)\). Their number is
\[
           \ll |g|\min(U/|L|,W/|A|).
\]
Indeed the usual extra \(1\) in counting points on a
line is absorbed by \(|L|\le6U\) and \(|A|<W\).
In the polynomial case the difference of two monics
of the same norm has strictly smaller norm, giving
the same estimate.

Majorize the gcd factor including the divisibility condition
by \(\sum_{G\mid A,L,Bk_1}|G|\). For each \(G\mid A\)
one has
\[
 \sum_{\substack{0<|L|\le6VU/W\\G\mid L}}
          \min(U/|L|,W/|A|)
       \ll \frac U{|G|}\big(1+\log(V/|A|)\big).
\]
Indeed up to \(U|A|/W\) count the multiples using
the constant bound \(W/|A|\), and then sum \(U/|L|\)
in intervals whose endpoints have ratio two.
There are \(O(T/|G|)\) nonzero multiples of \(G\)
of norm at most \(T\) in both rings.

Replace \(B\) modulo \(G\) by \((E-D)E\), since \(G\mid A\).
For a fixed \(G\), the number of triples \(E,D,k_1\)
with \(G\mid E(E-D)k_1\) is
\[
           \ll V^2 (U/V)\,\frac{\tau_3(G)}{|G|},
\]
where \(\tau_j\) counts ordered decompositions into \(j\)
divisors with product \(G\). Indeed split \(G=G_1G_2G_3\)
among the three factors. First choose \(E\) divisible by
\(G_1\), then \(D\) in its class modulo \(G_2\), then the
nonzero \(k_1\) divisible by \(G_3\). Here \(|G|<V\).
At fixed \(E\) the sum of \(1+\log(V/|A|)\) over
nonzero differences divisible by \(G\) is
\(O(V/|G|)\), again by subdivision by powers of two.
Combining gives a total count
\[
      \ll V^2 U^2\sum_G\frac{\tau_3(G)}{|G|^2}
      \ll V^2U^2.
\]

Next suppose \(L=0\). For a fixed triple
\(D,E,\widetilde E\), the nonzero \(k_1\) must be a
multiple of \(A/(A,B)\) and determines \(M\). Its
number of choices is at most a constant times
\[
                       \frac U V \frac{|(A,B)|}{|A|}.
\]
Use \(|(A,B)|\le\sum_{G\mid A,B}|G|\) and count \(E,D\)
as above, now with \(G\mid E(E-D)\) and cost at most
\(O(V^2\tau_2(G)/|G|)\). At fixed \(E\), the sum of
\(1/|A|\) over nonzero differences divisible by \(G\)
is \(O((1+\log V)/|G|)\). The resulting count, allowing
all \(J\), is
\[
 \ll V U W(1+\log V)
      \sum_{|G|\le V}\frac{\tau_2(G)}{|G|}
 \ll V U W (1+\log V)^3.
\]
Both divisor sums used here follow by separating the
ordered factors. Divide the two counts by \(VW(VU)^2\)
and include the diagonal to obtain \eqref{eq:odd-transfer}.
\end{proof}

The estimate allows any subset of the pairs with the stated
normalization. If that normalization is changed to the size of a
sparse subset, the corresponding density must be accounted for.

\clearpage
\phantomsection

\end{document}